\documentclass[11pt]{article}
\usepackage[backend=biber,bibencoding=utf8,texencoding=ascii,style=alphabetic,sorting=nyt,maxbibnames=99,
  maxalphanames=4,minalphanames=3,doi=false,url=false,eprint=false,isbn=false]{biblatex}
\DeclareLabelalphaTemplate{%
  \labelelement{%
    \field[final]{shorthand}
    \field[strwidth=3,strside=left,ifnames=1]{labelname}
    \field[strwidth=1,strside=left]{labelname}}
  \labelelement{\field{year}}}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,top=1.02in,bottom=1.07in,left=1.16in,right=1.16in,
            headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype,enumitem,array,booktabs,graphicx,placeins}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\definecolor{ink}{HTML}{143553}
\definecolor{accent}{HTML}{086C68}
\definecolor{rust}{HTML}{9B462B}
\usepackage[unicode,bookmarksnumbered=true,bookmarksdepth=3,colorlinks=true,linkcolor=ink,
            citecolor=accent,urlcolor=accent,pdfdisplaydoctitle=true]{hyperref}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}

\usepackage{fancyhdr}
\newcommand{\shorttitle}{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{stepclaim}{Claim}[section]

\crefname{stepclaim}{Claim}{Claims}
\Crefname{stepclaim}{Claim}{Claims}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\crefname{observation}{Observation}{Observations}
\crefname{claim}{Claim}{Claims}
\crefname{example}{Example}{Examples}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\newcommand{\titlekeywords}[2]{%
  \par\medskip\noindent\textbf{Keywords:} #1\par
  \noindent\textbf{MSC 2020:} #2\par}

\newcommand{\statementspace}[1][2.7]{%
  \par
  \ifdim\pagegoal<\maxdimen
    \ifdim\pagetotal<\pagegoal
      \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip
        \newpage
      \fi
    \fi
  \fi}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\F}{\mathbb{F}}

\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}

\setlist[enumerate]{leftmargin=*}
\setlist[itemize]{leftmargin=*}
\setlist{topsep=4pt,partopsep=0pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[1]
\date{}
\author{}

\makeatletter
\renewcommand{\@maketitle}{%
  \newpage\null\vskip .7em%
  \begin{center}%
    {\LARGE\color{ink}\@title\par}%
    \ifx\@author\@empty\else
      \vskip 1em{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \fi
    \ifx\@date\@empty\else\vskip .75em{\large\@date\par}\fi
  \end{center}\par\vskip .55em}
\newcommand{\articlecontents}{%
  \begingroup
    \setcounter{tocdepth}{1}%
    \small
    \renewcommand*\l@section[2]{%
      \@dottedtocline{1}{0em}{2em}{##1}{##2}}%
    \tableofcontents
  \endgroup}
\makeatother

\renewcommand{\shorttitle}{Integer programming beyond total unimodularity}
\hypersetup{pdftitle={Strongly Polynomial Algorithms for Integer Programming beyond Total Unimodularity}}
\title{Strongly Polynomial Algorithms for\\Integer Programming beyond Total Unimodularity}
\author{%
  \begin{tabular}[t]{c}Jonathan Bodine\\ \normalsize\texttt{jonathan.m.bodine@berkeley.edu}\end{tabular}
  \qquad
  \begin{tabular}[t]{c}Phillip Kerger\\ \normalsize\texttt{kerger@berkeley.edu}\end{tabular}
  \\[0.8em]
  \normalsize Department of Industrial Engineering and Operations Research\\
  \normalsize University of California, Berkeley}
\hypersetup{pdfauthor={ Jonathan Bodine, Phillip Kerger}}
\DeclareMathOperator{\stab}{Stab}

\begin{document}
\maketitle
\vspace{-.75em}
\begin{abstract}
Consider integer programs $\min\{c^Tx: Ax\leq b,\ x\in\mathbb{Z}^n\}$ with
$A\in\mathbb{Z}^{m\times n}$, $b\in\mathbb{Z}^m$, and $c\in\mathbb{Q}^n$.
For every fixed positive integer $\Delta$, it has long been conjectured that
these problems can be solved in polynomial time when $A$ has full column
rank and every $n\times n$ minor of $A$ has absolute value at most $\Delta$.
Artmann, Weismantel, and Zenklusen resolved the bimodular case ($\Delta=2$)
for arbitrary $m$ and $n$.

A matrix $A$ of full column rank is \textit{strictly $\Delta$-modular}
if every nonzero $n\times n$ minor has absolute value $\Delta$. Subsequent work gave
randomized feasibility algorithms for this case when $\Delta=3$ or $4$.
In this paper, we give a \textit{deterministic} strongly polynomial
optimization algorithm for the strictly $\Delta$-modular case for
\textit{every} fixed $\Delta$, resolving a conjecture of N\"agele, N\"obel,
Santiago, and Zenklusen. More generally, let $s$ be the rank of $A$ and
suppose every $s\times s$ minor of $A$ has absolute value at most $\Delta$.
We obtain a deterministic strongly polynomial algorithm when $A$ has a
regular row matroid, even if regularity holds only after deleting a set
of rows of bounded rank.

Our main algorithmic result is a deterministic strongly polynomial algorithm for integer programs with a totally unimodular constraint matrix and one additional constraint expressed in a fixed finite abelian group. Each variable is assigned a group element, and we prescribe the sum of these elements weighted by the corresponding variables. This captures any fixed number of simultaneous linear congruences modulo arbitrary fixed integers.

We also obtain a deterministic strongly polynomial algorithm when deleting
a bounded number of rows and columns makes $A$ totally unimodular and
every minor of $A$, of any order, has absolute value at most $\Delta$.
This bound applies to the original matrix, including minors that involve
the deleted rows or columns.

\titlekeywords{integer programming, total unimodularity, group
constraints, $\Delta$-modular matrices, strongly polynomial algorithms,
matroid decomposition}{90C10 (primary); 90C27, 05B35, 68Q25 (secondary)}
\end{abstract}

\articlecontents
\section{Introduction}\label{sec:intro}

Integer programs
\[
                   \min\{c^\top x:Ax\le b,\ x\in\Z^n\}
\]
whose constraint matrix $A$ is \emph{totally unimodular} (TU), meaning that
every square submatrix has determinant $0$ or $\pm1$, have integral feasible regions for every integral $b$ by the Hoffman--Kruskal theorem~\cite{HK}. Thus they can be solved efficiently
by linear programming (LP) for any rational objective $c$. This applies,
for instance, to minimum-cost flows and bipartite matching.
A long-standing question asks how far we can relax the restriction
on the determinants while retaining polynomial-time solvability.

More precisely, let $A$ be an integral matrix with $n$ columns and full column
rank, and call the determinant of any $n\times n$ submatrix of $A$ a \emph{maximal minor}. Write $\Delta(A)$ for the largest absolute value of a maximal minor of $A$. Shevchenko~\cite[pp.~91, 96]{Shevchenko} conjectured that for every fixed bound on $\Delta(A)$, one can decide in polynomial time whether $Ax\le b$ has an integer solution, and similarly the conjecture for linear optimization asserts that under the same hypothesis one can also minimize $c^\top x$ over the integer solutions in polynomial time~\cite[Conjecture~1]{NNSZ}.
For $\Delta(A)\le 2$, Veselov and Chirkov~\cite{VC} gave a polynomial-time algorithm for feasibility, and Artmann,
Weismantel, and Zenklusen \cite{AWZ} gave a strongly polynomial
optimization algorithm for this bimodular case (see also Artmann
\cite[Definition~1.3 and Theorem~2.1]{Artmann}).
For arbitrary fixed $\Delta$, Artmann et al.~\cite{AEGOVW} gave a polynomial-time algorithm for the nondegenerate case, in which every maximal minor has absolute value between $1$ and $\Delta$.

Consider the following closely related problem that relaxes the TU assumption. Suppose we wish to find a
minimum-cost perfect matching in a bipartite graph in which
some edges are marked as red, and we constrain the number of red edges
modulo a fixed positive integer $m$. This amounts to adding
a single congruence to the TU system induced by the matching problem. More generally, given a TU matrix $T$, we would
like to solve
\[
   \min\{c^\top x:Tx\le b,\ a^\top x\equiv r\pmod m,\ x\in\Z^n\}
\]
for integral $a,b$, rational $c$, and a residue $r$. This is the
congruency-constrained TU problem studied by N\"agele, Santiago,
and Zenklusen \cite{NSZ}.

To see the connection with determinants, suppose that $A$ has
full column rank and all its nonzero $n$ by $n$ minors have the
same magnitude $\Delta$. Such a matrix is called
\emph{strictly $\Delta$-modular}. Choose $n$ independent rows
of $A$ to form $B$.
The substitution $z=Bx$ transforms the inequalities into
$AB^{-1}z\le b$. Adjoining unit rows of $BB^{-1}=I_n$ shows that every nonzero square minor of $AB^{-1}$ is, up to sign, an $n$ by $n$ minor of $A$ divided by $\det B$, hence $\pm1$, so $AB^{-1}$ is TU. To recover
an integral $x$, it remains to impose
\[
                        z\in B\Z^n .
\]
For integral $z$ this means that its image in the finite abelian
group $\Z^n/B\Z^n$ of order $|\det B|=\Delta$ is zero. Encoding integrality by a finite group in this way goes back to Gomory's work on group relaxations~\cite{Gomory}. For instance,
$B=\operatorname{diag}(1,4)$ imposes one congruence modulo four,
whereas $B=\operatorname{diag}(2,2)$ imposes two parity
conditions. Strictly $\Delta$-modular integer programming
becomes TU optimization with a constraint in a group of order
$\Delta$ \cite[Lemmas~3 and~8]{NNSZ}: each variable receives a label in the group, and the
sum of the labels weighted by the variables is prescribed.

Seymour's decomposition theorem \cite{Seymour} builds every
regular matroid from graphic and cographic matroids and one
exceptional matroid of rank five by $1$-, $2$-, and $3$-sums. The bimodular algorithm~\cite{AWZ} and the subsequent algorithms for congruency-constrained TU systems~\cite{NSZ,NNSZ} all use this decomposition. Network matrices, which represent graphic matroids, result in
flow problems, whereas their transposes, which represent cographic matroids, give
potential problems, in which each vertex receives an integer potential and each arc pays a cost depending on the difference of the potentials at its ends.

The \emph{Exact Matching} problem of Papadimitriou and Yannakakis~\cite{PY} asks whether a perfect matching with exactly $k$ red edges exists. Trying each $k$ in the prescribed residue class with the randomized algorithm of Mulmuley, Vazirani, and Vazirani~\cite[Theorem~4]{MVV} gives a randomized feasibility test for our matching problem.

Jia, Svensson, and Yuan \cite[Theorem~1.2]{JSY} show that the convex hull of bipartite
perfect matchings with an odd number of red edges can have exponential extension
complexity. N\"agele, N\"obel, and Zenklusen \cite[Theorem~1]{NNZ} show that, in the
original variables, exponentially many facets can require coefficients growing with the
graph size in an integral description.
In general graphs on $n$ vertices,
Goel \cite[Theorem~A]{Goel26}, building on recent lower bounds for the
permanent, gives a deterministic $2^{n^{o(1)}}$-time algorithm that finds a perfect matching with a
prescribed label sum in any finite abelian group of order at most
$n^{C}$, for a fixed $C$.

For fixed $\Delta$, Paat, Walsh, and Xu~\cite[Theorem~1]{PWX} give compact extended formulations for integer hulls of translated cones defined by strictly $\Delta$-modular matrices with cographic row matroids. Bhardwaj~\cite[Theorems~1 and~2]{Bhardwaj} improves their size bound using a formulation for group-constrained circulations without arc capacities. Our flow algorithm also handles capacitated networks.

Several results for matrices with bounded minors of all orders
use additional assumptions on the rows or columns. Aprile et al.~\cite[Theorem~1]{Aprile} assume that the deletion of boundedly many rows and columns
leaves the transpose of a network matrix. Fiorini, Joret, Weltge, and
Yuditsky \cite[Theorem~1]{FJWY} assume at most two nonzeros per
row or per column. Kober \cite[Problem~2 and Theorem~4]{Kober}
allows two nonzeros per row after a bounded number of row and
column deletions, and the remaining matrix need not be TU.

\subsection{Our contributions}\label{sec:introip}

We give a deterministic strongly polynomial algorithm for
TU optimization with any fixed number of linear congruences
of arbitrary fixed moduli (\cref{thm:tu}). In particular, this
resolves Conjecture~2 of N\"agele, N\"obel, Santiago, and Zenklusen
\cite{NNSZ}, the strictly $\Delta$-modular case of their Conjecture~1, for every fixed $\Delta$ (\cref{thm:strict}).

We state our main result using their group formulation. For a finite abelian group $G$, written additively,
give each variable a label $\gamma_j\in G$ and prescribe the
total label $\gamma^\top x=\sum_j x_j\gamma_j$. A system of
congruences with moduli $m_1,\ldots,m_k$ corresponds to
$G=\prod_{i=1}^k\Z/m_i\Z$, with the coefficients of variable
$x_j$ giving the coordinates of $\gamma_j$. In the matching problem
above, each red edge receives label one in $\Z/m\Z$ and every other
edge label zero.

\statementspace
\begin{theorem}[TU optimization with a label constraint]\label{thm:tu}
Fix a finite abelian group $G$. Let $T\in\Z^{p\times N}$ be TU,
$b\in\Z^p$, $c\in\Q^N$, $\gamma\in G^N$, $r\in G$, and let
$\ell,u$ be integral bounds with infinite ends allowed. There is
a deterministic strongly polynomial algorithm for
\begin{equation}\label{eq:tu}
  \min\{c^\top x: Tx=b,\ \ell\le x\le u,\ x\in\Z^N,\
                                   \gamma^\top x=r\}.
\end{equation}
The algorithm reports infeasibility, or returns a minimizer if the
minimum is finite. In the unbounded case it returns a feasible
point $x$ and an integral \emph{improving direction} $d$ of label zero: $c^\top d<0$, $\gamma^\top d=0$, and $x+td$ is feasible for
every integer $t\ge0$.
\end{theorem}

Inequalities can be included by giving slack variables label zero (\cref{cor:ineq}).
Strongly polynomial means that, for fixed $G$, the computation cost is polynomial in the dimensions of
the system, whatever the encoding size of the numbers. Division with remainder costs one operation (\cref{sec:verification}). Every
number that arises has encoding size polynomial in the dimensions
and the largest encoding size of an input number. For \cref{thm:tu} the
degrees of these polynomials are computable functions of $|G|$.

With the red-edge labels above, \cref{thm:tu} gives a deterministic
matching algorithm for every fixed $m$ (\cref{cor:gra:flows}), with a
prescribed residue and any linear cost. For every fixed
modulus, this answers a question
of N\"obel \cite[Problem~6]{Cargese24}, who asked for a deterministic test of whether a bipartite
graph has a perfect matching whose number of red edges is divisible by
a given modulus.

\paragraph{Additional equations.}
To impose an exact equation alongside the label constraint, we bound
how much its linear form can change along one circuit of $\ker T$, a primitive integral vector in $\ker T$ of
inclusion-minimal nonempty support (\cref{sec:foundation}).
For bipartite perfect matching, $T$ is the vertex-edge incidence
matrix, and a circuit of $\ker T$ adds and subtracts one alternately
along a cycle.

\statementspace
\begin{corollary}[Additional constraints bounded on circuits]\label{cor:activity}
Fix nonnegative integers $k,\beta$ and a finite abelian group $G$.
The conclusion of \cref{thm:tu} continues to hold with up to
$k$ additional constraints $\ell_i'\le w_i x\le u_i'$ with integral rows $w_i$ and integral bounds, infinite ends allowed,
including equalities, provided
\[
                  |w_i f|\le \beta
          \qquad\text{for every circuit }f\text{ of }\ker T
                 \text{ and every }i .
\]
\end{corollary}

Thus we may prescribe the exact red-edge count if the two
alternating edge sets of each cycle differ by at most $\beta$ in
their numbers of red edges.

Aprile et al.~\cite[Problem~1]{Aprile} formulated the case of additional equalities without a label constraint. They proved proximity bounds for general TU matrices and gave a strongly polynomial algorithm for the cographic case. \Cref{cor:activity} solves their problem for every TU matrix and allows a simultaneous label constraint.

\paragraph{A structural result for directed graphs.}
Fix a perfect matching. Orient every unmatched edge from left to right
and every matched edge from right to left, negating the labels of the
matched edges, since an exchange removes them. This gives a directed multigraph $D$ with arc labels. Every
other perfect matching is obtained by exchanging the edges along
vertex-disjoint directed cycles of $D$. Its change of label is the sum
of the arc labels on these cycles.

For a finite directed multigraph $D$ with arc labels in $G$, let
$\Sigma(D)$, the set of \emph{packing gains}, consist of the total
labels of collections of vertex-disjoint simple directed cycles,
including zero for the empty collection; the gain of a cycle
is its total label. We allow loops and parallel arcs.
The algorithm for flow problems reduces the group order with the following theorem.

\begin{theorem}[Confining packing gains to a subgroup]\label{thm:subgroup}
There is an elementary computable function $\kappa$ with the
following property. Let $m\ge2$ be an integer, let $G$ be a finite
abelian group with $2\le |G|\le m$, and let $D$ be a finite directed multigraph with arc labels in $G$.
If $\Sigma(D)\ne G$, there are a proper subgroup $L<G$ and a set
$X$ of at most $\kappa(m)$ vertices such that
\[
                                                            \Sigma(D-X)=L .
\]
\end{theorem}

\Cref{thm:subgroup} constrains the gains of packings, unlike
results on the number of cycles of a given kind, such as the
half-integral packing of odd directed cycles of Kawarabayashi,
Kreutzer, Kwon, and Xie \cite[Theorem~1.2]{WallOdd}.

\paragraph{Integer programming with bounded subdeterminants.}
We return to the integer program at the beginning of the paper,
allowing a label constraint on the original variables. Thus for
$A\in\Z^{p\times n}$, $b\in\Z^p$, $c\in\Q^n$, $\gamma\in G^n$,
and $r\in G$ we consider
\begin{equation}\label{eq:ip}
       \min\{c^\top x: Ax\le b,\ x\in\Z^n,\ \gamma^\top x=r\}.
\end{equation}
Taking $G$ trivial gives integer programming without a label
constraint. The
algorithms below have the same outcomes as in \cref{thm:tu}.

\begin{theorem}[Strictly $\Delta$-modular integer programming]\label{thm:strict}
Fix a positive integer $\Delta$ and a finite abelian group $G$.
There is a deterministic strongly polynomial algorithm for
\eqref{eq:ip} whenever $A$ has full column rank and every
nonzero maximal minor has magnitude $\Delta$.
\end{theorem}

Next we relax the requirement that all nonzero maximal minors
have the same magnitude. We say that $A$ has a \emph{regular row
matroid} if some TU matrix on the same row indices as $A$ has
exactly the same linearly independent sets of rows over $\Q$. Strictly $\Delta$-modular matrices qualify, since for $B$ formed by $n$ independent rows,
$A$ and $AB^{-1}$ have the same independent sets of rows and $AB^{-1}$ is TU.

If $A$ has rank $s$, we call its $s$ by $s$ minors its \emph{rank-order
minors}.

\begin{theorem}[Integer programming with a regular row matroid]\label{thm:regular}
Fix a positive integer $\Delta$, a nonnegative integer $k$, and a
finite abelian group $G$. Let $A\in\Z^{p\times n}$ have all rank-order minors of
magnitude at most $\Delta$. If
deleting a set of rows of rank at most $k$ from $A$ leaves a regular
row matroid, then \eqref{eq:ip} admits a deterministic strongly
polynomial algorithm. Neither the deletion set nor a TU representation need be given.
\end{theorem}

The bound on the deleted rows concerns the dimension of their
span, so their number can be arbitrarily large. The remaining
rows may have rank less than the rank of $A$. When $A$ has full column
rank the determinant bound is simply $\Delta(A)\le\Delta$.

\paragraph{Structure of matrices with a regular row matroid.}
For a strictly
$\Delta$-modular matrix, every nonzero entry of $AB^{-1}$ has
magnitude one. When the nonzero maximal minors have several
different magnitudes, the next theorem, which underlies
\cref{thm:regular}, keeps the entries of magnitude one and
shows that the rest, the error, has bounded rank.

\begin{theorem}[A TU matrix and an error of bounded rank]\label{thm:regform}
Let $A\in\Z^{p\times n}$ have full column rank and a regular
row matroid. Let $\theta$ be the number of distinct absolute values
of its nonzero maximal minors. For any row basis $B$, that is, $n$
linearly independent rows of $A$,
form $T_0$ from $AB^{-1}$ by keeping the entries of magnitude
one and setting the others to zero. Then
\[
           T_0\text{ is TU},\qquad
           \operatorname{rank}(AB^{-1}-T_0)\le \theta-1 .
\]
\end{theorem}

Thus if also $\Delta(A)\le\Delta$, then $\theta\le\Delta$, and the values
of at most $\Delta-1$ linear forms in $z=Bx$ determine $(AB^{-1}-T_0)z$.

\paragraph{Deleting rows and columns.}
If we bound the minors of every order, we can also handle
deleted columns. The stronger hypothesis lets us impose
individual variable bounds, since adjoining the identity rows turns every
minor of $A$, up to sign, into a maximal minor of $\binom IA$.

\begin{corollary}[Matrices made TU by row and column deletions]\label{cor:deletions}
Fix a positive integer $\Delta$, a nonnegative integer $k$, and
a finite abelian group $G$. Suppose every
square minor of $A$ has magnitude at most $\Delta$ and deleting
at most $k$ rows and at most $k$ columns leaves a TU matrix.
Then \eqref{eq:ip}, even with integral bounds on the variables,
admits a deterministic strongly polynomial algorithm. The
deleted rows and columns need not be given.
\end{corollary}

\Cref{thm:near} gives a stronger version. It bounds the ranks of the
deleted columns and of the deleted rows on the remaining columns, and
asks only that the remaining matrix with unit rows adjoined have a
regular row matroid.
\Cref{sec:affine} treats further variants. \Cref{cor:poly-columns}
allows one deleted column with arbitrary entries if the others have
polynomially bounded entries, and bounds only the minors of the TU part
with any one deleted row adjoined. \Cref{thm:alphabet,thm:rankalphabet}
restrict the minors to a small set of values.

\paragraph{Dilations.}
The $t$-fold dilation of $\{x:Ax\le b\}$ is $\{x:Ax\le tb\}$.
For rank-order minors bounded by three, optimizing over the integer
points of a dilation with $t\ge2$ needs none of the structural
hypotheses on $A$ of the previous results.

\begin{theorem}[Integer programming over dilations]\label{thm:dilation}
Let $A$ be integral with all rank-order minors of magnitude
at most three, $b$ integral, and $c$ rational. There is a
deterministic strongly polynomial algorithm for
\[
               \min\{c^\top x: Ax\le tb,\ x\in\Z^n\}
\]
for every integer $t\ge2$, with $t$ part of the input.
\end{theorem}

\Cref{tab:integer} summarizes the hypotheses of our integer programming
results, and \cref{tab:prior} compares our algorithms with earlier work.

\begin{table}[!p]
\caption{Integer programming applications. The determinant and
deletion bounds are fixed. The first
three results allow a simultaneous constraint in any fixed finite
abelian group.}
\label{tab:integer}
\medskip
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.22\linewidth}
                   >{\raggedright\arraybackslash}p{.385\linewidth}l@{}}
\toprule
Result & Bounded minors & Further hypothesis & Proof\\
\midrule
\cref{thm:strict} & Maximal & Full column rank and equal magnitudes
of nonzero maximal minors & \cref{sec:lattice}\\
\cref{thm:regular} & Rank-order & Regular row matroid after deleting
rows of bounded rank & \cref{sec:regular}\\
\cref{cor:deletions} & All orders & TU after deleting boundedly
many rows and columns & \cref{sec:near}\\
\cref{thm:dilation} & Rank-order, at most three & Right-hand side $tb$,
$b$ integral, $t\ge2$ integral & \cref{sec:dilation}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!p]
\caption{Comparison with previous results, where $G$ is a fixed finite abelian group.}\label{tab:prior}
\medskip
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.29\textwidth}@{}}
\toprule
Problem & Previous result & This paper (deterministic, strongly polynomial)\\
\midrule
TU system with a label constraint
  & \cite[Lemma~2.2 and Theorem~1.1]{AWZ}: optimization for $|G|=2$. \cite[Theorems~1--3]{NSZ}: feasibility for one excluded residue modulo any $m$, deterministic; at most two excluded residues modulo a prime, randomized. \cite[Theorems~5 and~12]{NNSZ}: feasibility with at most three excluded labels, randomized
  & optimization for every set of permitted labels (\cref{thm:tu})\\
Strictly $\Delta$-modular integer programs
 & \cite{AWZ}: optimization for full column rank and $\Delta\le2$. \cite{NSZ} for $\Delta=3$ and \cite[Theorem~4]{NNSZ} for $\Delta=4$: feasibility, randomized
  & optimization for every fixed $\Delta$ (\cref{thm:strict})\\
Transposes of network matrices with a label constraint
 & \cite[Theorem~15]{NSZ}: optimization, prime-power modulus. \cite[Theorem~7]{NNSZ}: feasibility for every $G$
  & optimization for every $G$ (\cref{thm:cographic})\\
Network matrices with a label constraint
 & \cite[Theorem~31]{NNSZ}: optimization with costs given in unary, randomized
  & optimization with rational costs (\cref{thm:graphic})\\
TU systems with a fixed number of extra equations bounded on circuits
 & \cite{Aprile}: optimization in the cographic case without a label constraint
 & any TU matrix, with a label constraint (\cref{cor:activity})\\
Bounded minors of all orders and boundedly many row and column deletions
  & \cite[Theorem~1]{Aprile}: optimization without a label constraint when the deletions leave the transpose of a network matrix
 & after the deletions the matrix is any TU matrix, with a label constraint (\cref{cor:deletions})\\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\paragraph{Comparison with previous work.}
For parity constraints ($|G|=2$) the bimodular algorithm of Artmann,
Weismantel, and Zenklusen optimizes over a TU system
\cite[Lemma~2.2 and Theorem~1.1]{AWZ}. For larger groups, earlier
algorithms for a general TU system with a label constraint decide
feasibility when at most three labels are excluded, while prescribing a single label excludes $|G|-1$ labels.
One call of \cref{thm:tu} per permitted label gives deterministic
optimization for every set of permitted labels.

\subsection{Limitations and related NP-hard problems}\label{sec:limitations}

Two familiar problems illustrate how large the minors of a constraint
matrix can be even when all its entries are in $\{0,\pm1\}$. In both
formulations we include the bounds on the binary variables as rows of
the matrix.

\paragraph{Vertex cover.}
The standard formulation of minimum vertex cover minimizes $\sum_v x_v$
over binary variables subject to $x_u+x_v\ge 1$ for each edge $uv$.
The problem is NP-hard even on graphs of maximum degree
three~\cite[Theorem~2.6]{GJS}.
Although each edge constraint has just two nonzero coefficients, the
constraint matrix need not be bimodular. For example, the unsigned
edge-vertex incidence matrix of a triangle has determinant of absolute
value two. If the graph contains $k$ vertex-disjoint triangles, take
their $3k$ edge rows and the upper bound $x_v\le 1$ for each remaining
vertex. Up to row and column permutations, these rows form a block
diagonal matrix with $k$ triangle blocks and an identity block.
Thus the formulation has a maximal minor of absolute value $2^k$.

\paragraph{Balanced cut.}
Consider a minimum $s$--$t$ cut in an undirected graph on an even number
$n$ of vertices. Give each vertex a binary variable $x_v$ and each
orientation $uv$ of each edge a separate binary variable $y_{uv}$.
We minimize $\sum_{uv} y_{uv}$ subject to $x_s=1$, $x_t=0$, and
$x_u-x_v\le y_{uv}$ for every arc $uv$. For fixed $x$, each edge
crossing the cut contributes exactly one to the minimum.
On the vertex columns, the arc rows form the transpose of a directed
incidence matrix. Appending the columns for $y$, which form $-I$, and
the signed unit rows for the remaining constraints preserves total
unimodularity.

By \cref{thm:tu}, we can prescribe the size of the side containing $s$
modulo any fixed positive integer. If we require the two sides to have
equal size by adding the single equation $\sum_v x_v=n/2$, we obtain the NP-hard
balanced $s$--$t$ cut problem~\cite[Theorem~1.3]{GJS}.

Deleting the balance row restores total unimodularity, but
\cref{cor:deletions} bounds the minors of the original matrix.
To see how large these can be, suppose the graph is connected.
Restrict the balance row and the arc rows of an arbitrarily oriented
spanning tree to the $n$ vertex columns. Adding all other columns to
the first leaves a single nonzero entry in that column, namely $n$ in
the balance row. Its cofactor is $\pm1$ since deleting that row and
column leaves a reduced incidence matrix of a tree. Thus this minor
has absolute value $n$.

\subsection{Proof strategy and organization of the paper}\label{sec:introstrategy}

Our algorithm starts with an LP optimum without the label constraint and
uses the matroid decomposition to recover an optimum of the prescribed
label. The first step is to bound the change needed to impose the
label constraint, assuming it is feasible and the objective
is bounded below. For instance, compare a minimum-cost perfect
matching with one of minimum cost among those of the prescribed
label. Their symmetric difference consists of alternating cycles.
Exchanging the edges of one cycle in and out of the first matching
gives another perfect matching, which is no cheaper since the first
matching is optimal. Among any $|G|$ of these cycles, some nonempty subcollection
has total label change zero, since two of the $|G|+1$ partial
sums in $G$ coincide. Leaving these cycles out of the symmetric difference
keeps the label and does not raise the cost. Repeating this, some
optimum of the prescribed label differs from the first matching in at most $|G|-1$ cycles.

For TU systems the same argument gives proximity (\cref{lem:local}).
For any integral optimum $x^0$ without
the label constraint there is an optimum $x$ with the prescribed
label such that $x-x^0$ is a sum of at most $|G|-1$ circuits of
$\ker T$, repetitions allowed. Each circuit is conformal to $x-x^0$: its nonzero
entries have the signs of the corresponding entries
of $x-x^0$. N\"agele, Santiago, and Zenklusen \cite[Theorem~5]{NSZ}
proved the bound $\norm{x-x^0}_\infty\le|G|-1$ in the cyclic case. As observed in~\cite[Lemma~19 and the discussion before Lemma~35]{NNSZ}, the same argument applies to every finite abelian group.

\Cref{thm:tree}
turns Seymour's decomposition into a tree of systems in the original
variables, in which neighboring nodes interact through at most three
integer quantities, the trace of the tree edge
(\cref{sec:bags}). For example, if a flow network is attached to the
rest of a graph at three vertices, the trace consists of the net
outflows at these vertices. All traces are coordinates of one joint TU system
(\cref{lem:joint}), whose circuits have entries in $\{0,\pm1\}$, so
each circuit changes each trace coordinate by at most one.
Proximity therefore gives an optimum of the prescribed label whose
trace coordinates all lie within $|G|-1$ of their values in an optimum
without the label constraint. So we process the tree from the
leaves, and each subtree reports a table: for each of these
boundedly many traces and each label, the cheapest cost of the
subtree. At a node whose system is a network matrix or its transpose,
the problem becomes a flow or potential problem in which each child's
table acts as a cost term on its trace. The remaining nodes have rank at
most five and are solved by dynamic programming over their columns.

Both graph algorithms use one
property of tables, the splitting property
(\cref{gra:splitdef}), which the tables of subtrees have by
\cref{gra:split,claim:treeupdate}. The property says that the change
between two entries splits into small increments. However the increments
are grouped, applying each group separately to the first entry raises
the cost in total by no more than the whole change does. It lets a change of flow be split into
cycles, or a change of potentials into circuits, with the change at
each table split along with it. Thus the exchange arguments for flows
and potentials extend to problems with tables. \Cref{sec:assembly} combines the tree
with the two graph algorithms; \cref{fig:plan} shows the dependencies
of \cref{thm:tu}.

For potentials (\cref{sec:cographic}), splitting a change into
conformal circuits shows that some optimum keeps each potential within
$|G|-1$ of its value in the optimum without the label constraint
(\cref{lem:levels}). Encoding each potential by an initial segment of a chain of elements turns the cost without the label constraint into
a submodular function over a ring family, a family of sets closed under
union and intersection. Each table depends on boundedly many chains, and the prescribed
total label includes the labels of the chosen table entries. Our
companion paper, \emph{Submodular Minimization under Congruence
Constraints for Every Fixed Modulus}, solves this problem
\cite[Theorem~6.2]{Companion}, and the splitting property gives the
condition it requires of the tables.

For flows (\cref{sec:graphic}), as for matchings above, the label is
changed by sending flow around directed cycles in the residual graph of
an optimum without the label constraint, and by changing table labels.
These cycles can pass through tables, can be long, and can lie anywhere
in the graph. For a suitable cost estimate, the packing test of
\cref{gra:toll} and \cref{thm:subgroup} give vertex lengths in which
the cycles of an optimal change have bounded total length. They also
give a proper subgroup $L$ of $G$ that contains the gains of all closed
walks of length less than one in the graph of the test
(\cref{gra:estimate}). The algorithm then cuts the graph into boundedly
many cells and uses $L$ in its recursive calls, by induction on the
group order (\cref{gra:cellstep}).

\Cref{sec:walls} proves \cref{thm:subgroup} by induction on the
number of packing gains. In a minimal counterexample no small deletion
changes the set of packing gains, and the graph contains a long cycle of well-linked
sets (\cref{wall:sets}). After a switch of the labels, in some intervals of this cycle, any few prescribed inputs and equally many
outputs can be joined, together with disjoint cycles, at every gain in some subgroup
(\cref{wall:route}). An element of the subgroup generated by the packing gains that is not a packing gain
then yields, through the cut theorem (\cref{wall:cut}) applied outside a few of these intervals, small
deletions whose union confines the remaining cycle gains to a subgroup excluding some packing gain (\cref{wall:combine}), a contradiction.
The sketch at the start of \cref{sec:walls} gives the details. 

\begin{figure}[!t]
\centering
\begin{tikzpicture}[
  node distance=1cm, font=\small,
  block/.style={draw=ink, rounded corners=2pt, fill=ink!3, align=center,
               minimum height=1.05cm,text width=3.95cm,inner sep=3pt},
  part/.style={block,draw=accent,fill=accent!5},
  link/.style={draw=ink,semithick,-{Stealth[length=2mm]}}]
  \node[block] (sub) at (0,0) {Minimization with tables\\\cite[Theorem~6.2]{Companion}};
  \node[block] (prices) at (5,0) {Tables and splitting\\\cref{sec:bags,sec:ports}};
  \node[block] (pack) at (10,0) {Directed packings\\\cref{sec:walls,sec:gra:packing}};
  \node[part] (pot) at (0,-1.97) {Potentials\\\cref{sec:cographic}};
  \node[block] (tree) at (5,-1.97) {Decomposition tree\\\cref{app:tree,app:stars}};
  \node[part] (flow) at (10,-1.97) {Flows\\\cref{sec:graphic}};
  \node[block,draw=rust,fill=rust!5,text width=5.6cm] (main) at (5,-3.98)
    {TU optimization with a label constraint\\\cref{sec:assembly}};
  \draw[link] (sub) -- (pot);
  \draw[link] (pack) -- (flow);
  \draw[link] (prices.south west) -- ([xshift=1.25cm]pot.north);
  \draw[link] (prices.south east) -- ([xshift=-1.25cm]flow.north);
  \draw[link] (tree) -- (main);
  \draw[link] (pot.south) |- (main.west);
  \draw[link] (flow.south) |- (main.east);
\end{tikzpicture}
\caption{Dependencies of \cref{thm:tu}. An arrow from one box to
another means that the second uses the first.}
\label{fig:plan}
\end{figure}

The integer programming results reduce to \cref{thm:tu}.
\Cref{sec:eqs} replaces each additional equation by a congruence modulo a
large fixed number and recovers the exact value, since the minimum cost is
convex, as a function of that value, on each residue class
(\cref{thm:prefix}). For
\cref{thm:strict}, integrality of $x=B^{-1}z$ and the label are
imposed together by one group of order at most $\Delta|G|$
(\cref{lem:lattice}). For a regular row matroid the entries of $AB^{-1}$ are a TU sign
pattern scaled by row and column factors (\cref{lem:scales}), which
gives \cref{thm:regform}. \Cref{sec:regular,sec:near} reduce the system to a TU matrix plus an error of bounded rank. On a box of polynomial width given by proximity, they enumerate the values of the few linear forms that determine the error's product with the variable vector and impose them as additional equations. For \cref{thm:dilation}, \cref{sec:dilation} reduces to full column rank, takes a vertex of the dilated relaxation chosen by linear programming, and returns it if it is integral. Otherwise it reduces the problem to TU optimization with a label constraint on the rows tight there, and shows that a suitable optimum of this problem satisfies the other rows. \Cref{sec:affine} adjoins one integer variable with arbitrary coefficients (\cref{thm:column}) and uses it for one arbitrary deleted column and for rank-one changes, supplied or forced by determinant restrictions.

Readers interested in the integer programming applications can read
\cref{sec:foundation} and then skip to \cref{sec:eqs}, taking
\cref{thm:tu} and \cref{cor:ineq} as given.

\subsection{Open questions}\label{sec:introopen}

\paragraph{Bounded maximal minors.}
Does a fixed bound on $\Delta(A)$ alone suffice for polynomial-time
integer optimization \cite[Conjecture~1]{NNSZ}? Already for
$\Delta(A)\le3$, the results here leave open the case $t=1$ of
\cref{thm:dilation}, an arbitrary integral right-hand side with no
structural assumption on $A$.

\paragraph{The size of the vertex set in \cref{thm:subgroup}.}
Can the number of vertices deleted in \cref{thm:subgroup} be bounded
by a polynomial in $|G|$? Our proof gives a much larger bound. For the cyclic group of order $m\ge2$, take
$m-2$ disjoint directed cycles, each with gain one.
Their attainable sums omit $m-1$, but any surviving cycle
contributes a generator, so every cycle must be met and
$|X|\ge m-2$.

\section{Reduction to a bounded TU problem}\label{sec:foundation}

This section gives the arithmetic model, the LP subroutine, and the
conformal decomposition used throughout the paper. It then puts
\eqref{eq:tu} in a simple form, which \cref{sec:assembly} solves. The right-hand side will be zero, the origin will minimize
the cost before we impose the label, and each variable will have
absolute value at most $|G|-1$.

\subsection{Arithmetic model and linear programming subroutine}

We use the model of computation of the companion paper
\cite[Appendix~D]{Companion}, augmented with division with remainder. Numbers are held in rational \emph{registers} or, as dimensions and loop counts, in natural-number \emph{indices}. An index $i$ occupies $i+1$ words. Exact rational arithmetic, integer division with
remainder, and register comparisons each have a constant cost, whatever the bit length
of the operands. \Cref{sec:verification} states the model precisely.
All algorithms are deterministic.

We use integral bounds, allowing infinite ends, and write
$+\infty$ for the minimum over an empty set. With no variables, we test feasibility by substitution. Rational inputs are given by
integer numerators and positive integer denominators. Multiplying by the product
of the denominators makes the costs integral in linearly many
operations, increasing the bit length by at most the sum of the
denominator lengths. Consequently a rational linear objective
bounded below on a nonempty set of integer points attains its minimum.

Write $m=|G|$. Since $mg=0$ for every $g\in G$, multiplication of
a group element by an input integer takes one remainder and bounded
table work. The algorithms work uniformly given the addition table,
using enumeration for subgroups and quotients. Every list of $m$ group elements has a nonempty
zero-sum sublist, obtained by taking the terms between two equal
partial sums, including the initial sum zero.

For rank, determinants, and linear solves, Gaussian elimination
meets both complexity bounds by clearing denominators and expressing
pivoted entries as ratios of minors. Whenever a floor is needed
we retain an integer numerator and denominator, recovering these
for LP vertices from independent tight equations by Cramer's rule.
Extracting an encoding of a scalar or computing an arbitrary greatest common divisor (gcd)
is not a unit-cost operation in this model.

Tardos's theorem~\cite{Tardos} gives a strongly polynomial LP algorithm when the matrix entries have bit lengths polynomial in the dimensions, even for arbitrary rational right-hand sides and objectives.

\begin{lemma}[Linear programming]\label{lem:lp}
Let $A$ be integral and $b,c$ rational. Given an index $L$ bounding the bit lengths of the entries of $A$, we can solve $\min\{c^\top x:Ax\le b\}$ using a number of operations polynomial in the dimensions and $L$. We obtain primal and dual optima (with an optimal primal vertex if one exists), a Farkas certificate of infeasibility, or a feasible point and an improving direction. Bit lengths are polynomial in the full input length. For explicit rational inputs we return numerator--denominator pairs.
\end{lemma}

\Cref{app:lp} gives the implementation because the extension to one arbitrary column uses comparisons of affine functions of the corresponding variable.

\paragraph{Distinguishing optimal vectors.}
Several algorithms work in a finite box $\ell\le x\le u$ in $\Z^n$ and
need to distinguish different integer vectors of the same cost.
Once the cost $c(x)$ is integral, put $b_0=2+\sum_j(u_j-\ell_j)$
and replace $c(x)$ by
\begin{equation}\label{eq:digits}
        b_0^n c(x)+\sum_{j=1}^nb_0^{j-1}(x_j-\ell_j).
\end{equation}
The second term is in $[0,b_0^n)$ and records $x-\ell$ in
base $b_0$. Thus strict comparisons are preserved, and distinct vectors get distinct costs.
We can drop the constant term. The powers require $n$
multiplications and $O(1+n\log b_0)$ bits.

\subsection{Decomposing a displacement into circuits}

We want to move from one feasible point toward another without
leaving their coordinate intervals. A vector $w$ \emph{conforms}
to $z$ if $w_i=0$ whenever $z_i=0$, and $w_iz_i\ge0$ for every $i$.
A sum is \emph{conformal} if all summands conform to the sum.
In particular, if $z=y-x$ is such a sum and $d$ is any subsum,
both $x+d$ and $y-d$ lie coordinatewise between $x$ and $y$.

A \emph{circuit} of a rational subspace $U\subseteq\R^N$ is a
primitive integral vector of $U$ with inclusion-minimal nonempty
support. Here primitive means that the entries have gcd one, and
both signs are allowed. The line spanned by a circuit is a \emph{circuit line}.

\begin{lemma}[Conformal decomposition]\label{lem:circuit}
Let $U$ be a rational subspace. Every $z\in U$ is a conformal sum of positive multiples of at
most $\dim U$ circuits. If $U$ is the kernel of a TU matrix,
the circuits have entries in $\{0,\pm1\}$ and the multiplicities
can be taken integral for integral $z$.
\end{lemma}
\begin{proof}
Given $z\ne0$, choose a conforming nonzero vector in $U$ of
smallest support. An independent direction supported there
would allow a perturbation until some coordinate vanishes
without any sign reversal. Thus this vector spans a circuit line.
Take its primitive generator conforming to $z$, subtract the largest multiple that leaves a vector conforming to $z$,
and repeat on the remainder. Each step sets a new coordinate to zero, so the
subspace supported on the remaining coordinates loses at least
one dimension.

In a TU kernel a circuit gives a minimal dependence of columns.
Express any one of them in terms of the others, extending the
others to a column basis. Cramer's rule on independent rows
gives coefficients in $\{0,\pm1\}$. Thus every nonzero circuit
entry is a unit, and at each step on an integral vector the
largest multiple is integral.
\end{proof}

\subsection{Prescribing the label within $m-1$ circuits}

The following is a label version of the proximity argument of Cook,
Gerards, Schrijver, and Tardos \cite[Theorem~1 and its proof]{CGST}. The bound for a single congruence is due to N\"agele, Santiago, and Zenklusen~\cite[Theorem~5]{NSZ}. We give the circuit argument for finite abelian groups indicated in~\cite[Lemma~19 and the discussion preceding Lemma~35]{NNSZ}.

\statementspace[4]
\begin{lemma}[Proximity in a TU system]\label{lem:local}
Consider an instance of \eqref{eq:tu}. Let $x^0$ be an integral optimum without the label
constraint, and suppose some feasible integer point has label $r$.
Then for some optimum $x$ of label $r$, the difference $x-x^0$ is a conformal sum of at most
$m-1$ circuits of $\ker T$, counted with multiplicity.
In particular, $\norm{x-x^0}_\infty\le m-1$.
\end{lemma}
\begin{proof}
Optima of label $r$ exist since the cost is bounded below by $c^\top x^0$. Choose such an optimum $x$ closest to $x^0$ in
one-norm. Expand $x-x^0$ by \cref{lem:circuit}, writing each
integral multiple of a circuit as repeated summands. If there are
at least $m$ summands, some nonempty sublist has total label
zero. Write $d$ for its sum. By conformality $x^0+d$ and $x-d$
lie between $x^0$ and $x$ and satisfy the original equations
and bounds. Thus $c^\top d\ge0$ by optimality of $x^0$, and
$x-d$ has the required label at no greater cost than $x$.
Since $d\ne0$, this contradicts the choice of $x$.
\end{proof}

\paragraph{Working objective.}
Whenever we solve a real relaxation, we drop both integrality and
the label constraint. If the relaxation is infeasible we stop and report infeasibility. If its optimum is finite we keep the given cost;
if it is unbounded we use the zero cost to find a feasible point and record an improving direction (\cref{app:status}). We call this
cost the \emph{working objective}.

\begin{corollary}[Reduction to bounded displacements]\label{cor:center}
For fixed $G$ it suffices to solve \eqref{eq:tu} with $b=0$,
\[
        -(m-1)\le\ell_j\le0\le u_j\le m-1
                    \quad\text{for every }j,
\]
with the cost replaced by the working objective of the original instance, and with zero optimal for it before the label
is imposed. The reduction
is strongly polynomial and recovers all outputs of \cref{thm:tu}.
\end{corollary}
\begin{proof}
\Cref{app:status} gives the LP preprocessing that supplies an integral
optimum $x^0$ for the working objective. Substitute $y=x-x^0$ and replace the
target by $r-\gamma^\top x^0$. Intersect the translated intervals with
$[-(m-1),m-1]$. By \cref{lem:local} this preserves feasibility
and an optimum whenever one exists. Add $x^0$ back to the answer. In
the unbounded case we return an improving direction only after
finding a point of the prescribed label.
\end{proof}

\section{Tables and the two graph problems}\label{sec:bags}

This section defines the tables through which a node of the decomposition tree (\cref{sec:assembly}) sees its children, and the flow and potential problems that Sections~\ref{sec:ports}, \ref{sec:cographic}, and~\ref{sec:graphic} solve with them.
In a flow problem, a
child contributes net outflows at three vertices. In a problem
on vertex potentials, the child specifies three differences of
potentials in cyclic order. In either case, the three numbers
sum to zero. We call the triple a \emph{trace} and write
\[
               W=\{q\in\Z^3:q_1+q_2+q_3=0\}.
\]

\subsection{Minimum costs for a prescribed trace and label}

Each child supplies a table $C(q,h)$ giving the minimum cost
of a solution with trace $q\in W$ and total label $h\in G$.
Finite costs are rational, and an infeasible pair has cost
$+\infty$. We write
\[
       f(q)=\min_{h\in G}C(q,h),\qquad
       \Omega=\{q\in W:f(q)<+\infty\}.
\]
Throughout, the feasible traces
form a finite nonempty set $\Omega$.

These tables are a weighted analogue of the patterns used to analyze $3$-sums in~\cite{NSZ} and~\cite[Section~4.2]{NNSZ}. The map $q\mapsto\{h:C(q,h)<+\infty\}$ plays the role of the pattern, and the finite entries give the cost of attaining each label.

For the tables in our decomposition, the minimizations defining
all entries of $C$ use a common TU system. Its internal
variables $z$ describe the child's solution, while the
coordinates of $q$ are the only variables visible to the parent.

\statementspace[4]
\begin{definition}[TU-realizable tables]\label{def:realization}
A table $C$ is \emph{TU-realizable} if there are a TU matrix $M$,
a finite integral box $P\subset\R^{s+3}$, costs $\tilde c\in\Q^s$, and
labels $\tilde\gamma\in G^s$ with the following properties. Every integer
solution of $M\binom{z}{q}=0$ has $q\in W$, even before imposing
the box. For all $q\in W$ and $h\in G$ we have
\[
  C(q,h)=\min\{\tilde c^\top z:M\binom{z}{q}=0,\ (z,q)\in P,\ z\in\Z^s,
                         \ \tilde\gamma^\top z=h\}.
\]
\end{definition}
The algorithm receives only the costs $C(q,h)$ for $q\in\Omega$ and $h\in G$, so its complexity
must be independent of the size of the realization.

\par\smallskip\noindent\begin{minipage}{\linewidth}
\begin{example}[A table for two routes]\label{ex:table}
Consider two routes of unit capacity from the first vertex to
the second, one of cost $1$ and label $0$, the other of cost
$3$ and label $g\ne0$. For route flows $z_1,z_2$ the trace is
$q=(z_1+z_2)(1,-1,0)$. The TU equations
$z_1+z_2=q_1$, $q_2=-q_1$, $q_3=0$ give the table
\[
\begin{array}{cccc}
 \toprule
 q & C(q,0)&C(q,g)& f(q)\\ \midrule
 (0,0,0)   & 0       &+\infty&0\\
 (1,-1,0)  & 1       &3      &1\\
  (2,-2,0)  &+\infty  &4      &4\\
 \bottomrule
\end{array}
\]
with all other entries infinite. Prescribing label $g$ costs two
extra units at trace $(1,-1,0)$ and nothing extra at $(2,-2,0)$, where both routes
are used.
\end{example}
\end{minipage}\par

\subsection{Inputs and outputs for flows and potentials}

The algorithms in \cref{thm:cographic,thm:graphic} take the tables
as input and require the splitting property defined in \cref{sec:ports}.
Both use a loopless directed multigraph $(V,E)$ with integral
finite bounds $\ell_e\le x_e\le u_e$, cost $c_e\in\Q$, and
label $\gamma_e\in G$ per unit of an arc $e$. We use $uv$ to
denote an individual arc from $u$ to $v$, even when there are
parallel arcs. Table $j$ is placed on an ordered triple of
vertices $(v_{j1},v_{j2},v_{j3})$, called its \emph{terminals}.
A vertex may appear more than once. We choose integral arc
values and a finite entry $(q_j,h_j)$ in each table to solve
\begin{equation}\label{eq:bag}
 \min\ c^\top x+\sum_j C_j(q_j,h_j),
 \qquad \gamma^\top x+\sum_j h_j=r .
\end{equation}
If we omit the label constraint, the contribution
of each table reduces to $f_j(q_j)$. In either case the algorithm
must return an optimal assignment, including the selected entries,
or report infeasibility.

\begin{description}
\item[Flow problem.]
We have prescribed balances $b\in\Z^V$. Let $\partial x$ denote
the vector of net outflows. Write $\partial_jq=\sum_{i=1}^3q_i e_{v_{ji}}$,
where $e_v$ is the unit vector at vertex $v$. We require
\[
                 \partial x+\sum_j \partial_j q_j=b.
\]
A trace $(1,-1,0)$ contributes the balance of one
unit on an arc from the first to the second terminal.
\item[Potential problem.]
The underlying undirected graph is connected. We fix an
\emph{anchor} vertex and seek an integral potential $\phi$ that
is zero there. With $\phi_i=\phi(v_{ji})$ at table $j$, we require
\begin{equation}\label{eq:tension}
 x_{uv}=\phi(v)-\phi(u),\qquad
 q_j=Q_j(\phi)=(\phi_3-\phi_1,\ \phi_1-\phi_2,\ \phi_2-\phi_3).
\end{equation}
A vector $x$ of arc values obtained from a vertex potential
in this way is called a \emph{tension}. 
\end{description}
The input size for counting operations at fixed $G$ is measured by
$2+|V|+|E|+\sum_j|\Omega_j|$.
Both problems have finite feasible sets. For the potential
problem this follows by summing the bounds along paths from the
anchor.

\section{The splitting property and optimization without the label constraint}\label{sec:ports}

This section defines the splitting property (\cref{gra:splitdef}),
proves that it lets changes of tables be split and regrouped
(\cref{gra:split,lem:pairing}), and solves the flow and potential
problems without the label constraint (\cref{gra:uncolored}).
\Cref{sec:assembly,sec:cographic,sec:graphic} use these results.

In \cref{ex:table}, we can send two units by sending one along
each route. Both changes have the same trace $(1,-1,0)$, but
their labels differ. Their costs sum to $1+3=4$, the cost of
sending both units together. We need a related inequality that
also applies when we group the changes in different ways. The
flow algorithm splits a change of flow into cycles and must regroup
the changes at each table in the same way, cycle by cycle.

\subsection{Splitting a change into unit transfers}

A \emph{unit transfer} $e_i-e_k$ increases coordinate $i$ by one
and decreases coordinate $k$ by one, for distinct $i,k\in\{1,2,3\}$.
The corresponding change in a table entry is $(e_i-e_k,h)$,
where $h$ is the change of label. We allow changes of the form
$(0,h)$ as well, since the internal variables can change the
label while preserving the trace.

\statementspace
\begin{definition}[Splitting property]\label{gra:splitdef}
A table $C$ has the \emph{splitting property} if, for every two finite entries $(q,h)$ and $(q',h')$, there is a
finite list of increments in $W\times G$, a \emph{splitting list}, summing to $(q'-q,h'-h)$, as follows.
Their trace parts are zero or unit transfers conformal to $q'-q$.
Partition this same list in any way into $n_b\ge1$ blocks, allowing
empty blocks, and let $d_\nu$ be the sum in block $\nu$. We require
\begin{equation}\label{gra:partition}
  \sum_{\nu=1}^{n_b} C((q,h)+d_\nu)
      \ \le\ C(q',h')+(n_b-1)C(q,h).
\end{equation}
In particular all the entries on the left are finite.
\end{definition}

Subtracting $n_bC(q,h)$ shows that the sum of the individual cost
changes from $(q,h)$ is at most $C(q',h')-C(q,h)$. Since one list works
for all partitions, we can choose the blocks later, for instance
by collecting increments whose labels sum to zero. The lists
serve only in the analysis of unknown optima.

\statementspace[4]
\begin{lemma}[Splitting and interpolation]\label{gra:split}
Every TU-realizable table has the splitting property. For any table
with this property and any two finite entries $(q,h),(q',h')$, the
following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In any splitting list for these two entries, and in any list of
      unit transfers conformal to $q'-q$ with sum $q'-q$, the multiset of
      nonzero trace increments is determined by $q'-q$.
            They are all of the form $e_i-e_k$ with the same $i$, or all with the same $k$.
\item For every $q''\in W$ coordinatewise between $q$ and $q'$ there
      exist $h_1,h_2\in G$ with $h_1+h_2=h+h'$ and
      \begin{equation}\label{gra:exchange}
        C(q'',h_1)+C(q+q'-q'',h_2)
            \ \le\ C(q,h)+C(q',h').
            \end{equation}
\item Splitting persists under restriction of the trace to a coordinate box meeting $\Omega$,
      translation of the trace in $W$, and addition of affine functions
      of the trace to the cost and the label, respectively. Here an
      affine label function is a homomorphism $W\to G$ plus a constant.
\end{enumerate}
\end{lemma}

\begin{proof}
For a TU realization choose minimizing lifts $(z,q),(z',q')$
of $(q,h)$ and $(q',h')$. By \cref{lem:circuit} their difference
is a conformal sum of circuits, counted with multiplicity.
For each circuit $(v,t)$ record the increment $(t,\tilde\gamma^\top v)$.
The condition on the kernel in \cref{def:realization}
gives $t\in W$, and its entries belong to $\{0,\pm1\}$. Thus $t$
is either zero or a unit transfer.

For any partition, let $v_\nu$ denote the sum of the internal components
in block $\nu$. Adding just the circuits in that block to $(z,q)$
stays in the box by conformality and realizes $(q,h)+d_\nu$. Hence
\[
     C((q,h)+d_\nu)-C(q,h)\le \tilde c^\top v_\nu .
\]
Summing over the blocks gives \eqref{gra:partition} since
$\sum_\nu v_\nu=z'-z$.

Now assume only the splitting property. A nonzero vector of $W$
has either just one positive coordinate or just one negative
coordinate. If, for instance, $q'-q$ has a unique positive coordinate
$i$, every nonzero trace increment is $e_i-e_k$ for some $k\ne i$.
There must be exactly $q_k-q'_k$ such transfers for each $k$.
This proves (i), with the other case obtained by reversing signs.

To reach $q''$, take just $q_k-q''_k$ of these transfers for each
$k\ne i$. The common coordinate then has the required value since
the sum is zero. Use the same rule with signs reversed in the other
case, or the empty selection if $q=q'$. Apply \eqref{gra:partition}
to the selected increments and their complement. This proves (ii),
including the sum of the labels.

For (iii), all partial traces lie between the two original traces, proving the
restriction claim. Under affine changes, translate the starting entry
and apply the linear part of the change to each increment. The affine
cost terms added on the two sides of \eqref{gra:partition} agree.
\end{proof}

\begin{definition}[Moves]\label{def:moves}
In either problem of \cref{sec:bags}, with tables satisfying the
splitting property, let $X$ and $X'$ be feasible assignments without the label
constraint, with a finite entry at each table.
Suppose the change from $X$ to $X'$ in arc values, potentials, and
traces is a conformal sum of vectors with entries in $\{0,\pm1\}$
that satisfy the homogeneous equations, including $q_1+q_2+q_3=0$ for
each trace. Fix at each table a splitting list from its entry in $X$ to its entry in $X'$. By \cref{gra:split}(i), the summands' nonzero trace changes at the table are unit
transfers with the same multiset as the splitting list's nonzero trace increments.
Match the two bijectively by equal trace. Call each summand together with its matched
increments a \emph{move}, and each increment of zero trace a move on
its own; a move changes the label by the arc labels of its summand plus
the labels of its increments.
Equal summands or increments give distinct moves. Applying a set $\mathcal M$ of moves to $X$ adds the summands in $\mathcal M$ to the
arc values and potentials and the increments in $\mathcal M$ to the table
entries.
\end{definition}

\begin{lemma}[Pairing transfers with table increments]\label{lem:pairing}
Let $X,X'$ and the moves be as in \cref{def:moves}.
Then for every set $\mathcal M$ of moves, applying $\mathcal M$
to $X$ and applying the other moves to $X$ give two assignments
whose costs sum to at most $\operatorname{cost}(X)+\operatorname{cost}(X')$.
In particular, if $X$ is optimal without the label constraint,
applying any set of moves to $X$ costs at most $\operatorname{cost}(X')$.
\end{lemma}
\begin{proof}
Applying $\mathcal M$ and its
complement separately to $X$ gives two assignments, since conformality
preserves the bounds and the two blocks at each table supply the
required entries. Apply \eqref{gra:partition} at each table with the
two blocks $\mathcal M$ and its complement; with linearity on the arcs, the two
costs sum to at most $\operatorname{cost}(X)+\operatorname{cost}(X')$.
If $X$ is optimal without the label constraint, the complement costs
at least as much as $X$, so $\mathcal M$ costs at most $\operatorname{cost}(X')$.
\end{proof}

\subsection{Describing feasible and optimal traces by intervals}

The interpolation in \eqref{gra:exchange} lets us describe
all feasible traces by three intervals. Recall that $f(q)=\min_h C(q,h)$.

\statementspace[4]
\begin{lemma}[Trace boxes]\label{gra:hull}
For a nonempty finite set $S\subset W$ put
\[
   \operatorname{box}_W(S)
   =\{q\in W:\min_{u\in S}u_i\le q_i\le\max_{u\in S}u_i
                    \text{ for }i=1,2,3\}.
\]
If $C$ satisfies the splitting property, then
$\Omega=\operatorname{box}_W(\Omega)$ and each coordinate has
width at most $|\Omega|-1$. For every affine function $\vartheta$,
the minimizers of $f-\vartheta$ also fill their box in $W$.
\end{lemma}

\begin{proof}
Both sets $S$ under consideration contain every trace lying
coordinatewise between two members. For $\Omega$ this follows
directly from \eqref{gra:exchange}. For minimizers, apply that
inequality after subtracting $\vartheta$. Both outputs must
then be minimizers. The width bound follows since partial sums
in a splitting list between extremizers visit every intermediate
integer in the given coordinate.

Translate a point of the box to zero. We must show $0\in S$.
We can find $x\in S$ with $x_1=0$ by following a splitting
list between first-coordinate extremizers. All partial traces
stay between these two, hence in $S$. If $x=0$ we are done. By symmetry we may
assume $x_2>0>x_3$. Choose $a,b\in S$ with $a_2\le0\le b_3$.
If zero lies between $x$ and either of them we are done.
Otherwise $a_3<0<b_2$, so $a_1>0>b_1$ by the zero sums.
Thus zero lies between $a$ and $b$.
\end{proof}

\subsection{Solving the two problems without the label constraint}

\begin{lemma}[Optimization without a label constraint]\label{gra:uncolored}
Consider either problem of \cref{sec:bags} with tables satisfying
the splitting property. We allow additional integral intervals on
the trace coordinates. In the potential problem we also allow integral
bounds on the potentials.
There is a deterministic strongly polynomial algorithm for
either problem without the label constraint. In the feasible case it
returns an optimal integral assignment, the optimal cost, and optimal
dual multipliers $\pi$ of the linking equations of its LP
relaxation: flow conservation, or the identification of the traces
with triples of potential differences. At the traces of this
assignment any choice of minimizing labels is optimal.

\end{lemma}

We first solve a linear relaxation. Its dual multipliers give
intervals that contain every optimum, and a second LP recovers
an integral assignment in these intervals.

Restrict each table to its trace intervals and reject any empty domain; the restricted tables keep the splitting property by \cref{gra:split}\textup{(iii)}. Write
$y\in P$ for the interval constraints on the flows or anchored
potentials, including bounds on potential differences in the latter case.
The remaining equations have the form
\[
                Dy+\sum_j D_jq_j=b,
\]
where $D=\partial$ and $D_j=\partial_j$ in the flow problem. In the
potential problem these equations identify the traces with the
triples of potential differences.

For real $y\in P$, allow a probability distribution $\varrho_j$
on each $\Omega_j$. In the linking equations replace $q_j$ by
its mean $\bar q_j$ and minimize
\[
             c^\top y+\sum_j\sum_{q\in\Omega_j}\varrho_{j,q} f_j(q),
\]
where $c$ is indexed like $y$ and $c^\top y$ is the total arc cost, written as a linear function of the potentials in the potential problem. Choosing a reference
trace $q_j^0$ and moving it to the right-hand side leaves only
coefficients from the differences $q-q_j^0$ in the mean
$\bar q_j=q_j^0+\sum_q\varrho_{j,q}(q-q_j^0)$.
By \cref{gra:hull} each difference has magnitude at most
$|\Omega_j|-1$ per coordinate. Thus \cref{lem:lp} applies,
and the bounds on $y$ and the probability vectors ensure a
finite optimum unless infeasibility is detected.

\begin{stepclaim}[Intervals from the dual]\label{claim:dualintervals}
Given an optimal primal-dual pair for this LP, we can tighten
the intervals defining $P$ and those on the traces so that $y$ and the mean
traces of the primal optimum satisfy the new bounds. For integral
$y\in P$ and $q_j\in\Omega_j$ satisfying the linking equations,
the cost $c^\top y+\sum_j f_j(q_j)$ equals the LP value exactly
when the tightened intervals hold.
\end{stepclaim}
\begin{proof}
Choose optimal dual multipliers, $\pi$ for the linking equations and others for the interval constraints defining $P$,
with sign so that we add $\pi^\top(b-Dy-\sum_jD_j\bar q_j)$
to the objective. The resulting minimization separates over $P$
and the simplices, and strong duality makes its minimum the
original LP value. Thus a feasible LP point is optimal exactly when
\begin{equation}\label{gra:tilt}
\begin{aligned}
  y &\in \operatorname*{arg\,min}_{z\in P} (c^\top-\pi^\top D)z,\\
  \operatorname{supp}\varrho_j &\subseteq
              \Omega_j^*:=\operatorname*{arg\,min}_{q\in\Omega_j} \bigl(f_j(q)-\pi^\top D_jq\bigr)
          \quad\text{for all }j .
\end{aligned}
\end{equation}
By complementary slackness the first condition amounts to fixing
every interval end, on a coordinate or on a potential difference,
with nonzero multiplier; those multipliers are dual optimal for the minimization over $P$. For the second,
\cref{gra:hull} gives $\Omega_j^*=\operatorname{box}_W(\Omega_j^*)$, so we
retain just the coordinate intervals of these trace boxes.
The means satisfy those intervals. For integral traces the
intervals and the zero sums are equivalent to membership in
$\Omega_j^*$, so taking the point masses at the chosen traces proves
both directions of the claim.
\end{proof}

\begin{proof}[Proof of \cref{gra:uncolored}]
Solve the relaxation, reporting infeasibility if it has no solution.
Otherwise apply \cref{claim:dualintervals}. In the flow problem
the resulting constraints describe a network flow. For each
table, send the trace coordinates along arcs from the terminals
to a new vertex of balance zero. In the potential problem substituting $q_j=Q_j(\phi)$ satisfies the
zero-sum equations identically, leaving bounds on potentials
and on their differences. Both matrices
are TU since an incidence matrix and its transpose are TU, and
repeating, negating, or inserting zero rows and imposing coordinate bounds preserve
this property. 

An optimal vertex of this bounded feasibility problem, obtained
by \cref{lem:lp} with zero objective, is therefore integral. Its traces lie in $\Omega_j^*\subseteq\Omega_j$ by the zero-sum equations and the trace intervals. By \cref{claim:dualintervals} it attains the
LP value, and the same claim now characterizes all integer optima.
Choose any minimizing label at each trace. Both LPs have matrices of polynomial size, and the
remaining operations are scans and comparisons on the given
tables and polynomial-length LP solutions.
\end{proof}

\section{The TU algorithm (proof of Theorem~\ref*{thm:tu})}\label{sec:assembly}

\paragraph{Sketch of the proof.}
By \cref{thm:tree}, $T$ is built along a tree of simpler systems
whose solutions must agree on the traces of the marker sets along
the edges of the tree. \Cref{lem:joint} gives one TU system that
contains all these traces as variables, so proximity
(\cref{lem:local}) bounds every trace at once around an
optimum without the label constraint (\cref{claim:treebox}). The algorithm then
computes the tables from the leaves to the root
(\cref{claim:treeupdate}), solving each node by
\cref{thm:cographic,thm:graphic} or by dynamic programming, and
reconstructs an optimum from the root down.

\subsection{The signed decomposition theorem}

Each node of the decomposition tree carries a homogeneous system
of equations. We refer to the columns of a node's matrix as its
elements. Every original column of $T$ belongs to exactly one
node. The additional elements, called \emph{virtual} elements,
allow neighboring nodes to impose consistency conditions on
their solutions.

Each edge of the tree has a \emph{marker set}, which is empty, a singleton, or an ordered triple. Its two endpoints each have a
copy of the marker set, and all these copies partition the
virtual elements.

For a marker triple, we require that the dependences supported
on it form the line spanned by $(1,1,1)$. Thus adding the same
integer to all three coordinates $a_1,a_2,a_3$ preserves the
equations at the node. We can describe the triple up to this
shift by its trace, here the vector of differences
\begin{equation}\label{eq:trace}
    q=(a_1-a_3,\ a_2-a_1,\ a_3-a_2)\in W .
\end{equation}
The trace of a singleton is its coordinate and that of an empty
marker set is empty. Two copies of a marker set \emph{match}
if they have identical traces. For triples this means that the
coordinates agree after a common shift on one side. Disjointness
lets us perform these shifts independently. A \emph{matched} integer
kernel vector of the tree is a choice of an integer kernel vector at
every node such that the two copies of each marker set match.

A \emph{circulation} has zero net outflow at every vertex, and a tension
records differences of endpoint potentials as in \eqref{eq:tension}.

\begin{theorem}[Signed decomposition]\label{thm:tree}
From an explicit $p$ by $N$ TU matrix $T$ with $N\ge1$ one can
construct in $(p+N)^{O(1)}$ deterministic bit operations a tree
as above with $O(N)$ nodes and element occurrences. Projecting its
matched integer kernel vectors to the original elements gives exactly
$\ker_{\Z}T$. The system at each node is one of the following.
\begin{enumerate}
\item A circulation kernel on a loopless directed multigraph.
      Every marker triple is a directed triangle whose
      arcs occur in the given order.
\item A tension kernel on a connected loopless directed multigraph.
      Every marker triple is a \emph{star}: the three arcs at a vertex of degree three, directed toward it, with three distinct neighbors.
\item The kernel of an explicit TU matrix of rank at most five.
      In this case there are no marker triples.
\end{enumerate}
The kernel identities hold over the reals as well.
\end{theorem}

The tree and the star requirement have precedents in regular
matroid theory. Gurjar and Vishnoi~\cite[Lemma~3.7]{GV} state the
unordered tree decomposition, without the star condition.
For $3$-connected matroids, Aprile and Fiorini
\cite[Theorem~3, Lemma~B.6, and Proposition~C.1]{AF}
preserve previously designated triangles and expose stars in
cographic pieces. Chandrasekaran, Chekuri, and Zhu use the general
tree with the star condition and triangle--star
transformations \cite[Definition~12, Lemma~8, Remark~3, and Section~4]{CCZ}.

Our optimization argument needs a map in the given signed
integer coordinates, both ways across every tree edge. We give the
construction in \cref{app:tree,app:stars}. First decompose the
columns modulo two, finding the partitions by submodular
minimization. Seymour's theorem classifies the resulting pieces,
and the choice of partitions forces the star condition on the
simplified graphs. Once we have a TU system with the right
binary kernel, a single choice of signs on the original columns
recovers the required kernel over the integers.

\subsection{A joint TU system for all traces}

\begin{lemma}[Replacing the marker sets at one node]\label{claim:singletrace}
At a single node we can replace all marker set coordinates by
their traces and obtain a TU system. Every solution of this
system lifts to a solution at the node, and every solution at the node gives one of this system by taking traces. If the given solution is
integral, the lift can be chosen integral as well.
\end{lemma}
\begin{proof}
The two graph cases use opposite operations, shown in
\cref{fig:transform}.

\begin{figure}[!b]
\centering
\begin{tikzpicture}[scale=.92,>=Stealth, every node/.style={font=\small},
 edge/.style={ink,thick,->}, port/.style={accent,very thick,->,shorten >=2pt}]
\foreach \u in {0,7.3}{
 \begin{scope}[xshift=\u cm]
 \coordinate (v1) at (0,1.57);
 \coordinate (v2) at (-1.54,-.96);
 \coordinate (v3) at (1.54,-.96);
 \ifdim \u pt=0pt
 \draw[edge] (v1)--node[left,xshift=-1mm]{$a_1$}(v2);
 \draw[edge] (v2)--node[below]{$a_2$}(v3);
 \draw[edge] (v3)--node[right,xshift=1mm]{$a_3$}(v1);
 \else
 \fill[rust] (0,0) circle (2pt);
 \draw[port] (v1)--node[right]{$q_1$}(0,0);
 \draw[port] (v2)--node[above left,inner sep=1pt]{$q_2$}(0,0);
 \draw[port] (v3)--node[above right,inner sep=1pt]{$q_3$}(0,0);
 \fi
 \foreach \i in {1,2,3}{\fill[ink](v\i)circle(2pt);}
 \node[above] at (v1){$v_1$};
 \node[left] at (v2){$v_2$};
 \node[right] at (v3){$v_3$};
 \end{scope}
}
\draw[->,ink] (2.27,.58)--node[above]{flows}(5.03,.58);
\draw[<-,ink] (2.27,-.22)--node[below]{tensions}(5.03,-.22);
\end{tikzpicture}
\caption{For flows the star reproduces the net outflow of the
triangle, with $q_i=a_i-a_{i-1}$ (cyclic indices). For
tensions the roles swap: the star carries $a_1,a_2,a_3$, and the
triangle, oriented oppositely with arcs $v_1\to v_3,v_2\to v_1,v_3\to v_2$,
carries $q_1,q_2,q_3$ in the order of \eqref{eq:tension}.}
\label{fig:transform}
\end{figure}

\paragraph{From a triangle to a star.}
At a circulation node let $v_i$ be the tail of arc $i$ in the
ordered triangle, with cyclic indices. The net outflow at
$v_i$ along the triangle is $a_i-a_{i-1}=q_i$. Replace the
three arcs by a star with an arc of value $q_i$ from $v_i$
to a new center. Balance there enforces $q\in W$.
Conversely $a=(0,q_2,-q_1)$ realizes $q$.

\paragraph{From a star to a triangle.}
At a tension node write $v_i$ for the neighbor of the center
on its $i$th arc. Since the arc enters the center $z$, we have
$a_i=\phi(z)-\phi(v_i)$ and $q_i=\phi(v_{i-1})-\phi(v_i)$.
Delete the center and replace its arcs by
$v_1\to v_3,v_2\to v_1,v_3\to v_2$. Their tensions
are precisely $q_1,q_2,q_3$.
A potential on the retained vertices extends by giving the deleted
center value zero. The centers of different such stars cannot be
adjacent, since each center has degree three and the stars are edge-disjoint. Thus the replacements
preserve connectivity.

\paragraph{Local TU descriptions.}
These are TU kernels. For circulations use the incidence matrix.
For tensions, order the arcs of a spanning tree first, then the
other arcs. Delete one vertex row of the incidence matrix, leaving
$[L\ N']$ with $L$ the tree block. Then $P=L^{-1}N'$ is a network
matrix, hence TU. The tensions are exactly
the vectors in the kernel of $[-P^\top\ I]$. One recovers a potential
by integrating the differences along the tree, which preserves
integrality. Singletons need no replacement, so the bounded-rank
systems are unchanged.
\end{proof}

\Cref{claim:treebox,claim:treeupdate} below and the proof of \cref{thm:tree} in \cref{app:stars} use the following lemma.

\begin{lemma}[Joint TU system]\label{lem:joint}
Let a tree have node types and marker sets as in \cref{thm:tree};
nothing is assumed about its projection to the original elements.
For a connected subtree, let its
variables be the original elements at its nodes, the traces on edges leaving the
subtree, and one trace for each edge inside it. Then the integer vectors
in these variables obtained from matched integer solutions of the
nodes of the subtree are exactly the integer kernel of a TU matrix
$[-P\ \ I]$. The same holds over the reals, and in both cases after
projection to any subset of the variables. In all these cases the columns of $P$ can be indexed by any set $J$ of
coordinates whose coordinate functionals form a basis on the span of
the vectors.
\end{lemma}

\begin{proof}
Use the systems of \cref{claim:singletrace}. We show by tree
induction that every integral solution is a conformal sum of
solutions with entries in $\{0,\pm1\}$. At one node this is
\cref{lem:circuit}, counting multiplicities.

Cut a tree edge and decompose the restrictions to the two sides.
The lists of nonzero traces on the cut agree up to order.
For an empty marker set both lists are empty. For a singleton this follows from conformity. For a triple,
both lists consist of unit transfers conformal to the trace on the cut and summing to it. A nonzero vector of $W$ has a unique positive or a unique negative coordinate, so the two lists agree up to order. Pair equal traces and join each pair,
counting the shared trace once. Extend summands of zero trace
by zero. This gives the required conformal sum.

Let $\Lambda$ be the set of these integral solutions, or its
projection to a subset of the variables. The same property holds
for $\Lambda$. Lift a vector of $\Lambda$ to an integral solution,
decompose the lift, and project each summand. Discard zero
projections. The remaining summands are still conformal since
projection just forgets coordinates.

Choose any basis $J$ of coordinate functionals
on the rational span of $\Lambda$. For each $i\in J$, some vector of
$\Lambda$ restricts on $J$ to a positive multiple of $e_i$, by clearing
denominators. One conformal summand therefore restricts to $e_i$.
Thus, up to reordering,
\[
              \Lambda=\{(x,Px):x\in\Z^J\}
\]
for an integral matrix $P$.

Let $J'$ be the rows of a nonsingular square block of full column
size in $\binom{I}{P}$. The argument above applies to $J'$ in place
of $J$, so $\Lambda$ projects onto $\Z^{J'}$. Thus the block maps $\Z^J$
onto $\Z^{J'}$ and has determinant $\pm1$. Every minor of $P$ completes
by identity rows to a maximal minor. Hence $[-P\ I]$ is TU.
The real statement follows since the local equations are rational.
One finds $J,P$ by elimination on the stacked equations.
\end{proof}

\subsection{Bounding the variables and all traces at once}

By \cref{cor:center} we may take $b=0$, with zero optimal for the working objective
before imposing the label, and all variable bounds in
$[-(m-1),m-1]$. The tree of \cref{thm:tree} introduces new
variables, namely the traces. Give them zero cost, zero label,
and initially no bounds.

\begin{stepclaim}[Simultaneous proximity]\label{claim:treebox}
If the target is attainable, there is an optimum in which
all traces lie coordinatewise in
\begin{equation}\label{eq:width}
                      [-(m-1),m-1] .
\end{equation}
\end{stepclaim}
\begin{proof}
By \cref{thm:tree,lem:joint} the joint TU system projects exactly
to the given system. Its origin, including all traces, is optimal
before imposing the label. Apply \cref{lem:local} at this origin.
\end{proof}

We impose \eqref{eq:width} once, before computing any conditional
minimum.

\subsection{Computing one table from its children}

Root the tree. For a node $j$ let $C_j(q,h)$ be the minimum
cost in its subtree at trace $q$ on the edge to its parent and
total subtree label $h$. Only original elements contribute to
cost and label. At the root, and at a node whose parent edge has an
empty marker set, the trace is empty. Encode a singleton
of value $w$ by $\epsilon(w)=(w,-w,0)$ and the empty trace by $(0,0,0)$.

\begin{stepclaim}[Table computation]\label{claim:treeupdate}
Every $C_j$ is TU-realizable. Given the tables of the children
of $j$, we can compute $C_j$ in strongly polynomial time for fixed
$G$. For each finite entry we can also find an attaining local
assignment and the corresponding entry of each child.
\end{stepclaim}
\begin{proof}
Apply \cref{lem:joint} to the subtree at $j$, counting all internal
traces among its internal variables. For a singleton $w$, the encoding adds variables $q_1,q_2,q_3$ and rows $q_1-w=0$, $q_2+w=0$, $q_3=0$. First adjoining the rows $-e_w$, $e_w$, and $0$ preserves TU, and then adjoining the unit columns of $q_1,q_2,q_3$ preserves it as well; the rows force $q=\epsilon(w)$. For an empty trace the rows are $q_i=0$. The origin witnesses
feasibility at trace and label zero, and \cref{gra:split} applies
to every child table.

An entry is $+\infty$ unless its trace $q$ lies within \eqref{eq:width} and has the form the parent edge allows: a member of $W$ for a triple, $\epsilon(w)$ for a singleton, and $0$ for an empty marker set or the root. Fix $h$ and such a trace $q$. Once the child traces and labels are specified, the
subtrees are independent. Every solution costs at least the local
cost plus the sum of the selected child minima. Conversely,
matching traces suffice to join any minimizing child assignments
to a compatible local solution. We minimize this sum in one of
three ways, according to the node.

\paragraph{Circulation node.}
Remove all virtual arcs. The remaining arcs keep their bounds,
costs, and labels. For a child triangle place its table at
$(v_1,v_2,v_3)$, since its trace equals its deleted net
outflows. For a singleton $u\to v$ use the triple $(u,v,v)$.
In this encoding $\epsilon(w)$ contributes net outflow $w$ at $u$ and
$-w$ at $v$. An empty marker set may use any triple of coincident
vertices, adding an isolated vertex if necessary.

Use minus the deleted outflow of the fixed parent trace as the
balance vector, taking zero when the parent trace is empty. Since every triple trace
lifts by \eqref{eq:trace}, this restores the original balances
and we can compute the entry by \cref{thm:graphic}.

\paragraph{Tension node.}
Replace every virtual star by a triangle and place child $i$'s table
at the star's neighbors $(v_1,v_2,v_3)$; the new arc values give its trace $q'=Q_i(\phi)$. Impose the bounds \eqref{eq:width} on these arcs. For the edge to the parent,
fix the arc values at the prescribed trace $q$.

Retain a virtual singleton $u\to v$ with the trace bounds or the
prescribed parent value. For a singleton child $i$ use the triple
$(u,v,v)$, which gives $Q_i(\phi)=\epsilon(\phi(v)-\phi(u))$. All virtual arcs carry zero cost and label.
Anchor any remaining vertex and place children with empty
marker sets there. The star replacements preserve connectivity
and allow potentials to be lifted, so \cref{thm:cographic}
gives the required minimum.

\paragraph{Bounded-rank node.}
Retain a basis of at most five equations and process the columns
one at a time, recording the contribution $d$ to their left-hand
sides, label $g$, and cost $c'$ of each possible choice. For an original
element the choices are the integers in its restricted interval.
For a singleton child they are the finite entries of its table
at the corresponding local values; for a singleton on the parent
edge the only choice is its fixed value, at zero cost and label. Treat each child with an empty
marker set as one further step with $d=0$, whose choices are the finite entries of its table.

Store the least cost $\hat C(y,h')$ at partial left-hand side $y$ and
partial label $h'$. Initialize $\hat C(0,0)=0$ and all other entries at
infinity. Update by
\[
          \hat C_{\mathrm{new}}(y,h')=
               \min_{(d,g,c')}\{\hat C(y-d,h'-g)+c'\},
\]
keeping a predecessor at every finite state. If the node is processed in $n_j$ steps, $y$ lies in $[-n_j(m-1),n_j(m-1)]^5$ after padding with zeros,
since each matrix coefficient is $0$ or $\pm1$. Read the answer
at zero left-hand side and the required label.

In all three cases we store the chosen options for finite entries.
There are at most $m(2m-1)^2$ entries to compute since the third
trace coordinate is determined by the first two. The two graph
algorithms and the bounded-rank recurrence give the stated bound.
\end{proof}

\subsection{Reconstructing an optimum}

\begin{proof}[Proof of \cref{thm:tu}]
By \cref{cor:center} it suffices to solve the bounded problem.
Construct the tree by \cref{thm:tree}, impose \eqref{eq:width}
by \cref{claim:treebox}, and process the nodes from the leaves
to the root by \cref{claim:treeupdate}. Induction gives the
exact minimum at each trace and label in the restricted system.
If the root entry for $r$ is infinite, report infeasibility.
Otherwise follow the stored choices down the tree to recover
an optimum.

There are $O(N)$ nodes and marker sets. Each table has bounded size
for fixed $m$, so after discarding isolated vertices of balance zero that appear in no table
each graph call has size $O_m(N+1)$, where the constant depends only on $m$. Hence the total operation
count is polynomial. Scale the original costs to integers once. Every
finite cost passed to a parent is a sum of at most $N$ original
cost contributions, each of magnitude at most $(m-1)\norm{c}_\infty$,
so all cost encodings stay polynomial in the original length.
\end{proof}

\begin{corollary}[Inequalities and coordinate bounds]\label{cor:ineq}
An explicit TU system of integral inequalities and equations, with
arbitrary integral coordinate bounds and a prescribed label in a
fixed finite abelian group, admits the same algorithm and outputs.
\end{corollary}
\begin{proof}
Add nonnegative integral slack variables of zero cost and label to
inequalities. Unit columns preserve TU. Projection preserves feasibility
and optimality, and an improving direction has an improving projection.
\end{proof}

\section{The algorithm for vertex potentials}\label{sec:cographic}

We prove \cref{thm:cographic}, which solves the tension nodes
of \cref{sec:assembly}.

\begin{theorem}[Optimization over potentials]\label{thm:cographic}
For each fixed finite abelian group, the potential problem
\eqref{eq:bag}--\eqref{eq:tension} with explicit tables satisfying
\cref{gra:splitdef} is solvable in deterministic strongly polynomial
time. It returns optimizing integral potentials, traces, and labels,
or reports infeasibility.
\end{theorem}

\paragraph{Sketch of the proof.}
For transposed network matrices, N\"agele, Santiago, and Zenklusen~\cite[Section~4.2]{NSZ} encoded a chain of cuts as a member of a lattice. The feasibility reduction was later extended to finite abelian groups~\cite[Theorem~9]{NNSZ}. Here we also need to account for the costs and labels of the table entries.
By pairing transfers with table increments (\cref{lem:pairing}), \cref{lem:levels} restricts every vertex to $2m-1$ consecutive
potential values. Each table then depends on the initial segments
of three chains, as required by the theorem on minimization
with tables in the companion paper \cite[Theorem~6.2]{Companion}.
\Cref{lem:uncross} supplies the remaining hypothesis of that
theorem: the cost is submodular, and uncrossing two choices of table
entries raises their penalties by at most the submodularity slack.

\subsection{A bound on the number of potential levels}

\begin{lemma}[Bounded change of potentials]\label{lem:levels}
For tables satisfying \cref{gra:splitdef}, let $\phi^0$ be any optimal potential without the label constraint. If the prescribed label is attainable,
there is an optimal potential $\phi^*$ for that label satisfying
\[
                 \norm{\phi^*-\phi^0}_\infty\le m-1 .
\]
\end{lemma}
\begin{proof}
Give each table at $\phi^0$ a minimizing label, and compare this assignment with an optimal assignment at the target. The equations \eqref{eq:tension} in
$(\phi,x,(q_j)_j)$ are TU. Apart from the unit columns for $x$ and
$q$, every row is $e_v-e_u$ for an arc $uv$ or for a pair of terminals
of a table, or zero if the terminals coincide. So the matrix is the
transpose of an incidence matrix with unit columns adjoined. Fix the anchor by a unit row.
By \cref{lem:circuit} decompose the difference into conformal
circuits, whose entries lie in $\{0,\pm1\}$, and apply
\cref{lem:pairing}.
Retain a shortest set of these moves with the same total label change.
Its partial sums are distinct, so it has at most $m-1$ moves.
This gives the target at no higher cost and changes each
potential by at most $m-1$.
\end{proof}

\subsection{Submodularity and the cost of prescribing labels}

For the reduction to submodular minimization, separate the cost
of the potential from the penalty for prescribing a label at each
table.

Write $\mathcal D$ for the integral anchored potentials satisfying
the arc bounds and $Q_j(\phi)\in\Omega_j$ at every table. Define
$c(\phi)$ to be the minimum cost at $\phi$ without the constraint
on the total label. Since the tables can then be minimized
independently,
\[
    c(\phi)=\sum_{uv\in E} c_{uv}\cdot(\phi(v)-\phi(u))
               +\sum_j f_j(Q_j(\phi)).
\]
At table $j$ and trace $q$, the penalty of choosing $h$ is
$p_j(q,h)=C_j(q,h)-f_j(q)$ for finite entries. We will write simply
$p_j(\phi,h)$ when the argument is $Q_j(\phi)$.

\begin{lemma}[Uncrossing with penalties]\label{lem:uncross}
For tables satisfying \cref{gra:splitdef}, the family $\mathcal D$ is closed under componentwise minimum and maximum,
and $c$ is submodular on $\mathcal D$. More precisely, for $\phi_1,\phi_2\in\mathcal D$ write $\phi_1\wedge\phi_2$ and
$\phi_1\vee\phi_2$ for their componentwise minimum and maximum. At a table $j$, take labels $h,h'$ with finite costs at
$\phi_1,\phi_2$, respectively; there are labels $h_\wedge,h_\vee$ at $\phi_1\wedge\phi_2,\phi_1\vee\phi_2$ with
$h_\wedge+h_\vee=h+h'$ and
\begin{align*}
 p_j(\phi_1\wedge\phi_2,h_\wedge)+p_j(\phi_1\vee\phi_2,h_\vee)\le{}&
 p_j(\phi_1,h)+p_j(\phi_2,h')\\
  &+ c(\phi_1)+c(\phi_2)-c(\phi_1\wedge\phi_2)-c(\phi_1\vee\phi_2).
\end{align*}
\end{lemma}
\begin{proof}
Any inequality $\phi(u)\le\phi(v)+b$ true for two potentials
is true for their minimum and maximum. Thus each potential
difference at $\phi_1\wedge\phi_2,\phi_1\vee\phi_2$ lies between the corresponding
differences at $\phi_1,\phi_2$. Their sum is unchanged since
$\phi_1\wedge\phi_2+\phi_1\vee\phi_2=\phi_1+\phi_2$.

Thus the arc bounds persist. At each table apply \cref{gra:split}(ii)
with $q''=Q_j(\phi_1\wedge\phi_2)$, whose complementary trace is $Q_j(\phi_1\vee\phi_2)$.
This proves domain closure and gives labels $h_\wedge,h_\vee$ with the required
sum and
\[
 C_j(Q_j(\phi_1\wedge\phi_2),h_\wedge)+C_j(Q_j(\phi_1\vee\phi_2),h_\vee)
     \le C_j(Q_j(\phi_1),h)+C_j(Q_j(\phi_2),h').
\]
Using minimizing input labels proves submodularity of $f_j\circ Q_j$.
The arc cost is modular, so $c$ is submodular as well. For arbitrary
input labels subtract the two output minima from the displayed
inequality. This gives the penalty bound with the submodularity
slack of $f_j\circ Q_j$ alone, which is at most the slack of $c$.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:cographic} by submodular minimization}

\begin{proof}
Compute $\phi^0$ by \cref{gra:uncolored}, stopping if infeasible.
For $m=1$ this solves the problem. Otherwise restrict each potential
to the interval of radius $m-1$ about $\phi^0(v)$, which suffices
by \cref{lem:levels}.

\paragraph{The ring family.}
Represent $\phi(v)$ by the first $\phi(v)-\phi^0(v)+m-1$ elements
of a chain of length $2(m-1)$, selecting exactly $m-1$ elements
at the anchor. Since intersection and union implement minimum
and maximum, \cref{lem:uncross} makes this a ring family with
submodular cost $c$. Requiring or forbidding an element imposes
a lower or upper bound on its potential, so \cref{gra:uncolored}
implements minimization without the label constraint on every such
restriction,
including the test for emptiness.

\paragraph{Labels chosen at tables.}
We use the theorem on minimization with tables of the companion
paper \cite[Theorem~6.2]{Companion} in the following form, with our
submodular $c$ in the role of the submodular function $f$ there.
\begin{itemize}
\item A ring family on a finite ground set with \emph{chains}: ordered
      lists of elements that every member meets in an initial segment.
\item An additive label in $G$ on the selected elements and a constant offset.
\item Tables, each depending on the tuple of lengths of the selected initial
      segments on a bounded number of chains; this tuple is its \emph{pattern}. At each
      pattern that occurs a table offers a finite list of options, each a
      label in $G$ with a nonnegative penalty, among them a default of
      penalty zero.
\item For options chosen at a table for two members, the table offers
      options at their intersection and union with the same sum of
      labels and with penalties summing to at most the two old
      penalties plus the submodularity slack of $c$, as in \cref{lem:uncross}.
\item An oracle that minimizes $c$ over the members containing given
      elements and avoiding others, or reports that there is none.
\end{itemize}
For fixed $G$ and a fixed bound on the chains per table, the theorem minimizes $c$ plus penalties for a
prescribed label with polynomially many oracle calls and strongly polynomial overhead.
It returns a minimizing member and the chosen option at each table, or reports infeasibility.

Here each table reads at most three chains. For every tuple of
lengths giving a trace in its domain, list as options all labels of finite penalty, with their penalties $p_j$, designating a minimizing label as
the default. Other patterns never occur, and \cref{lem:uncross}
is exactly the required inequality.

The lower corner $\phi^0-(m-1)\mathbf1$ has the same arc
differences as $\phi^0$, so use their total label as the offset.
Each selected element at $v$ raises $\phi(v)$ by one and therefore
receives the sum of $\gamma$ over the arcs entering $v$ minus the
sum over the arcs leaving $v$.
This gives \eqref{eq:bag}, with the potentials recovered from
the selected lengths. By \cref{lem:levels}, a report of infeasibility holds for the original problem as well. Each table uses at most $(2m-1)^3$ patterns,
and each oracle call computes bounds directly from $\phi^0$,
the input bounds, and chain indices. These numbers and all
penalties have polynomial bit length, giving both complexity bounds.
\end{proof}

\section{Cycle packings and missing gains (proof of Theorem~\ref*{thm:subgroup})}\label{sec:walls}

This section proves \cref{thm:subgroup}, which the flow algorithm of
\cref{sec:gra:packing,sec:graphic} uses. Sending one unit of flow
around a directed cycle preserves every vertex balance and changes the
label by the sum of the arc labels. Before taking costs into account,
we study the changes attainable by several such cycles on disjoint
sets of vertices.

Let $D$ be a finite directed multigraph with arc labels $\gamma_e$
in a finite abelian group $G$. We allow loops and parallel arcs.
The \emph{gain} $\gamma(P)$ of a directed walk $P$ is the sum of its arc labels,
counted with multiplicity. A \emph{packing} is a collection of
vertex-disjoint simple directed cycles, and $\Sigma(D)$ is the set of
total gains of packings in $D$, including zero for the empty packing (\cref{sec:introip}).

\paragraph{Sketch of the proof.}
Cut a packing where it passes between two regions of $D$. On
one side we see disjoint paths and cycles, while the other side
must provide disjoint return paths and perhaps additional cycles.
The pairing of the ends is immaterial, since any pairing yields
a union of disjoint directed cycles. So we can study the gains
available on the two sides separately. \Cref{wall:open} shows that if
the gains of these linkages with cycles omit a group element, a small
deletion constrains even individual walks on that side.

We prove \cref{thm:subgroup} by induction on the number of packing
gains. In a minimal counterexample no small deletion changes the set
of packing gains. After any such deletion, the cycles with gain outside
the stabilizer of the packing gains lie in one strong component. These
components form a bramble of large order, which yields a long cycle of well-linked sets
(\cref{wall:sets}). Modulo the stabilizer of the packing gains, the packing gains generate
a group $\bar G$; fix $\rho\in\bar G$ that is not the
image of a packing gain. After a switch of the labels, the cycle has
many slots. Each has a middle interval that joins any few prescribed inputs and equally many
outputs, together with disjoint cycles, at every gain in some subgroup
$K$ (\cref{wall:route}). If $K=\bar G$, then $\rho$ would be
realized. Consider, in the exterior of a slot's middle interval, a linkage
with cycles that has a positive, bounded number of paths, all returning
from the outputs to the inputs of that middle interval. Its gain is not
in $\rho+K$, since the middle interval would complete it to a packing of
gain $\rho$. For each slot, the cut theorem
turns this into a bounded deletion after which every surviving walk
in the exterior between the same terminal sets has gain, modulo $K$, in
a proper subgroup. Combining the deletions of three suitably chosen
slots confines the remaining cycle gains to a subgroup that excludes
some packing gain (\cref{wall:combine}), a contradiction.

\subsection{A cut theorem for linkages with cycles}\label{wall:open}

A \emph{linkage} of order $k$ from $A$ to $B$ consists of $k$
vertex-disjoint directed paths with starts in $A$ and ends in $B$.
We prescribe no pairing of the endpoints. The sets $A,B$ may
overlap, paths may pass through other terminals, a path may consist of one vertex, and a linkage may be empty.
By Menger's theorem, such a linkage exists if and only if
every deletion of fewer than $k$ vertices, including terminals,
leaves an $A$-to-$B$ walk.

An $A$-to-$B$ \emph{linkage with cycles} is an $A$-to-$B$ linkage
together with a packing of cycles disjoint from it; its gain sums the labels
of all arcs used. We describe a restriction on walk gains by a
\emph{character}, a homomorphism $\chi\colon\Gamma\to\mathbb C^\times$
from a finite abelian label group $\Gamma$. Write $1$ for the trivial character.

\statementspace[4]
\begin{theorem}[Cut theorem for linkages with cycles]\label{wall:cut}
Let $D$ be a finite directed multigraph with arc labels in a finite
abelian group $\Gamma$ of order $d\ge2$, and let $A,B\subseteq V(D)$.
Suppose some element of $\Gamma$ is not the gain of any $A$-to-$B$
linkage with cycles with at most $d-1$ paths. Then one can delete at most
$2(d-2)$ vertices so that all remaining $A$-to-$B$ walks have gain
in the kernel of a common nontrivial character of $\Gamma$.
\end{theorem}

\subsubsection{A missing gain forces a rank deficiency}

By character orthogonality, $\sum_\chi\chi(g)$ equals $d$ for
$g=0$ and zero otherwise. 

The determinant expansion below uses the same description of path families and disjoint cycles as Talaska's formula for minors of weighted path matrices~\cite[Theorem~2.5]{Talaska}. We weight each arc by a character of its label so that summing over characters selects a prescribed gain.

Introduce independent variables $x_e$ for arcs and $y_v$ for vertices,
and work over their rational function field over $\mathbb C$. For a
character $\chi$ put
\[
  \Psi_\chi=\operatorname{diag}(y_v)-
     \left(\sum_{e:u\to v}x_e\chi(\gamma_e)\right)_{u,v},
 \qquad T_\chi=\Psi_\chi^{-1},\qquad L_\chi=T_\chi[A,B].
\]
The inverse exists over the rational function field since
$\Psi_\chi$ becomes the identity at $x=0$, $y=\mathbf 1$.
Fix a missing gain $\rho$.

\statementspace[5]
\begin{stepclaim}[Bordered relation]\label{wall:relation}
For $k\le d-1$, lists $I\in A^k,J\in B^k$ with repetitions
allowed, and any $k$ by $k$ matrix $C$ over our field fixed throughout the sum,
\begin{equation}\label{wall:minors}
  \sum_\chi \chi(-\rho)\det(\Psi_\chi)\det(C-L_\chi[I,J])=0 .
\end{equation}

\end{stepclaim}
\begin{proof}
With $E_I,E_J$ the indicated columns of the identity, the product
of determinants is, by a Schur complement,
\[
   \det\begin{pmatrix} \Psi_\chi&E_J\\ E_I^\top&C\end{pmatrix}.
\]
Expand by permutations, distinguishing each arc, including each
loop, from the unused diagonal term $y_v$. In a nonzero term the
arcs have indegrees and outdegrees at most one. Each vertex not using $y_v$ with indegree zero uses one of the $k$
rows of $E_I^\top$, and with outdegree zero one of the $k$ columns of
$E_J$; both together give a singleton path. Thus the chosen arcs and
singleton vertices form an $A$-to-$B$ linkage with cycles of at most
$k$ paths, starting in $I\subseteq A$ and ending in $J\subseteq B$.
If its gain is $g$, the term is $\chi(g)$ times a coefficient
independent of $\chi$. Since $\rho$ is missing, no such linkage has
gain $\rho$, so $g\ne\rho$ for every nonzero term and
$\sum_\chi\chi(g-\rho)=0$.
\end{proof}

\statementspace[5]
\begin{stepclaim}[Rank bound]\label{wall:rank}
For some $\chi\ne1$ we have
\[
  \operatorname{rank}(L_1-L_\chi)\le d-2 .
\]
\end{stepclaim}
\begin{proof}
Otherwise choose, for each $\chi'\ne1$ in turn, a column $j_{\chi'}$
of $L_1-L_{\chi'}$ outside the span of those already chosen, which has
dimension less than $d-1$. Take $d-1$ rows $I$ witnessing their
independence. In \eqref{wall:minors} of \cref{wall:relation} use $J=(j_{\chi'})_{\chi'\ne1}$
and give $C$ column $L_{\chi'}[I,j_{\chi'}]$ at position $\chi'$.
Every nontrivial $\chi$ now gives a zero column at position $\chi$,
whereas the term for $1$ is nonzero.
\end{proof}

\subsubsection{Extracting two vertex cuts}

\begin{proof}[Proof of \cref{wall:cut}]
For any vertex sets $U,V$, at most $\operatorname{rank}T_1[U,V]$
deletions separate $U$ from $V$. Indeed, given disjoint paths,
set $y=\mathbf1$ and take $x$ to be one on their arcs and zero
elsewhere. The resulting adjacency matrix is nilpotent, so the
inverse is its finite geometric series. On the corresponding starts
and ends it gives the identity, including singleton paths.
Thus the rank bounds the linkage size, and Menger applies.

Fix $\chi$ as in \cref{wall:rank} and put $Z=L_1-L_\chi$.
Separate $A$ from the vertices $u$ with $T_1[A,u]$ in the column
space of $Z$, and the vertices $u$ with $T_1[u,B]$ in its row
space from $B$. Each cut costs at most $d-2$, hence together at most
$2(d-2)$.

Consider any surviving walk $v_0,\ldots,v_t$ from $A$ to $B$.
A prefix reaches $v_i$ from $A$ and a suffix reaches $B$ from
$v_i$, and both survive the two cuts. So $T_1[A,v_i]$ lies outside the
column space of $Z$ and $T_1[v_i,B]$ outside its row space.
Thus for each $i$ choose $a_i^\top Z=0$ and $Zb_i=0$ so that,
writing
\[
 p_i^\eta=a_i^\top T_\eta[A,v_i],\qquad
 s_i^\eta=T_\eta[v_i,B]b_i \quad(\eta=1,\chi),
\]
we have $p_i^1s_i^1\ne0$. Differentiating $a_i^\top Zb_j=0$
gives $a_i^\top Z'b_j=0$ since the terms differentiating the
null vectors vanish. By $T_\eta'=-T_\eta\Psi_\eta'T_\eta$, the
variables $x_e$ of walk arcs and $y_{v_i}$ give respectively
\begin{align}
 p_i^1s_{i+1}^1&=\chi(\gamma_e)p_i^\chi s_{i+1}^\chi
                &&(e:v_i\to v_{i+1}), \label{wall:arc}\\
 p_i^1s_i^1&=p_i^\chi s_i^\chi. \label{wall:vertex}
\end{align}
By \eqref{wall:vertex} we can write
$c_i=p_i^1/p_i^\chi=s_i^\chi/s_i^1$. Thus \eqref{wall:arc}
says $c_i/c_{i+1}=\chi(\gamma_e)$. At the ends, $v_t\in B$
and $a_t^\top Z=0$ give $p_t^1=p_t^\chi$, while $v_0\in A$
and $Zb_0=0$ give $s_0^1=s_0^\chi$. Hence $c_t=c_0=1$.
Multiplying $c_i/c_{i+1}=\chi(\gamma_e)$ along the walk shows that $\chi$ maps the walk's gain to $c_0/c_t=1$.
\end{proof}

\subsection{Cycles of well-linked sets}\label{wall:rooted}

We use a \emph{cycle of well-linked sets}, as do Hatzel, Kreutzer, Garlet Milani, and Muzi \cite{WallHKMM,WallHKMMII} and Campos et al.\ \cite{WallCILNS}.
It consists of $\ell$ disjoint \emph{clusters} in cyclic order.
Each cluster has disjoint input and output sets of size $w$,
and inside it we can link any subset of the inputs onto any
equally large subset of the outputs. A linkage of order $w$
joins the outputs of each cluster to the inputs of the next.
All these joining paths are disjoint and meet the clusters
only at their own ends. Throughout this
section and \cref{wall:proofs} we trim each cluster to the
union of its input-to-output paths. This preserves every
required linkage. An \emph{interval} consists of a list of
consecutive distinct clusters and the joining paths from each
to the next, omitting any from the last back to the first.
Its inputs and outputs are those of its first and last clusters.
It inherits the linkage property by concatenation.

An \emph{intersecting bramble} is a family of pairwise
vertex-intersecting nonempty strongly connected subgraphs.
Its order is the fewest vertices meeting them all.

\statementspace
\begin{theorem}[Cycle of well-linked sets]\label{wall:sets}
For integers $w,\ell\ge2$, every finite directed multigraph with an intersecting bramble
of order at least $w_c(w,\ell)$ contains a cycle of well-linked
sets of width $w$ on $\ell$ clusters, for a computable elementary
function $w_c$.
\end{theorem}

We give the deduction in \cref{wall:appendix}. We also need control of the location
of the cycle. For $X$ of size less than the order of the bramble,
let $\operatorname{Comp}(X)$ be the strong component of $D-X$ containing its
unhit members. This is well defined by pairwise intersection.

\begin{lemma}[Location]\label{wall:local}
Let $D$ be a finite directed multigraph with an intersecting bramble of order at
least $Nw_c(w,\ell)$, where $N,w,\ell$ are integers with $N\ge1$, $w\ge3N$, and $\ell\ge2$. Then
$D$ contains a single cycle of well-linked sets of
width $w$ on $\ell$ clusters such that for every $X$ with
$|X|<N$, each cluster has an input in $\operatorname{Comp}(X)$.
\end{lemma}

The proof is in \cref{wall:proofs}.

\subsection{Closing a packing with the missing gain}\label{wall:combine}

\paragraph{Changing the label group.}
A \emph{switch} by a potential $\phi\colon V(D)\to G$ replaces
$\gamma_{uv}$ by $\gamma_{uv}+\phi(u)-\phi(v)$. The potential terms
telescope, preserving cycle gains. If all cycles of a strongly
connected subgraph have gains in $H\le G$, we can switch all
its arc labels into $H$. Fix a root and take $\phi(v)$ to be the
gain of a path from the root to $v$. The switched label on $uv$
is a difference of two root-to-$v$ walk gains. Appending the same
return path to both walks preserves this difference, which belongs
to $H$ since the resulting closed walks split into cycles.

Consequently, if $\Sigma(D)\subseteq H$, we may switch separately
in each strong component and drop the arcs between components.
This gives a graph labeled in $H$ with the same set $\Sigma$,
even after further vertex deletions. Indeed, deleting vertices
cannot create a cycle across components.

\begin{lemma}[Slots with linkages of every gain in $K$]\label{wall:route}
Let $m\ge2$ and $w\ge2$ be integers and put $\ell=\bigl(24m^2(m2^w+2)\bigr)^m$. In a directed multigraph with arc labels in a finite abelian group $G$ of order at most $m$
containing a cycle of well-linked sets of width $w$ on $\ell$ clusters, after trimming as above
we can find the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A switch of the labels of the whole directed multigraph by a potential
      and an interval of the cycle with all arc labels in a subgroup
      $K\le G$.
\item Inside this interval, $24m^2$ disjoint subintervals called
      \emph{slots}, each consisting of a middle interval $R$, two nonempty
      end intervals, and the joining paths between them.
\item For every slot and every $1\le t<w$, any prescribed $t$ inputs
      and $t$ outputs of its middle interval $R$ admit a linkage with
      cycles inside $R$ of any gain in $K$.
\end{enumerate}
\end{lemma}

The proof is in \cref{wall:proofs}.

\begin{proof}[Proof of \cref{thm:subgroup}]
Put $N=12m$ and $w=3N$, let $\ell$ be as in \cref{wall:route}, and take $S=Nw_c(w,\ell)$ and $\kappa(m)=3^m S$, an elementary computable
bound.

\paragraph{A counterexample gives a bramble.}
Call a graph over a group of order at most $m$ \emph{bad} if more than
$3^{|\Sigma(D)|}S$ vertex deletions are needed to make its set of
packing gains a subgroup. If the theorem fails, some graph is bad,
since $|\Sigma(D)|<|G|\le m$ and deletions cannot add a missing gain.
Choose a bad $D$ with $|\Sigma|$ minimal, where $\Sigma=\Sigma(D)$.
In particular $\Sigma$ is not a subgroup.
Every deletion of a set $X$ of at most $2S$ vertices leaves $\Sigma$
unchanged. Otherwise $\Sigma(D-X)$ has fewer than $|\Sigma|$ elements, so by
minimality at most $3^{|\Sigma|-1}S$ further deletions make it a subgroup,
and $2S+3^{|\Sigma|-1}S\le3^{|\Sigma|}S$ deletions suffice for $D$, contradicting
badness. We apply this below to unions of two sets of fewer than $S$
vertices.

Let $H_\Sigma=\stab(\Sigma)=\{g:\Sigma+g=\Sigma\}$ be the stabilizer of $\Sigma$. For $|X|<S$, all cycles in $D-X$ of
gain outside $H_\Sigma$ lie in one strong component $\operatorname{Comp}(X)$ of $D-X$.
If two components contain such cycles,
split the components into two parts each with such a cycle.
Their sets of packing gains $\Sigma_1,\Sigma_2$ satisfy $\Sigma=\Sigma_1+\Sigma_2$. Both have size less
than $|\Sigma|$. For instance, $0\in \Sigma_2$ gives $\Sigma_1\subseteq \Sigma$, and
$\Sigma_1=\Sigma$ would imply $\Sigma_2\subseteq H_\Sigma$. By minimality each part needs
at most $3^{|\Sigma|-1}S$ deletions to make its set of packing gains a subgroup.
Their sum is then a subgroup, and including $X$ we used fewer
than $S+2\cdot3^{|\Sigma|-1}S\le3^{|\Sigma|} S$ deletions, a contradiction.

For $|X|<S$ we have $\Sigma(D-X)=\Sigma$, which is not contained in $H_\Sigma$ since $0\in\Sigma$ and
$\Sigma$ is not a subgroup, so $D-X$ has a cycle of gain outside $H_\Sigma$, and $\operatorname{Comp}(X)$ exists.
Project to $G/H_\Sigma$ and, as at the start of \cref{wall:combine}, switch to the subgroup $\bar G$ generated by the
image of $\Sigma$. This image is proper in $\bar G$, since its full preimage $\Sigma$ is not a subgroup. Every packing
gain is a sum of cycle gains, and all cycles of nonzero projected
gain lie in $\operatorname{Comp}(X)$, so the projected cycle gains in $\operatorname{Comp}(X)$ generate $\bar G$.
Moreover $\operatorname{Comp}(X)$ and $\operatorname{Comp}(Y)$ intersect, as a cycle of nonzero
projected gain survives $X\cup Y$. These components form an
intersecting bramble of order at least $S$, since $X$ misses
$\operatorname{Comp}(X)$. Each member missing $X$ lies in $\operatorname{Comp}(X)$ by strong
connectivity and intersection, so $\operatorname{Comp}(X)$ is the
component of \cref{wall:rooted}. Fix $\rho\in\bar G$ outside the image of $\Sigma$.

\paragraph{Exteriors of the slots.}
Apply \cref{wall:local,wall:route} in this order. From here on, labels and the gains of
walks refer to the graph after any switching made by
\cref{wall:route}. If $K=\bar G$,
choose a path $P$ from an output of a middle interval $R$
around the remaining clusters to an input of $R$. Join its ends
inside $R$ by a linkage with cycles of gain $\rho-\gamma(P)$. This realizes
$\rho$, a contradiction.

Write $R_i$ for the middle interval in slot $i$ (\cref{fig:slots}), and $A_i,B_i$
for the outputs and inputs of $R_i$, respectively. Take all arcs
with both ends outside $R_i$ and add the two sets of joining paths
incident with $R_i$. In the resulting exterior $\bar E_i$, the sets
$A_i,B_i$ are disjoint sources and sinks. They are the only
vertices shared by $\bar E_i$ and $R_i$.

Write $\Gamma=\bar G/K$, $d=|\Gamma|\ge2$. Suppose $\Lambda$ is an $A_i$-to-$B_i$ linkage with
cycles in $\bar E_i$ with $1$ to $2d-1$ paths whose gain $\gamma(\Lambda)$
lies in $\rho+K$. Since $2d-1<w$, \cref{wall:route} gives a linkage
with cycles inside $R_i$ between the ends of these paths of gain
$\rho-\gamma(\Lambda)\in K$. Since $A_i,B_i$ are sources and sinks
in $\bar E_i$, $\Lambda$ meets $R_i$ only at the ends of its paths, so
together with $\Lambda$ this linkage is a packing of gain $\rho$,
contradicting the choice of $\rho$. So no such $\Lambda$ exists.

Reduce the labels of $\bar E_i$ modulo $K$. To exclude the empty linkage,
work over $\Gamma\times\Z/2\Z$. Replace each arc of label
$g$ leaving $A_i$ by parallel arcs labeled $(g,0),(g,1)$
and give every other arc label $(g,0)$. No cycle visits $A_i$.
Thus linkages with cycles with at most $2d-1$ paths miss $(\rho+K,1)$.
Apply \cref{wall:cut} to $\Gamma\times\Z/2\Z$, of order $2d$.
It gives a set $X_i$ of at most $b=2(2d-2)$
vertices whose deletion puts all surviving walk gains from $A_i$ to
$B_i$ in the kernel of a nontrivial character. A walk survives, since the rest of
the cycle of sets provides $w>b$ disjoint routes. Every such
walk has both lifts. The character therefore kills $(0,1)$
and induces a nontrivial character of $\Gamma$.

\paragraph{Three slots with the same character.}
Take $s=24m$ slots with the same character, possible since
there are only $d-1$ choices. Write $K'<\bar G$ for its kernel preimage.
Each $X_i$ hits at most $b$ other slots, counting their
end intervals and internal joining paths. At most $sb(s-2)$ triples
contain such a hit. Since $6b<s-1$, this is less than
$\binom s3$. Choose three slots whose deletions miss each
other's slots and relabel them $1,2,3$. The union $X$ of the
three deletions has size at most $3b<N$. Some input of $R_1$ lies in $\operatorname{Comp}(X)$. From it
take a walk to a cycle of gain outside $K'$ and back within
that component. With or without one traversal of the cycle
we obtain a closed walk of gain outside $K'$.

Split the walk at every vertex belonging to one of the three middle intervals.
A piece $\xi$ from $u$ to $v$ meets them only at its ends.
Thus it misses at least one of the three, say $R_i$, and lies
in $\bar E_i-X_i$. We will show that $\xi$ has gain in $K'$ by extending
it to an $A_i$-to-$B_i$ walk (\cref{fig:slots}).

\begin{figure}[!tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
    every node/.style={font=\small},
    route/.style={line width=.95pt,accent,->},
    slot/.style={rounded corners=2pt,line width=.55pt,draw=ink},
    note/.style={font=\small,text=ink}]
  \foreach \x/\s in {0/i,5/j,10/k}{
    \begin{scope}[shift={(\x,0)}]
      \fill[ink!7,rounded corners=2pt] (0,0) rectangle (3.4,.79);
      \fill[accent!10] (.68,0) rectangle (2.72,.79);
      \draw[slot] (0,0) rectangle (3.4,.79);
      \draw[ink!60] (.68,0)--(.68,.79) (2.72,0)--(2.72,.79);
      \node[ink] at (1.7,.38) {$R_{\s}$};
    \end{scope}
  }
  \draw[ink,->] (3.4,.39)--(5,.39);
  \draw[ink,->] (8.4,.39)--(10,.39);
  \draw[ink,densely dotted] (-.35,.39)--(0,.39) (13.4,.39)--(13.75,.39);
  \node[note] at (1.7,1.23) {test in $\bar E_i-X_i$};
  \coordinate (u) at (7.32,.39);
  \coordinate (v) at (11.08,.39);
  \draw[->,rust,line width=1pt] (u) to[out=65,in=115]
    node[above,fill=white,font=\small] {walk piece $\xi$} (v);
  \fill[rust] (u) circle (1.65pt) (v) circle (1.65pt);
  \node[rust,below] at (7.32,.37) {$u$};
  \node[rust,below] at (11.08,.37) {$v$};
  \fill[ink!7,rounded corners=2pt] (3.2,-2.21) rectangle (10.2,-1.03);
  \fill[accent!10] (5.15,-2.21) rectangle (8.25,-1.03);
  \draw[slot] (3.2,-2.21) rectangle (10.2,-1.03);
  \draw[ink!60] (5.15,-2.21)--(5.15,-1.03) (8.25,-2.21)--(8.25,-1.03);
  \node[note] at (4.18,-.75) {first end interval};
  \node[note] at (6.7,-.75) {$R_j$};
  \node[note] at (9.22,-.75) {last end interval};
  \node[ink] at (.32,-1.93) {$A_i$};
  \node[ink] at (13.08,-1.93) {$B_i$};
  \draw[route] (.65,-1.93)-- node[above] {$P_u$} (3.2,-1.93);
  \draw[route] (3.2,-1.93) to[out=0,in=180] (5.15,-1.37);
  \draw[route] (5.15,-1.37)--(6.7,-1.63);
  \draw[route] (6.7,-1.63)--(8.25,-1.37);
  \draw[route] (8.25,-1.37) to[out=0,in=180] (10.2,-1.93);
  \draw[route] (10.2,-1.93)-- node[above] {$S_u$} (12.75,-1.93);
  \fill[rust] (6.7,-1.63) circle (1.65pt) node[below,rust] {$u$};
\end{tikzpicture}
\caption{Of the three middle intervals, choose $R_i$ to contain neither endpoint of the walk piece $\xi$.
The ends may lie in the same middle interval. Below, the two
end intervals connect surviving routes to a path through $u$.
The walks used at $u$ and $v$ may overlap $\xi$ and each other.}\label{fig:slots}
\end{figure}

\statementspace[5]
Consider the end $u\in R_j$, where $j\ne i$. We need walks
$P_u$ from $A_i$ to $u$ and $S_u$ from $u$ to $B_i$ in $\bar E_i-X_i$.
Follow the cycle of clusters from $A_i$ up to the first end interval
of slot $j$, and from its last end interval back to $B_i$. On each
side one of $w>b$ disjoint routes survives $X_i$. The whole
slot $j$ is intact. If $u$ lies in a cluster, take an
input-to-output path through $u$ inside that cluster, possible by
trimming. If $u$ lies on a joining path, take that path. Join the
ends to the surviving routes through the rest of the slot, using
the end intervals and joining paths, since an interval links any
single input to any single output.

Of the two routes around the cycle, one stays in the interval
of \cref{wall:route} from end to end. All its arc labels lie
in $K$, so one of $P_u,S_u$ has gain in $K\le K'$.
The walk $P_uS_u$ has gain in $K'$ by the choice of $X_i$, so
both gains lie in $K'$. The same argument applies at $v$. Finally
$P_u\xi S_v$ is also a walk in $\bar E_i-X_i$ from $A_i$ to $B_i$,
even if its parts overlap. Subtracting the two known gains puts
$\gamma(\xi)$ in $K'$. Summing over the pieces contradicts our
choice of the closed walk.
\end{proof}

\FloatBarrier

\section{Packings of bounded cost and vertex lengths}\label{sec:gra:packing}

We use \cref{thm:subgroup} to prove \cref{gra:toll}, an alternative
for a directed multigraph with nonnegative arc costs and a subgroup $H$
of $G$. Either a subgraph of small total
cost contains, for each coset of $H$, a packing whose gain lies in that coset, or we can assign
lengths to the vertices so that all short closed walks have gains
in a proper subgroup. \Cref{sec:graphic} uses it to test each estimate of the
cost of the label constraint.

Let $m\ge2$ bound the group order and let $\kappa=\kappa(m)$ be
the bound on deletions in \cref{thm:subgroup}. Both are fixed in this section.

Give each arc $e$ a nonnegative rational cost $c_e$ and fix a
rational scale $a>0$. We give vertices nonnegative
lengths $y_v$, counting the length of $v$ each time a walk
enters $v$. Thus the length of an arc $e$ with head $v$ is
\begin{equation}\label{gra:length}
        \ell(e)=c_e/a+y_v.
\end{equation}
Lengths and costs count occurrences in a walk. The cost of a
subgraph counts its arcs once each.

\begin{theorem}[Packings or vertex lengths]\label{gra:toll}
Fix an integer $m\ge2$. There are computable positive integers $\Xi_1,\Xi_2$ depending only on
$m$ with the following property. Let the input be a finite directed multigraph with arc labels in a finite abelian group $G$ of order at most $m$,
nonnegative rational arc costs $c_e$, a rational scale $a>0$, and a subgroup $H\le G$. A deterministic
strongly polynomial algorithm finds one of the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A subgraph of cost at most $2^m \Xi_1 a$ containing, for every coset
      of $H$ in $G$, a packing whose gain lies in that coset.
\item A maximal proper subgroup $L$ of $G$ containing $H$, and
      nonnegative rational vertex lengths $y_v$ with $\sum_v y_v\le \Xi_2$, such that
            every closed walk of gain outside $L$ has length at least one,
      where an arc $e$ with head $v$ has length $c_e/a+y_v$ and a walk counts each arc occurrence.
\end{enumerate}
\end{theorem}

The idea is to test each maximal proper subgroup $L$ containing
$H$. Working in $\Gamma=G/L$, we either find vertex lengths as in (ii)
or construct a subgraph of cost at most $\Xi_1a$ in which a cycle
of nonzero gain survives every deletion of at most $\kappa$
vertices. If the second outcome holds for every $L$, the union
of the subgraphs will satisfy (i).

\subsection{The test for one quotient}

\begin{lemma}[Rounding a list of cycles of bounded cost]\label{gra:round}
Fix an integer $m\ge2$, let $\kappa=\kappa(m)$ be the bound of \cref{thm:subgroup}, and take the integers $\Xi_1,\Xi_2$ of \eqref{gra:constants}. They depend only on $m$ and have the following property.
Let $D$ be a finite directed multigraph with nonnegative rational arc costs and arc
labels in a finite abelian group $G$, let $a>0$ be rational, and let $\Gamma$ be a quotient of $G$ of order at
most $m$, with the image in $\Gamma$ of each arc label given. Consider a list of simple cycles of $D$ of nonzero gain in $\Gamma$,
each of cost less than $a$ and with a positive rational mass. Suppose the total mass is
at least $\Xi_2$ and the mass through each vertex is at most one.
We can find a subgraph of cost at most $\Xi_1a$ in which every
deletion of at most $\kappa$ vertices leaves a cycle of nonzero gain in $\Gamma$.
The algorithm is strongly polynomial in the graph and the list.
\end{lemma}

Write $\bar\gamma_e$ for the image of the label $\gamma_e$ of an arc
$e$ in $\Gamma$, so $\bar\gamma_e=\gamma_e+L$ when $\Gamma=G/L$.
The proof in \cref{gra:roundproof} lifts the cycles to paths
in the graph with vertices $(v,g)$ for $g\in\Gamma$ and arcs
\[
                 (u,g)\longrightarrow(v,g+\bar\gamma_e)
\]
of cost $c_e$ for each original arc $e$ from $u$ to $v$. A cycle of nonzero gain
becomes a path between different copies of one vertex. By
splicing such paths where they meet, we can use flow integrality
to recover many disjoint paths with a bound on their total cost.
A reference cycle provides the return paths after projecting back
to the graph. 

\statementspace[4]
\begin{stepclaim}[Test for a fixed subgroup]\label{gra:quotienttest}
For a maximal proper subgroup $L$ containing $H$, we can find
either lengths satisfying \cref{gra:toll}(ii) for this $L$ or a list
satisfying the hypotheses of \cref{gra:round} in $\Gamma=G/L$.
The test is deterministic and strongly polynomial.
\end{stepclaim}
\begin{proof}
Use the lifted graph above. For each $v$ and each nonzero $g\in\Gamma$
allow a separate nonnegative fractional flow of value $x_{vg}\ge0$
from $(v,0)$ to $(v,g)$. For each original vertex impose one
capacity constraint, capping at one the combined inflow to its copies. Maximize
\[
                 \sum_{v,g}x_{vg}-\frac{1}{a}\,
                              \text{(total flow cost)} .
\]
This is a bounded LP whose matrix has entries in $\{0,\pm1\}$, so \cref{lem:lp}
gives primal and dual optima. Let $y_v\ge0$ be the dual prices
of the capacity constraints. All balance equations, with $x_{vg}$
included, are homogeneous, so the optimum is $\sum_v y_v$.

Every walk from $(v,0)$ to $(v,g)$ has length at least one
in \eqref{gra:length}. Indeed, sum the dual inequalities for $x_{vg}$ and for one unit on
each arc occurrence $e$ of the walk, with head $w_e$. The balance multipliers cancel
and the remaining inequality is $1-\sum_e c_e/a\le\sum_e y_{w_e}$,
with both sums over the arc occurrences of the walk. Every closed walk of nonzero gain in $\Gamma$ lifts to
such a walk, giving the required lengths if $\sum_v y_v\le \Xi_2$.

Otherwise decompose the flows into paths and cycles. Drop the
cycles and all paths costing at least $a$ per unit. Their
contributions were nonpositive, so the remaining path mass
exceeds $\Xi_2$. Each path projects to a closed walk of nonzero gain.
Split it at repetitions and take one simple cycle of nonzero
gain with the mass of that path. This costs less than $a$, and
the mass through each vertex is at most one because each chosen
cycle enters it along an arc of its projected walk. This is
the list required by \cref{gra:round}.

Each decomposition takes polynomially many steps, since subtracting
a path or cycle exhausts an arc or the remaining demand. A common
denominator of the LP outputs suffices for all subtractions.
\end{proof}

\subsection{Proof of Theorem~\ref*{gra:toll}}

If $H=G$, use the empty subgraph. Otherwise apply
\cref{gra:quotienttest} to each maximal proper subgroup
$L\supseteq H$. Stop as soon as a test gives (ii). If every test
returns a list, round each list by \cref{gra:round} and take the
union of the resulting subgraphs. There are at most $2^m$ tests,
giving the cost bound in (i) and the claimed running time.

If this union contained no packing with gain in some coset of $H$, \cref{thm:subgroup}
would give a deletion of at most $\kappa$ vertices leaving all
cycle gains in a proper subgroup of $G/H$. Its inverse image is
contained in a tested $L$, contradicting the surviving cycle of
nonzero gain in $G/L$ guaranteed by \cref{gra:round}.\qed

\section{Minimum-cost flows with three-terminal tables}\label{sec:graphic}

We prove \cref{thm:graphic}, which solves the circulation nodes of
\cref{sec:assembly}. Recall the flow problem of \cref{sec:bags}. We minimize the
total cost of the flow and of one entry per table, subject
to prescribed balances and a total label. Each table contributes
a triple of net outflows, its trace, at its three terminals.
When several
cycles use the same table, its cost and label must come from a
single entry for their combined trace.

\statementspace
\begin{theorem}[Optimization over flows]\label{thm:graphic}
For every fixed finite abelian group $G$, the flow problem
\eqref{eq:bag} with rational costs and explicit tables satisfying
\cref{gra:splitdef} admits a deterministic strongly polynomial algorithm.
It returns a minimum-cost integral flow and the corresponding
trace and label at each table, or reports infeasibility.
\end{theorem}

\paragraph{Sketch of the proof.}
We induct on the group order. Starting from an optimum without
the label constraint, we show that if an optimum of label $r$ exists,
we can reach one by changing the flow and traces along at most
$|G|-1$ cycles and adjusting the table labels. Each
cycle can affect many tables, but at most $|G|-1$ tables change
label without changing trace.

\Cref{gra:center} reduces to a residual problem and shows that
fewer than $|G|$ disjoint parts of the graph can each hold a local
improvement, a cheaper change that ignores the label. The algorithm
tries polynomially many estimates of the optimum of this problem, one
of them between that optimum and twice it. For each estimate, the packing test of
\cref{gra:toll} either shows that the estimate is too large or gives a
proper subgroup $L$ and vertex lengths. In these lengths every closed walk of
length less than one in the graph of the test has gain in $L$ (\cref{gra:estimate}). For an estimate between that optimum and twice it,
the cycles of an optimal change then
have bounded total length, counting each transfer absent from that graph as length one.

Boundedly many pairs of balls cover all but boundedly many arc
occurrences of these cycles (\cref{gra:cover}), and membership in the balls
partitions the vertices into cells. The algorithm fixes by enumeration boundedly many
arcs and tables, among them all those by which the optimal change passes
between cells. In cells that no pair covers, it sets the remaining
arc counts to zero and uses entry $(0,0)$ at each remaining table. On
the branch that \cref{gra:partitionstep} guarantees, a covered cell with
no short return path in its pairs holds no local improvement and is
solved without the label constraint, keeping all cheapest table labels.
Any other covered cell is solved over $L$, by induction on the group
order (\cref{gra:cellstep}).

\subsection{Reduction to a residual flow}\label{gra:center}

Write $m$ for the original group order; in a nontrivial call
$2\le|G|\le m$.

\statementspace[6]
\begin{stepclaim}[Residual problem]\label{gra:normalize}
In strongly polynomial time we can solve the instance or
reduce it to a flow problem with zero balances
and disjoint triples of distinct terminals. Arcs have
zero lower bounds and positive costs. Table costs are nonnegative,
with $C_j(0,0)=0$. The costs include the digit encoding
\eqref{eq:digits}, so equal total costs force identical arc counts,
which determine all traces. Every assignment attaining the target
has positive cost. The reduction preserves feasibility and allows
us to recover an original optimum from a residual optimum.
\end{stepclaim}

Give each terminal its own vertex, so balance there determines
its trace coordinate. Measure changes from an optimum without
the label constraint. The balance multipliers in
\eqref{gra:tilt} make all residual costs nonnegative by subtracting
the value of each change in net outflow. These adjustments sum
to zero by balance. We then encode the arc counts in the
objective by \eqref{eq:digits} and handle cost zero separately.
\Cref{gra:normalproof} gives the details, including recovery.

From now on $C_j,c_e,\gamma_e,r$ refer to the residual problem.
In the analysis, choose an optimum $X$, if one exists, with as
few nonzero labels at trace zero as possible. Write $z$ for its cost. No subroutine needs to minimize this count.

\begin{lemma}[Cycles of the chosen optimum]\label{gra:sparse}
For each table of $X$ take a splitting list from $(0,0)$ to the
chosen entry. Assign each increment $(t,h)$ the cost $C_j(t,h)$
at its table $j$. If $t$ is a unit transfer $e_i-e_k$, represent
it by an arc from terminal $i$ to terminal $k$ with label $h$.
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At each table the costs of the increments sum to at most the cost
      of the chosen entry. The transfers and the arc units split into at most
      $|G|-1$ simple cycles, each using a given table at most once.
\item At most $|G|-1$ tables choose a nonzero label at trace zero.
\end{enumerate}
Consequently we may impose the upper bound $m-1$ on arc counts and restrict every trace coordinate to $[1-m,m-1]$.
\end{lemma}

\begin{proof}
The partition into singletons gives the cost bound because
$C_j(0,0)=0$. Ignoring the zero-trace increments leaves a balanced
multigraph, since the transfers contribute precisely the net
outflows of the chosen traces. Repeatedly following arcs up to the first
repeated vertex and removing the resulting cycle gives a decomposition.
Each cycle uses at most one transfer per table, since all
transfers at that table share a tail or a head by \cref{gra:split}. As terminal triples are
disjoint, each cycle also uses an arc of the graph.

The cycles are conformal vectors in the arc counts
and traces, with entries in $\{0,\pm1\}$. Apply \cref{lem:pairing} at the zero assignment, using
the given increments on the cycles.
At each table with zero trace and nonzero label collect
all its increments into one move. Keep all other zero-trace
increments outside this count. If there were at least $|G|$ cycles and collected moves in total,
some nonempty sublist would have total label zero. Delete it,
keeping all other increments. The retained and deleted assignments
together cost at most $z$. The deleted assignment has strictly
positive cost if it contains a cycle, so this is impossible.
Otherwise we have reduced the number of nonzero labels at zero
trace without increasing cost, again impossible.

Since each cycle uses at most one unit per arc and
changes each trace coordinate by at most one,
the stated bounds preserve $X$. The splitting property also
persists by \cref{gra:split}.
\end{proof}

Under these bounds, a \emph{local improvement on
$S\subseteq V$} is a change of $X$ that strictly lowers the
cost when we drop the label constraint. It may change only arcs internal to $S$ and tables
with at least two terminals there. At each changed table, both its trace in $X$ and its new trace
must vanish outside $S$. All other constraints remain.

\statementspace
\begin{lemma}[Disjoint improvements]\label{gra:disjoint}
No $|G|$ pairwise disjoint sets all admit local improvements.
\end{lemma}

\begin{proof}
Disjoint sets allow changes to disjoint collections of arcs
and tables, since a changed table needs two of three terminals.
Thus balances are preserved simultaneously and costs and label
changes add. Among $|G|$ improvements some nonempty sublist would
preserve the total label while reducing the cost of $X$.
\end{proof}

\subsection{Finding a subgroup and vertex lengths}

We need the costs of the cycles of $X$ to translate into bounded
lengths, so we first estimate $z$.

\paragraph{Estimating the cost.}
Let $n_a,n_t$ count the residual arcs and the tables.
We try
\begin{equation}\label{gra:scales}
    \hat z=2^i c_*,\qquad
    0\le i\le\lceil\log_2(1+mn_a+n_t)\rceil,
\end{equation}
where $c_*$ ranges over the positive finite costs of arc units and table entries.
Take $c_*$ to be the largest among the unit costs of arcs used
by $X$ and the costs of its selected table entries. Then
$c_*\le z\le((m-1)n_a+n_t)c_*$ by \cref{gra:sparse}.
Thus some estimate $\hat z$ satisfies $z\le \hat z\le2z$.

With $\Xi_1,\Xi_2$ from \cref{gra:toll} and $\delta=1/16$, choose the scale $a$
and a threshold $\tau$ on the cost of a table entry by
\begin{equation}\label{gra:prices}
 \begin{aligned}
     \alpha&=4(2^m \Xi_1+3m+1), & a&=\hat z/\alpha,\\
     Z&=m(2m-1)^3, & \tau&=\delta a/2^{Z+1}.
 \end{aligned}
\end{equation}
This leaves room below $\hat z/2$ for both the packing and its label
correction. The smaller scale $\tau$ will let us restrict table
costs while preserving splitting, using the bound $Z$ on the
number of possible trace and label pairs per table.

\paragraph{Correcting the gain.}
A packing may contain several transfers at a table, but the
solution must choose a single entry for their combined trace.
We will preserve that trace and adjust the total label using
other tables whose trace remains zero. At each table let
\[
    Y_j=\{h:C_j(0,h)<3a\},\qquad
    Y=\sum_j Y_j,\qquad H=\stab(Y)=\{h:Y+h=Y\}.
\]
All $Y_j$ contain zero. As in the greedy selection of summands of
the companion paper \cite[Lemma~3.5]{Companion}, we reserve at most $m-1$ tables
whose sets still sum to $Y$. Starting at $\{0\}$, reserve a
table precisely when its addition enlarges the current sumset.
At every other table $Y_j\subseteq H$, since translations
preserving an intermediate sumset preserve all later sums.
Conversely the reserved tables realize any correction in
$H\subseteq Y$ at trace zero for less than $3ma$.

Form a graph $D$ on the vertices of the residual problem using
all residual arcs of positive capacity. For each
unreserved table and each entry of cost less than $a$ with trace
$e_i-e_k$, add an arc from terminal $i$ to terminal $k$ carrying
its cost and label.

\begin{lemma}[Decoding a packing]\label{gra:decode}
If $D$ contains a packing whose gain lies in $r+H$, the residual problem has a feasible solution of label
$r$ whose cost exceeds that of the packing by at most $3ma$.
\end{lemma}

\begin{proof}
One unit on each packed arc respects capacity. Since a
packing uses each tail at most once, a table contributes at most
three arcs. Any two share a terminal and hence are consecutive
on the same cycle, while three must form a triangle.

For consecutive transfers $e_i-e_k,e_k-e_l$, trace zero lies
coordinatewise between them. Thus \eqref{gra:exchange} gives one
entry at zero and one at $e_i-e_l$, preserving the label sum
without increasing the cost. For a digon this leaves two
zero traces, and for a triangle a second exchange of opposite
transfers leaves three.

The arcs at this table have total cost less than $3a$, so by
nonnegativity each zero-trace output costs less than $3a$ and
has label in $H$. Discard these outputs, using $(0,0)$ if no
nonzero trace remains. This preserves the net outflows and the
label modulo $H$. Use the reserved tables to correct the label
and take $(0,0)$ at all unused tables.
\end{proof}

\statementspace[5]
\begin{stepclaim}[Testing a cost estimate]\label{gra:estimate}
For each $\hat z$ in \eqref{gra:scales}, we can discard the estimate
or find a proper subgroup $L$ containing $H$ and vertex lengths
$y_v\ge0$ of sum at most $\Xi_2$ such that every closed walk in $D$
of gain outside $L$ has length at least one in \eqref{gra:length}.
No estimate $\hat z$ with $z\le \hat z\le2z$ is discarded.
\end{stepclaim}
\begin{proof}
Apply \cref{gra:toll} to $D,H,a$. In case (i) there exists
a packing of cost at most $2^m\Xi_1a$ whose gain lies in $r+H$. By
\cref{gra:decode} this implies
\[
                     z\le (2^m\Xi_1+3m)a<\hat z/2 .
\]
Discard this estimate, including the case $H=G$ when the empty
packing suffices. Case (ii) gives the desired lengths.
\end{proof}

We now bound the length of the cycles. For an estimate $\hat z$ with $z\le \hat z\le2z$,
use the arcs of $D$ for arc units and all transfers present
in $D$, giving any missing transfer an extra arc of length one.
Outside the reserve a missing transfer costs at least $a$, so its
length is covered by its cost divided by $a$. The total cost of arc units and transfers is at most $z\le\alpha a$. Each simple cycle
pays at most $\Xi_2$ in vertex lengths and uses at most one transfer
per reserved table. Hence the total length is at most
\[
                                    \Theta=\alpha+m\Xi_2+m^2.
\]
For the analysis in \cref{gra:fix}, mark the reserved tables and
those at which $X$ pays more than $\tau$ or has nonzero label
at trace zero. There are at most $R=2m+\hat z/\tau$ of them by
\cref{gra:sparse} and $z\le \hat z$.
Both $R$ and $\Theta$ depend only on $m$ by \eqref{gra:prices}.

For each surviving estimate use the lengths \eqref{gra:length}
in \cref{gra:cover} with this $\Theta$. 

\subsection{Covering short cycles by pairs of balls}\label{gra:cover-sec}

A short path from $v$ back to $u$ lets us close two walks by the same suffix
and compare their gains. We will arrange that on the parts of
the graph where we cannot do this, dropping the label constraint
does not improve the answer.

For a directed multigraph $D$ with nonnegative rational lengths, let
$d(u,v)$ denote directed distance, possibly infinite. Use the closed balls
\[
  B^+(u,t)=\{x:d(u,x)\le t\},\qquad
  B^-(v,t)=\{x:d(x,v)\le t\}.
\]
For a pair $(u,v)$ with $d(u,v)\le\delta$, put
\[
          S(u,v)= B^+(u,2\delta)\cap B^-(v,2\delta).
\]

\begin{lemma}[Cover by pairs of balls]\label{gra:cover}
Let $\delta=1/16$, let $m\ge1$ be an integer and $\Theta\ge0$ rational, and let $D$ be a finite directed multigraph with nonnegative rational arc lengths.
Let $\mathcal I$ be a family of subsets of $V(D)$ containing no $m$
pairwise disjoint nonempty sets. Consider a collection of at most $m$
directed simple cycles of total length at most $\Theta$, possibly sharing
arcs and vertices. They may also use extra arcs of length one on the
same vertex set, ignored in the distances.
For effectively computable integers $\Xi_3,\Xi_4,\Xi_5$ depending only
on $m,\Theta$, there is a list of at most $\Xi_4$ pairs $(u,v)$ with
$d(u,v)\le\delta$, each equipped with two radii
$t^+,t^-\in[\delta,2\delta]$, satisfying the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each pair satisfies $d(v,u)\le5\delta$ or $S(u,v)\notin\mathcal I$.
\item Apart from at most $\Xi_5$ arc occurrences, every occurrence in
      the cycles has length at most $\delta$ and both ends in
      $B^+(u,t^+)\cap B^-(v,t^-)$ for some pair.
\item Each individual ball has at most $2\Xi_3$ arc occurrences in the cycles with
      exactly one end in it.
\end{enumerate}
Given only $D$, $m$, and $\Theta$, one can enumerate candidate lists, one
of which has these guarantees, in strongly polynomial time for fixed
$m,\Theta$.
\end{lemma}

The proof is in \cref{gra:coverproof}.

\subsection{Enumerating partitions and boundary values}\label{gra:fix}

Each candidate list of \cref{gra:cover} partitions the vertices
into \emph{cells} by identical membership in all individual balls.
A pair \emph{covers} a cell when both of its balls contain it.

\statementspace[5]
\begin{stepclaim}[Partition subroutine]\label{gra:partitionstep}
For a surviving estimate we can enumerate partitions and fix
boundary values so that the remaining cells interact only through
the total label. If $z\le \hat z\le2z$, at least one branch
has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item It preserves $X$. In uncovered cells the remaining arcs
      and tables use only zero counts and entries $(0,0)$ in $X$.
\item Each remaining table costs at most $\tau$ at its entry in $X$.
\item If a pair $(u,v)$ with $d(v,u)>5\delta$ covers a cell,
      $X$ admits no local improvement on $S(u,v)$.
\end{enumerate}
\end{stepclaim}

\begin{proof}
The algorithm enumerates branches, and the analysis then chooses one with properties (a)--(c).

\paragraph{Enumerating branches.}
With $R$ and $\Theta$ as defined after \cref{gra:estimate}, enumerate the lists of \cref{gra:cover} for this $\Theta$.
For each list form the cells and enumerate sets of
\begin{equation}\label{gra:budget}
             \text{at most } R+4\Xi_3\Xi_4+\Xi_5 \text{ arcs and tables in total},
\end{equation}
including all reserved tables. Try all possible counts and table
entries there. These steps require neither the cycles of $X$
nor the marked set.

Record the costs and labels of the fixed arcs and tables and
subtract their net outflows from the zero balances. On the
remaining arcs and tables proceed as follows.
\begin{itemize}
\item Retain an arc only if it has positive capacity,
both ends in the same cell, and cost at most $\delta a$. Set other remaining counts to zero.
\item Give each table to the unique cell containing at least two
of its terminals, fixing coordinates outside that cell to zero.
If no such cell exists, use $(0,0)$.
\end{itemize}
These rules give separate balance equations in each cell,
since all outside trace coordinates have been fixed to zero.

\paragraph{Choosing the branch in the analysis.}
For an estimate with $z\le \hat z\le2z$ apply \cref{gra:cover} to the cycles
of $X$, with $\mathcal I$ the sets allowing local improvements.
This is possible by \cref{gra:disjoint}. Property (i) of
\cref{gra:cover} gives (c). Each occurrence between distinct
cells crosses at least one ball boundary. As each of the at most $2\Xi_4$ balls has at most
$2\Xi_3$ crossings, there are at most $4\Xi_3\Xi_4$ such occurrences.
Fix at their values in $X$ the marked tables and every arc or table used by a crossing
occurrence or by an occurrence excepted in \cref{gra:cover}(ii). This is within \eqref{gra:budget}, and the marking rule
gives (b).

Every remaining arc used by $X$ has length at most $\delta$,
hence cost at most $\delta a$, and stays inside one cell.
Any two transfers at one table share a terminal, so in the
absence of crossings they also lie in one cell. By conformality
their ends are precisely the nonzero coordinates. Entries of
nonzero label at trace zero were already marked.

Thus every remaining arc or table with a nonzero count or trace
in $X$ has a cycle occurrence internal to its cell. By \cref{gra:cover}(ii) both
ends belong to the two balls of some pair, which therefore covers
the whole cell. Thus uncovered cells use only the choices
specified in (a). The algorithm need not recognize such a branch.
\end{proof}

\subsection{Solving a cell over a smaller group}\label{gra:cells}

Write $b'$ for the required balance in a cell after accounting
for the fixed arcs and tables. Move each outside terminal of a table assigned
to this cell to a fresh isolated vertex of balance zero, since its
coordinate is fixed at zero. This restriction preserves splitting by
\cref{gra:split}.

\statementspace[6]
\begin{stepclaim}[Cell subroutine]\label{gra:cellstep}
Assume \cref{thm:graphic} for smaller groups. For each cell we
can produce a set of at most $|G|$ feasible local assignments,
with labels in $G$ and costs. On a branch satisfying \cref{gra:partitionstep}(a)--(c) the set
contains an assignment with the same local label as $X$ at no
higher cost. The subroutine uses either at most one optimization without
a label constraint or at most $|L|$ optimizations over $L$.
\end{stepclaim}
\begin{proof}
In an uncovered cell use zero counts and entries $(0,0)$,
returning the empty set if the balances fail. This suffices by
\cref{gra:partitionstep}(a). Now let $V_0$ be a covered cell. The
subroutine compares $d(v,u)$ with $5\delta$ for the pairs
$(u,v)$ covering $V_0$.

\paragraph{Case 1: every pair $(u,v)$ covering $V_0$ has $d(v,u)>5\delta$.}
Use \cref{gra:uncolored} once with balances $b'$ and the current
costs, dropping the label constraint. Return the empty
set if infeasible. At the resulting traces keep all cheapest
labels for each table. Starting from the arcs' total
label, add these sets one at a time, keeping a predecessor for
each attainable sum. Return one assignment per final sum.

On a branch satisfying \cref{gra:partitionstep}(a)--(c), the
restriction of $X$ is optimal without the label constraint. Otherwise we could improve $X$ locally on
$S(u,v)$ for a covering pair, contrary to \cref{gra:partitionstep}(c).
Indeed, each changed table has at least two terminals in $V_0$ and its old and new traces
vanish elsewhere. Substituting the returned optimum into $X$
therefore preserves the total cost, so by
\cref{gra:normalize} the counts and traces are unchanged. Thus $X$ uses only cheapest labels at these
traces and our set realizes its local label at the same cost.

\paragraph{Case 2: some pair $(u,v)$ covering $V_0$ has $d(v,u)\le5\delta$.}
Fix one such pair. For $w\in V_0$ take $\phi(w)$ to be the gain of a shortest
$u$-to-$w$ path. Every arc $ww'$ of $D$ internal to $V_0$ with
$w\ne w'$ and $c_{ww'}\le\delta a$ satisfies
\begin{equation}\label{gra:switch}
          \gamma(ww')+\phi(w)-\phi(w')\in L .
\end{equation}
First bound the vertex length $y_{w'}$ paid for entering $w'$. By
\eqref{gra:length} it suffices to find a nonempty path ending
at $w'$ of length at most $5\delta$. If $w'\ne u$, use a shortest
path from $u$, of length at most $2\delta$. If $w'=u\ne v$, use
a shortest path from $v$, of length at most $5\delta$. Finally, if $w'=u=v$, a shortest
path from $w$ to $v$ has length at most $2\delta$ and $w\ne w'$.
Thus $\ell(ww')=c_{ww'}/a+y_{w'}\le6\delta$.
Follow a shortest $u$-to-$w$ path and then $ww'$, or a
shortest $u$-to-$w'$ path. Close both by the same shortest paths from $w'$
to $v$ and from $v$ to $u$. Both closed walks have length at
most $(2+6+2+5)\delta<1$. Their gains lie in $L$ by
\cref{gra:estimate}, giving \eqref{gra:switch} by subtraction.

To bound the costs of table entries while preserving splitting, for each
remaining table $j$ in $V_0$ choose
\[
  s_j=2^i\tau,\quad 0\le i\le Z,\qquad
  \text{with no entry cost in }(s_j,2s_j].
\]
There are $Z+1$ disjoint intervals and at most $Z$ finite entries.
Keeping entries of cost at most $s_j$ preserves $(0,0)$ and,
on a branch satisfying \cref{gra:partitionstep}(a)--(c), the entry of $X$ by \cref{gra:partitionstep}(b). For any two retained endpoints use their
old splitting list. Applying \eqref{gra:partition} to a block
and its complement bounds the sum of their costs by $2s_j$.
Since both costs are nonnegative and neither lies in
$(s_j,2s_j]$, both are at most $s_j$. Thus every block survives
and the same list works for every partition.

Extend $\phi$ by zero on the isolated outside terminals and switch
by $\phi$ as in \cref{sec:walls}. On arcs this gives
\eqref{gra:switch}, and at a table it adds $\phi^\top \partial_jq$ to $h$. To see that all retained labels
now lie in $L$, split any retained entry from $(0,0)$. By the
singleton partition the cost of each increment is at most
\[
                    s_j\le 2^Z\tau=\delta a/2.
\]
For a zero-trace increment this bound is less than $3a$. The table is unreserved, since every branch fixes the reserved tables, so the increment's
label lies in $Y_j\subseteq H\subseteq L$.
Each unit transfer is an arc of $D$ of cost at most $\delta a$.
Both terminals lie in $V_0$ by conformality and are distinct by
\cref{gra:normalize}. Thus \eqref{gra:switch} applies.
Summing the switched increments proves the assertion.

By \cref{gra:split} the affine switch preserves splitting.
To see that it does so over $L$ itself, consider a splitting
list between retained entries. Each switched label increment
is the difference between two labels in $L$, the one at its
singleton block and the one at the starting entry.

This leaves a flow problem on the proper subgroup $L$.
For each $h\in L$ apply the inductive algorithm with switched
target $h$ and undo the switches on the returned entries. A
successful answer gives an assignment with original label $h-\phi^\top b'$
at precisely the returned cost. Write $\partial e$ for the net outflows of one unit on $e$. Summing over the arcs and tables
of this cell gives
\[
 \sum_e x_e\bigl(\gamma_e+\phi^\top\partial e\bigr)
       +\sum_j(h_j+\phi^\top \partial_jq_j)
 =\gamma^\top x+\sum_j h_j+\phi^\top b'.
\]
On a branch satisfying \cref{gra:partitionstep}(a)--(c), the restriction of $X$ survived the
cost cutoff, so the call for its switched label gives the guarantee.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:graphic} and consequences}

For $|G|=1$ apply \cref{gra:uncolored}. Otherwise use
\cref{gra:normalize}, impose the bounds of \cref{gra:sparse}, and test the estimates in \eqref{gra:scales}
by \cref{gra:estimate}. For each surviving estimate enumerate
the branches of \cref{gra:partitionstep} and compute the sets
of \cref{gra:cellstep}. Discard a branch if any set is empty.

\paragraph{Combining the local assignments.}
Every cell has a different membership vector of at most $2\Xi_4$
bits, so there are at most $2^{2\Xi_4}$ cells. Try all tuples of
one assignment per cell, at most $|G|^{2^{2\Xi_4}}$ possibilities.
Together with the fixed choices, retain those with label $r$,
undo the residual transformation, and verify feasibility and
cost against the input of this call.

If the residual problem is feasible, an estimate with $z\le \hat z\le2z$ survives and has a branch satisfying \cref{gra:partitionstep}(a)--(c). Its sets realize
all the local labels of $X$ simultaneously at no higher cost,
so the cheapest verified solution over all branches is optimal.
Absence of any such solution certifies infeasibility.

\Cref{gra:timeproof} bounds the running time and the bit sizes.\qed

\statementspace
\begin{corollary}[Flows, cycle packings, and matchings]\label{cor:gra:flows}
For every fixed finite abelian group $G$ one can solve each of the following minimum-cost
problems, with arbitrary rational costs and a prescribed sum of labels in $G$, by a deterministic strongly polynomial algorithm.
\begin{itemize}
\item Integral flows with prescribed balances and finite integral bounds.
\item Directed cycle packings.
\item Bipartite perfect matchings.
\end{itemize}
\end{corollary}

\begin{proof}
Omit the tables for the flow result. Subdividing a loop into a digon
through a private zero-balance vertex, with its cost and label on one
arc and its bounds on both, handles loops. For packings split each vertex $v$ by a zero-cost,
zero-label arc $v^-\to v^+$ and replace each arc $uv$ by
$u^+\to v^-$ with its original cost and label. With zero balances
and bounds $[0,1]$, integral flows are precisely packings. For perfect matchings orient edges from left to
right and use unit capacities and zero lower bounds. Give the
left vertices balance one and the right vertices balance minus one.
\end{proof}

\section{Ordered equations and constraints bounded on circuits}\label{sec:eqs}

This section proves \cref{thm:prefix} and
\cref{cor:activity,cor:readings}. \Cref{sec:regular,sec:near}
use \cref{cor:readings} to impose the enumerated values of a few
linear forms as additional equations. \Cref{sec:dilation} uses the
coordinate change in the proof of \cref{cor:readings}, and \cref{sec:affine} uses the description of circuit directions by cofactors before \cref{cor:readings}, the minor bound in the proof of \cref{cor:activity}, and the trials of \cref{lem:trial}. We replace an added equation $wx=t$
by $wx\equiv t\pmod M$, with $M$ chosen so that the minimum cost as a
function of the level $wx$ is convex on each residue class, and then
tilt the cost to reach $t$. For several equations we choose the moduli
in reverse order and, starting with \cref{thm:tu}, restore one
equation at a time.

To choose the modulus of each equation we bound how much its left-hand side changes
along one integral step in the kernel of the preceding equations.
For a rational subspace $U$ take an integral
matrix $B$ whose columns form a basis of $U$. For a set $I$ of
$\dim U$ row indices let $B_I$ be the corresponding square submatrix.
Define
\[
   \mu(U)=\frac{\max_I|\det B_I|}{\gcd_I|\det B_I|},
   \qquad \mu(0)=1,\qquad \mu_H=\mu(\operatorname{row}H).
\]
Changing the basis scales all maximal minors by the same factor, so
$\mu(U)$ is well defined.

Two elementary facts, proved in \cref{lem:minor}, explain the
choice of parameter. Passing to the orthogonal complement
preserves $\mu$, and every circuit of $U$ has entries of
magnitude at most $\mu(U)$. Thus a bound on $\mu_H$ controls
circuits of $\ker H$, even if individual entries of $H$ are large.

\begin{theorem}[Ordered equations]\label{thm:prefix}
Fix integers $k\ge0$, $D\ge1$, and a finite abelian group $G$.
Let $T$, $b$, $c$, $\gamma$, $r$, $\ell$, $u$ be as in \cref{thm:tu}, and
let $w_1,\ldots,w_k$ be integral rows with rational targets
$t_1,\ldots,t_k$, given in this order. Put $H_0=T$ and let $H_i$ be
$H_{i-1}$ with the row $w_i$ adjoined. If $\mu_{H_i}\le D$ for every
$i$, there is a deterministic strongly polynomial algorithm for
\eqref{eq:tu} with the additional equations $w_ix=t_i$, with the
outputs of \cref{thm:tu}. The algorithm does not verify the bounds
$\mu_{H_i}\le D$.
\end{theorem}

\subsection{Bounding the change in an added row}

Check rational consistency, then retain independent equations in order, starting with the rows of $T$, and number the $k_0\le k$ retained added equations from $1$.
Since the final kernel has $\mu\le D$, \cref{cor:finite} does the LP
preprocessing and lets us search, for the working objective, in a box of width at most
$2NmD$ in each coordinate, where $N$ is the number of variables
and $m=|G|$.

\statementspace[5]
\begin{stepclaim}[Row normalization]\label{clm:normalization}
In strongly polynomial time we can certify integer infeasibility
or replace the added equations by equivalent integral equations
$w_ix=t_i$ preserving all prefix row spaces, with
$\norm{w_i}_\infty\le D$ and, for every circuit $f$ of $\ker H_{i-1}$,
\begin{equation}\label{eq:one-gain}
              |w_i f|\le D^2.
\end{equation}
\end{stepclaim}
To obtain $w_i$, eliminate the entries on a column basis of
the preceding equations. Ratios of maximal minors give the
remaining coefficients up to a common factor. Expanding one
more minor along the new row bounds its change on a circuit.
\Cref{app:rownormal} gives the details. Henceforth $H_i$ denotes
the system with these normalized rows.

The steps we need are \emph{Graver vectors}~\cite{Graver}, nonzero integer
kernel vectors that cannot be written as a conformal sum of two nonzero
integer kernel vectors. Induction on the one-norm
decomposes any integral kernel vector conformally into such steps.
To apply \eqref{eq:one-gain} to a Graver vector, we expand it
in conforming circuits. The coefficients may be fractional, but
the next lemma bounds their sum independently of the dimension.

\statementspace[5]
\begin{lemma}[Conformal length]\label{lem:length}
Let $H_0,\dots,H_{k_0}$ be the prefix systems of the retained equations of \cref{thm:prefix}, with the rows
normalized as in \cref{clm:normalization}. There are computable
integers $\Lambda_j$ depending only on $D,j$, given by \eqref{eq:length}, such that, for any Graver vector $h$ of $H_j$ and any conformal expansion
$h=\sum_f c_f f$ in circuits of $\ker H_j$ with
$c_f\ge0$, we have $\sum_f c_f\le \Lambda_j$.
In particular
\[
              |w_i h|\le D^2 \Lambda_{i-1}
       \qquad\text{for every Graver vector $h$ of } H_{i-1}.
\]
\end{lemma}

Reverse column signs so $h\ge0$. We delete
coordinates until every nonnegative $T$-circuit on the remaining
support satisfies the added equations. To enforce one row, maximize
it and its negative on the remaining part of the box $[0,h]$
in $\ker T$. A positive maximum gives a coordinate tight at every optimizer, which we delete. This lowers the maximum by at least that entry of $h$, and the previous stage bounds the maximum. After at most one more deletion, every conforming circuit of $\ker H_j$ meets the deleted coordinates, so $\sum_f c_f$ is at most the sum of $h$ over them. \Cref{app:conformal} gives
the details.

\subsection{From congruences to equations (proof of Theorem~\ref*{thm:prefix})}

\subsubsection{Interpolation at one level}

Take the $k_0$ normalized equations $w_i x=t_i$. Fix
a finite box and choose moduli in decreasing order of $i$ by
\[
  \tilde G_i=G\times\prod_{j>i}\Z/M_j\Z,\qquad
  E_i=|\tilde G_i|D^2\Lambda_{i-1},\qquad M_i=E_i\cdot E_i!.
\]
Let $X_i$ consist of the integral points satisfying the original TU
system, box, and label constraint, the first $i$ additional equations,
and $w_jx\equiv t_j\bmod M_j$ for $j>i$. Thus $X_0$ requires only
one label constraint on the TU system, and $X_{k_0}$ is our target set.
In $\tilde G_i$ a point $x$ has label $(\gamma^\top x,(w_jx\bmod M_j)_{j>i})$.
At step $i$ call $s(x)=w_i x$ the \emph{level} of $x$.
All levels in $X_{i-1}$ are congruent to $t_i$ modulo $M_i$.

\statementspace[4]
\begin{lemma}[Interpolation]\label{lem:interpolate}
If a convex combination of points of $X_{i-1}$ has level
$\bar t\equiv t_i\bmod M_i$, the same vector is a convex combination
of points of level $\bar t$ in that set.
\end{lemma}
\begin{proof}
Put $M=M_i$ and $E=E_i$. Take $x,y\in X_{i-1}$ at levels
$s^-,s^+$ with $s^+-s^-\ge2M$. Split $y-x$ conformally into Graver
vectors of $H_{i-1}$. Since $x$ and $y$ have the same label in
$\tilde G_i$, we can group these into minimal nonempty zero sums of
their labels in $\tilde G_i$. Each group has at most
$|\tilde G_i|$ terms, so its level change has magnitude at most $E$
by \cref{lem:length}.

For each positive change $d$, batch the groups of that change
in lots of $E!/d$. The unused positive changes contribute less
than $E!$ per $d$, hence less than $M$ altogether. Since the
positive changes sum to at least $2M$, take $E$ full batches.
Their sum $v$ has level $M$. Thus $x+v,y-v$ belong to
$X_{i-1}$ by conformity, the zero labels, and the fact that
$M$ preserves the current congruence.

Now take a combination as in the statement. Among the
representations of the same vector as a convex combination of points
of the finite set $X_{i-1}$, choose one minimizing the weighted sum of
$(s-\bar t)^2$ over its points. Unless all points of positive weight have level $\bar t$,
two of them have levels on opposite sides of
$\bar t$. Both are congruent to $\bar t$ modulo $M$, so they differ by
at least $2M$. Moving the same small weight from each to its inward
replacement preserves the vector and lowers the sum, a contradiction.
\end{proof}

Thus if $X_{i-1}$ is nonempty, every level congruent to $t_i$
modulo $M_i$ between two attained levels is attained: apply
\cref{lem:interpolate} to a convex combination of two points with
that level. For every linear cost the minimum costs at these levels
form a convex sequence. Indeed, joining two cheapest points and
applying \cref{lem:interpolate} gives a point at each intermediate
level at or below the line.

\subsubsection{Finding the point at a prescribed level}

\begin{proof}[Proof of \cref{thm:prefix}]
Use the finite box and normalization above. Given an optimizer
over $X_{i-1}$ for arbitrary linear costs, we construct one over
$X_i$. In each invocation clear the incoming denominators
and apply \eqref{eq:digits} afresh; write $\hat c$ for the resulting
cost and keep it fixed throughout the invocation. Each attained level now has a unique
cheapest vector.

Let $K$ be one more than the sum of $|\hat c_j|$ times the width of
coordinate $j$, so $K$ exceeds the range of $\hat c$ on the box.
Minimizing $\hat c\pm Ks$ gives cheapest points at the two extreme
levels. Report infeasibility if there is no point or if $t_i$
is outside this bracket. Whenever we find a cheapest point at
$t_i$, return it.

Otherwise let $x,y$ be our cheapest points at levels $s^-<t_i<s^+$; from
now on the bracket is $[s^-,s^+]$.
Let $\vartheta$ be the line through their level-cost pairs. Minimize
$\hat c-\vartheta(s)$ over $X_{i-1}$, clearing the slope by $s^+-s^-$.
\begin{itemize}
\item If the minimum is negative, the minimizer is cheapest
at its level, which lies strictly inside the bracket.
Indeed, a convex function lies on or above the extension of a secant
outside its interval, by \cref{lem:interpolate}. Unless we
have finished, replace the endpoint on the same side of $t_i$
and repeat.
\item Otherwise $\vartheta$ lies on or below the minimum cost at every level. Return
\[
             \frac{(s^+-t_i)x+(t_i-s^-)y}{s^+-s^-}.
\]
By \cref{lem:interpolate} this point is a convex combination of points of $X_i$. It attains the lower bound
$\vartheta(t_i)$, so is a convex combination of cheapest
points of $X_i$. These all coincide by \eqref{eq:digits}.
\end{itemize}

Let $R\le2NmD$ be the width of the box. The level range is at most
$NDR$ by \cref{clm:normalization}. Each improvement shrinks the
integer gap, so at most $NDR+2$ calls suffice per invocation.
The recursion has depth $k_0$ and makes at most $(NDR+2)^{k_0}$ calls to \cref{thm:tu} on
$X_0$. For fixed $k,D,G$ this is polynomial, and the label group has order depending only on $k,D,|G|$.
No Graver decomposition is needed by the algorithm.

Every query of an
invocation passes to the optimizer over $X_{i-1}$ one of the linear
costs $\hat c\pm Kw_i$ and $(s^+-s^-)\hat c-(\hat c(y)-\hat c(x))w_i$, where $\hat c(x)$ denotes
the cost of $x$. Since $K$ and $|\hat c(y)-\hat c(x)|$ are at most $1+NR\|\hat c\|_\infty$, each entry of these costs has
encoding size at most that of $\hat c$ plus
$O(\log(2+NDR))$ bits. Applying \eqref{eq:digits} at the next level adds
$O(N\log b_0)$ bits, with $b_0$ polynomial in $N$ and $R$. So the
encoding size grows by an additive polynomial amount per level, over
at most $k$ levels. The returned point is the unique cheapest point
at level $t_i$, so it is integral and the final division is exact. At the top level we return it together with any improving direction saved by \cref{cor:finite}.
\end{proof}

\subsection{Constraints bounded on circuits (proof of Corollary~\ref*{cor:activity})}

We give
one version for systems of equations with bounds on $x$ and
another for systems with bounds on $Tx$.

Aprile et al.~\cite[Lemma~3]{Aprile} relate a bound on minors after adding one row to a bound on its values on circuits. They use the latter condition to prove proximity for additional equations~\cite[Theorem~4 and Proposition~5]{Aprile}. Here we use it to bound the minors at each stage of \cref{thm:prefix}.

\begin{proof}[Proof of \cref{cor:activity}]
Give each linear form its own variable $s_i$ with the prescribed bounds
and impose $w_i x-s_i=0$. The circuits of $\ker[T\ 0]$ are those of
$\ker T$, extended by zeros, and the signed unit vectors of the $s_i$. Each row $w_ix-s_i$ takes
a value of magnitude at most $\beta'=\max\{1,\beta\}$ on all of them.
After retaining independent initial rows, every nonzero maximal
minor with $i$ added equations contains a column basis for the
initial rows. Eliminating this unimodular basis leaves an $i$ by $i$
matrix of evaluations on fundamental circuits, obtained by placing
a one in an outside column and completing on the basis. Hence $\mu_{H_i}\le i!(\beta')^i\le D:=k!(\beta')^k$ for all $i\le k$, and \cref{thm:prefix} applies. The
extra variables have zero cost and label, and their values agree
with $w_i x$ even along recession directions.
\end{proof}

For a rational full-column-rank matrix $A$ with $n$ columns, a \emph{circuit direction} of $A$ is
a primitive integral vector $v$ such that the rows vanishing on $v$
have rank $n-1$. This is equivalent to $Av$ spanning a circuit line of
$\operatorname{col} A$. Indeed, the common nullspace of the vanishing
rows maps under $A$ bijectively onto the vectors in
$\operatorname{col} A$ supported on $\operatorname{supp}(Av)$. When $A$ is TU, choosing
$n-1$ independent vanishing rows gives $v$ up to sign by their signed
cofactors. These cofactors are minors of $A$, so they lie in
$\{0,\pm1\}$ and are not all zero. Each nonzero entry of $Av$ is, up to sign, a minor of
$A$ as well, so $Av$ is primitive.

\statementspace
\begin{corollary}[Constraints bounded on circuit directions]\label{cor:readings}
Fix nonnegative integers $k,\beta$ and a finite abelian group $G$. Let $T$ be TU of
full column rank, and let up to $k$ integral rows $w_i$ satisfy $|w_i v|\le \beta$ for
every circuit direction $v$ of $T$. Then the conclusion of \cref{thm:tu} holds for
minimizing a rational linear cost over integral $x$ subject to integral interval
constraints, with infinite ends allowed, on $Tx$ and on the forms $w_ix$, and to a
prescribed label on $x$ in $G$.
\end{corollary}
\begin{proof}
Write $y=Tx$ with the rows of a row basis $P=T_S$ first; $\det P=\pm1$
since $T$ is TU. Since $TP^{-1}=\binom{I}{T'}$ is TU by completion with identity rows,
$y$ satisfies the TU equations
$[-T'\ I]y=0$. Substituting $x=P^{-1}y_S$ recovers
the integer variables and expresses the cost, the extra forms, and
the label in terms of $y$. Since $\ker[-T'\ I]=\operatorname{col}T$, the preceding paragraph shows that its circuits are the vectors $Tv$ for
circuit directions $v$ of $T$, on which the substituted forms take the values $w_iv$. So \cref{cor:activity} applies.
\end{proof}

\section{Strict modularity and proximity in the column space}\label{sec:lattice}

We now apply the TU algorithm with a label constraint
(\cref{cor:ineq}) to integer programs whose constraint matrices have
bounded maximal minors. This section proves \cref{thm:strict} with
\cref{lem:lattice}, and states the proximity bound \cref{lem:readbox},
which \cref{sec:regular,sec:dilation}
use.
Recall that \eqref{eq:ip} asks us to minimize $c^\top x$ over
integral $x$ with $Ax\le b$ and $\gamma^\top x=r$. We can
include two-sided constraints by repeating and negating rows.
For dependent columns, \cref{lem:rank} gives a reduction to full
column rank that preserves a bound $\Delta$ on the magnitudes of rank-order minors.

\subsection{Strict modularity (proof of Theorem~\ref*{thm:strict})}

Choose a row basis $B=A_I$ and put $d=|\det B|$. The vector
$y=Ax$ determines $x$ through $z=y_I=Bx$, so we need to recognize
the integral $z$ for which $B^{-1}z$ is integral and has the
prescribed label. For example, with $B=\operatorname{diag}(2,1)$,
integrality requires $z_1$ even, while additionally requiring $x_1$
odd gives $z_1\equiv2\bmod 4$. The two index-two conditions thus
combine into a single cyclic quotient of order four.

\begin{lemma}[Integrality and label in one group]\label{lem:lattice}
Let $G$ be a finite abelian group, let $B\in\Z^{n\times n}$ be nonsingular with $d=|\det B|$, let
$\gamma\in G^n$ and $r\in G$, and let $\Pi\colon\Z^n\to G$ be
$x\mapsto\gamma^\top x$. One can reject
an unattainable $r\notin\operatorname{im}\Pi$ or construct the
group and quotient map
\[
    \hat G=\Z^n/B\ker\Pi,\qquad \psi\colon\Z^n\longrightarrow \hat G,
       \qquad |\hat G|=d\,|\operatorname{im}\Pi|,
\]
and a target $\hat r$ such that for $z\in\Z^n$,
\[
    \psi(z)=\hat r
       \quad\Longleftrightarrow\quad
       B^{-1}z\in\Z^n\ \text{ and }\ \Pi(B^{-1}z)=r.
\]
The construction, including coordinate labels for $\psi$, is
strongly polynomial for bounded $d$ and $|G|$.
\end{lemma}
\begin{proof}
The determinant-index formula gives $[\Z^n:B\Z^n]=d$, and
injectivity of $B$ gives $[B\Z^n:B\ker\Pi]=|\operatorname{im}\Pi|$.
Multiplying yields the claimed order. A breadth-first search in $G$
from zero, adding coordinate labels, finds $x^0$ with $\Pi(x^0)=r$
or certifies that none exists, since positive sums generate the
subgroup. Set $\hat r=\psi(Bx^0)$. The equivalence follows by testing
whether $z-Bx^0\in B\ker\Pi$.

To construct $\hat G$, repeat the search from zero with the images of
the unit vectors. Two representatives $z,z'$ agree in $\hat G$ precisely
when $dB^{-1}(z-z')$ is divisible entrywise by $d$ and the resulting
quotient has zero label. This test uses only linear solves and
division with remainder, and serves also to tabulate addition and
evaluate $\hat r$. There are at most $d|G|$ classes, each reached by
a path of length less than $d|G|$.
\end{proof}

For strictly $\Delta$-modular matrices without a prescribed
label, Nägele, Nöbel, Santiago, and Zenklusen \cite[Lemma~3]{NNSZ} give the reduction to simultaneous congruences.

\begin{proof}[Proof of \cref{thm:strict}]
Every maximal minor of $AB^{-1}$ is $0$ or $\pm1$, so $AB^{-1}$ is TU by
completion with identity rows, as in \cref{sec:intro}. If \cref{lem:lattice} rejects $r$, the problem is infeasible. Otherwise \cref{cor:ineq} minimizes
$c^\top B^{-1}z$ subject to $AB^{-1}z\le b$ and the label from
\cref{lem:lattice}. Applying $B^{-1}$ recovers integral points and
takes any integral improving direction in $B\ker\Pi$ to an
improving direction of label zero.
\end{proof}

\subsection{A proximity bound for the values $y=Ax$}

The values $y=Ax$ can be restricted to short intervals
even when the coordinates of $x$ have a much larger range.

\statementspace[5]
\begin{lemma}[Proximity in the column space]\label{lem:readbox}
Fix $\Delta\ge1$ and a finite abelian group $G$, and let
$A\in\Z^{p\times n}$ in \eqref{eq:ip} have full column rank and
$\Delta(A)\le\Delta$. We can perform the LP preprocessing of \cref{app:status} in
strongly polynomial time and obtain an optimal vertex $x^*$
for the working objective whenever the relaxation is feasible.
If \eqref{eq:ip} is feasible, some integer optimum for that
objective satisfies
\begin{equation}\label{eq:readbox}
      \norm{Ax-Ax^*}_\infty\le(n+|G|-1)\Delta.
\end{equation}
\end{lemma}

Each circuit line of $\operatorname{col}A$ contains a vector $Av$
with $v$ integral and $\norm{Av}_\infty\le\Delta$, by cofactors: its
nonzero entries are, up to sign, maximal minors of $A$. \Cref{app:rowbox}
proves this and combines it with a zero-sum argument.

Consequently, for any row basis $B$, we may impose
$\norm{Bx-\lfloor Bx^*\rfloor}_\infty\le(n+|G|-1)\Delta$.

\section{Regular row matroids after deletions of bounded rank}\label{sec:regular}

This section proves \cref{thm:regform,thm:regular}; \cref{sec:near} reuses \cref{thm:regform} and the lemmas of this section.
As in the strictly modular case we work in coordinates $z=Bx$
of a row basis. On a regular row submatrix we keep the unit entries of $AB^{-1}$
as a TU matrix $T_0$, with zero rows elsewhere. The rows of a row basis of
$E=AB^{-1}-T_0$ are bounded on circuits, and their enumerated values determine $Ez$.

\subsection{Testing regularity by diagonal scaling}

For a matrix $M$, its \emph{support graph} has one vertex for each
row and each column, with an edge $ij$ whenever $M_{ij}\ne0$.

\statementspace[4]
\begin{lemma}[Scaling test]\label{lem:scales}
Let $C$ be a rational matrix of full column rank. Choose
any row basis $B$ and put $M=CB^{-1}$. The row matroid of $C$
is regular if and only if the sign pattern $T_{ij}=\operatorname{sign}M_{ij}$ is TU and,
for some positive $u_i,t_j$,
\begin{equation}\label{eq:scales}
       M_{ij}=(u_i/t_j)T_{ij}.
\end{equation}
One can test these conditions and find the scales in strongly
polynomial time.
\end{lemma}

The existence of the scales reflects the theorem of Brylawski and Lucas~\cite{BL} that any two representations of a binary matroid over the same field are projectively equivalent (see also \cite[Proposition~6.6.5]{Oxley}). We give a direct proof that also computes the scales.

To see where the scales come from, normalize a TU representation
on the same basis. Each induced cycle of the support graph
gives a square submatrix with just two nonzero determinant terms.
These cancel by total unimodularity, and the row matroid forces
the same cancellation in $M$. Thus the magnitudes on alternate
edges have equal products, allowing us to propagate the scales
consistently. We prove this and give the test in
\cref{app:recognition}.

\subsection{The rank bound (proof of Theorem~\ref*{thm:regform})}

Apply \cref{lem:scales} with $C=A$. Group rows of $M$ by equal
scale $u_i$ and columns by equal scale $t_j$. A nonzero entry
has magnitude one exactly when these scales agree.

\begin{stepclaim}[Block structure]\label{clm:blocks}
After permuting rows and columns, $T_0$ consists of disjoint
rectangular blocks of $T$ and zero rows, and each basis row of $M$ lies
in the block of the column where it has its unit entry. In particular
$T_0$ is TU.
\end{stepclaim}
\begin{proof}
The blocks are the pairs of a row class and a column class of equal
scale. The basis row $i$ for column $j$ has $M_{ij}=1$, so $u_i=t_j$.
\end{proof}

Let $\theta_0$ be the sum over row scale classes of the ranks of
$M-T_0$ restricted to each class. This bounds
$\operatorname{rank}(M-T_0)$ from above. Let $K$ be the set consisting of the $n$
basis rows of $M$ and, for each scale class, rows forming a row basis
of that class's part of $M-T_0$. Since $M-T_0$ is zero on the basis rows,
none of the chosen error rows is a basis row, so $|K|=n+\theta_0$. For a class with scale $u$, $M$ agrees with $T_0$ on the rows of the class and the columns of scale $u$. Deleting these columns therefore kills
the basis rows of the class, which have their only nonzero entry
there, and leaves the chosen error rows, which are independent. So a
dependence among the rows of $K$ in the class has zero coefficient on
the error rows and then on the basis rows. Hence the rows of $K$ in
each class are independent, and this persists when rows are
deleted.

Keep the rows of $K$. By \eqref{eq:scales} the determinant magnitude of a basis of kept rows is
proportional to the product of its scales, since every nonzero maximal minor of the TU matrix $T$ is $\pm1$.
While more than $n$ kept rows remain, choose a kept row $e_*$ of
least scale among those we can delete without lowering rank. Every basis of the kept rows of
minimum determinant magnitude contains $e_*$. Suppose a basis of minimum determinant magnitude omits $e_*$, and expand $e_*$
in it. Each row used with nonzero coefficient can be
exchanged for $e_*$, giving another basis of the kept rows, so that row lies
in the span of the other kept rows. It is therefore deletable and has
scale at least $u_{e_*}$.
At least one of these rows has larger scale, since the kept rows of a class are independent.
Exchanging that row for $e_*$ decreases the determinant magnitude, a contradiction.

Delete $e_*$. The kept rows still span, so deletion stops at a basis
after $\theta_0$ steps, and the minimum strictly increases at each of them. Including the final basis, these $\theta_0+1$ minima are distinct
magnitudes of nonzero maximal minors of $M$. Each maximal minor of $A$ is the corresponding
minor of $M=AB^{-1}$ times $\det B$, so these minima times $|\det B|$ are
distinct magnitudes of nonzero maximal minors of $A$, and $\theta_0+1\le \theta$.\qed

\subsection{Optimization after row deletions (proof of Theorem~\ref*{thm:regular})}

For \cref{thm:regular}, assume full column rank by
\cref{lem:rank}. This preserves all dependencies among the
row indices, even after deletions.

\statementspace[5]
\begin{stepclaim}[Finding a regular submatrix]\label{clm:regcore}
Let $A\in\Q^{p\times n}$ have full column rank, and suppose that
deleting a set of rows of rank at most $k$ leaves a regular row
matroid. In at most $(p+1)^k$ trials we can find a full-column-rank
row submatrix $C$ of $A$ with regular row matroid such that the
omitted rows have rank at most $k$.
\end{stepclaim}

It suffices to guess a basis of the deleted rows, remove every
row in its span, and restore enough independent rows to recover
full rank. We justify this procedure in \cref{app:recognition}.

\begin{lemma}[Circuits on each block]\label{lem:native}
Let $M$ be a rational matrix with $n$ columns whose rows include
the $n$ identity rows. Let $T_0$ be a TU matrix obtained from $M$
by keeping rectangular blocks with pairwise disjoint row sets and
pairwise disjoint column sets, each identity row kept with its
column, and setting all other entries to zero. Put $E=M-T_0$.
Then for every circuit direction $v$ of $T_0$ the vector $Mv$
spans a circuit line of $\operatorname{col}M$. In particular
$\norm{Ev}_\infty\le\mu(\operatorname{col}M)+1$.
\end{lemma}
\begin{proof}
For each block with column set $J$ let $v_J$ agree with $v$ on $J$
and vanish elsewhere. Since the blocks of $T_0$ have disjoint row and column sets, $T_0v$
is the sum of the vectors $T_0v_J$ over the blocks, with disjoint
supports, and each is nonzero when $v_J\ne0$ by the identity rows. As
$T_0v$ spans a circuit line of $\operatorname{col}T_0$, $v$ is
supported on one block $J$. The rows of this block vanishing on $v$ have
rank $|J|-1$, since the rows of $T_0$ vanishing on $v$ have rank
$n-1$ and the other blocks contribute at most $n-|J|$. Their full rows in $M$ agree on $J$ with
these rows, so still vanish on $v$. Together with the identity
rows outside $J$ they give $n-1$ independent vanishing rows of
$M$, proving the first assertion.

By total unimodularity $T_0v$ has entries in $\{0,\pm1\}$.
Some identity coordinate of $Mv$ is therefore $\pm1$.
The primitive integral generator of its line must be an
integer multiple of $Mv$, so \cref{lem:minor} bounds
$\norm{Mv}_\infty$ by $\mu(\operatorname{col}M)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:regular}]
Find $C$ by \cref{clm:regcore}. Choose any row basis $B$ of $C$ and put $M=AB^{-1}$.
Form $T_0$ on $C$ as in \cref{thm:regform} and give it zero
rows elsewhere; by \cref{clm:blocks} it consists of
disjoint rectangular blocks, each identity row kept with its column.
The maximal minors of $C$ are maximal minors of $A$, so their nonzero
magnitudes take at most $\Delta$ values. By \cref{thm:regform} for $C$,
and since the rows left out of $C$ have rank at most $k$, we have
\[
          M=T_0+E,\qquad \operatorname{rank}E\le\Delta-1+k .
\]

With $z=Bx$, use \cref{lem:lattice} to impose the label
$\psi(z)=\hat r$ and \cref{lem:readbox} to restrict $z$ to a box
of polynomial width, stopping if either reports infeasibility. Put $d=|\det B|$, a maximal minor of $A$, so $d\le\Delta$. Row replacement shows
that $dM$ is integral with entries of magnitude at most $\Delta$.
Every entry of $E$ is an entry of $M$ or zero, so $dE$ is integral
with entries of magnitude at most $\Delta$ as well.

Let $E'$ be a row basis of $dE$ chosen among its rows. It has at most $\Delta-1+k$ rows, and $E'z$ determines $Ez$ linearly.
Enumerate integral values $\tau$ of $E'z$ using the row ranges
on the box. These have polynomial width. For each tuple compute the implied $e=Ez$
and minimize the working objective at $B^{-1}z$ over the box subject to
\[
     T_0z\le\lfloor b-e\rfloor,\qquad E'z=\tau,\qquad
     z\in\Z^n,\qquad \psi(z)=\hat r .
\]

Since $\mu(\operatorname{col}M)=\mu(\operatorname{col}A)\le\Delta$,
each row of $E'$ takes values of magnitude at most $d(\Delta+1)\le\Delta(\Delta+1)$ on
circuit directions of $T_0$ by \cref{lem:native}.
Use \cref{cor:readings}, intersecting the upper bounds on the identity rows of $T_0$ with the box.

The equations enforce the guessed correction exactly, so applying
$B^{-1}$ recovers a feasible solution of the original system.
Since every feasible point in the box occurs in a trial, we
return a best successful trial together with any saved improving
direction, or report infeasibility if all fail.
The remaining linear solves, interval calculations, and rounding
of rational bounds have polynomial bit length by \cref{sec:foundation}.
\end{proof}

\section{Regularity with unit rows after deletions of bounded rank}\label{sec:near}

This section proves \cref{thm:near} and \cref{cor:deletions}, which \cref{sec:affine} extends.

\statementspace
\begin{theorem}[Regularity with unit rows after deletions of bounded rank]\label{thm:near}
Fix integers $\Delta\ge1$ and $h,k\ge0$ and a finite abelian group
$G$. Let $A\in\Z^{p\times n}$ have all square minors of magnitude
at most $\Delta$, let $c\in\Q^n$, $\gamma\in G^n$, $r\in G$, and let
$\ell\le x\le u$ and $\ell'\le Ax\le u'$ be integral intervals with
infinite ends allowed. Suppose there are column indices $J$ and row
indices $R$, with complements $\bar J$ and $\bar R$, such that $\operatorname{rank} A_{\cdot,J}\le h$,
$\operatorname{rank} A_{R,\bar J}\le k$, and the matrix
\begin{equation}\label{eq:near}
                                                  \binom{I_{\bar J}}{A_{\bar R,\bar J}},
\end{equation}
with $I_{\bar J}$ the identity on the columns $\bar J$,
has a regular row matroid, as it does if $A_{\bar R,\bar J}$ is TU.
Then
\[
 \min\{c^\top x:\ \ell\le x\le u,\ \ell'\le Ax\le u',\
        x\in\Z^n,\ \gamma^\top x=r\}
\]
has a deterministic strongly polynomial algorithm with the outputs
of \cref{thm:tu}. The sets $J,R$ need not be given.
\end{theorem}

\Cref{cor:deletions} follows by taking each rank bound equal
to the bound on the number of deletions and using the intervals
$(-\infty,b_i]$ on the rows of $A$.

\paragraph{Sketch of the proof.}
We apply the argument of \cref{sec:regular} to $\binom IA$, which
carries the bounds on $x$ as unit rows; the deleted columns get
their own identity block. We first find
the deleted rows and columns (\cref{clm:findnear}). A TU matrix $T_0$
then agrees with $\binom IA$ up to an error of bounded rank. We enumerate the values of a row basis of the error on a box given by
proximity, as in \cref{sec:regular}; they determine the error's product with $x$.

\begin{stepclaim}[Recognition]\label{clm:findnear}
Under the hypotheses of \cref{thm:near} we can find $J,R$
satisfying the rank bounds and the regularity condition
\eqref{eq:near} in strongly polynomial time.
\end{stepclaim}

We try each possible basis of the deleted columns, including
in $J$ every column it spans. We then repeat the procedure for
the deleted rows restricted to the remaining columns.
The unit rows in \eqref{eq:near} ensure that this enlargement
preserves regularity, as proved in \cref{app:recognition}.

\begin{proof}[Proof of \cref{thm:near}]
Find $J,R$ as above and take $M=\binom{I_n}{A}$ with basis $I_n$.
By unit expansion its maximal minors are bounded by $\Delta$, so $\mu(\operatorname{col}M)\le\Delta$.
With the given cost and labels on $x$ and zero on $Ax$, apply \cref{cor:finite}
to $\operatorname{col}M=\{(x,Ax)\}$, stopping if it reports infeasibility, to obtain a box of polynomial width on $x$.

On $\bar J$ keep the matrix that \cref{thm:regform} gives for
\eqref{eq:near} with the identity basis; by \cref{clm:blocks} it
consists of disjoint rectangular blocks, each identity row kept with
its column. On $J$ keep just its own identity block. Set everything
else to zero. These blocks have disjoint rows and columns, so the
result $T_0$ is TU, contains the entire identity, and has the block
form that \cref{lem:native} requires. In $M-T_0$
the part on $J$ has rank at most $h$, the part on $R,\bar J$
has rank at most $k$, and the remainder has rank at most
$\Delta-1$ by \cref{thm:regform} and unit expansion.

Put $E=M-T_0$. \Cref{lem:native} gives $\norm{Ev}_\infty\le\Delta+1$
for every circuit direction $v$ of $T_0$. The entries of $E$ are entries of $A$ or zero, so they have
magnitude at most $\Delta$. Since also $\operatorname{rank}E\le
h+k+\Delta-1$, a row basis $E'$ of $E$ chosen among its rows has at most $h+k+\Delta-1$ rows. Enumerate the values $\tau$ of $E'x$
on the box. For each $\tau$ the vector $Ex$ is determined; skip $\tau$ if this vector is not integral. Intersect the variable intervals with the box, shift the
intervals on $Mx$ by $-Ex$, and solve for $T_0x$ under the working
objective with $E'x=\tau$, $x\in\Z^n$, and $\gamma^\top x=r$ by
\cref{cor:readings}. Return the best successful trial together with the $x$-part of any saved improving
direction, or report infeasibility if all trials fail.
\end{proof}

\section{Dilations at bound three (proof of Theorem~\ref*{thm:dilation})}\label{sec:dilation}

This section proves \cref{thm:dilation}, without the structural
hypotheses of \cref{sec:regular,sec:near}. Write $P=\{x:Ax\le b\}$, so that $tP=\{x:Ax\le tb\}$.
As in \cref{thm:dilation}, the integer $t\ge2$ is part of the input
and every rank-order minor of $A$ has magnitude at most three.
First suppose $A$ has full column rank, and let $v$ be a vertex of $P$ optimal for the
working objective, which we again write $c^\top x$.
At $tv$ retain only the inequalities tight there, obtaining a
translated cone containing $tP$. Veselov and Chirkov~\cite{VC} and Artmann, Weismantel, and Zenklusen~\cite{AWZ} use the cone at an optimal LP vertex in the bimodular case. To bring an integer optimum of
this relaxation back to $tP$, we must limit its displacement $d$
from $tv$ so that for each omitted row $i$,
\[
                    A_i d\le t(b_i-A_i v).
\]
The determinant bound limits the change in $A_i x$ in a single
circuit step. We will need at most two circuit steps and use the possible
denominators of $A_i v$ to compare their combined effect with the
right-hand side.

\subsection{An optimum of the cone problem with at most two circuit steps}

Suppose $tv$ is fractional. Let $R$ index the rows tight at
$v$. Let $h$ be the least positive integer with $hv\in\Z^n$. Cramer's rule on the tight equations of a basis shows that $h$ divides every nonzero maximal minor of $A_R$. Since $tv$ is
fractional, $h\nmid t$ and $h>1$. Thus $h\in\{2,3\}$, and every
nonzero maximal minor of $A_R$ has magnitude $h$. For a tight
row basis $B=A_I$, strict modularity gives a TU matrix
$D=A_R B^{-1}$ containing $I_n$.

Write $z=tb_I-Bx$. Dropping all nontight inequalities gives
\begin{equation}\label{eq:dilation}
   \min\{-c^\top B^{-1}z:
             Dz\ge0,\ z\in\Z^n,\ [z]=[tb_I]\text{ in }\Z^n/B\Z^n\}.
\end{equation}
Here we subtract the constant $c^\top tv$ and use a group of
order $h$ by \cref{lem:lattice}. On the real cone $-c^\top B^{-1}z$ is
nonnegative, since a sufficiently short step along $-B^{-1}z$ is
feasible at $tv$. Thus zero is an integral optimum when we drop the label constraint.

\begin{stepclaim}[Number of circuits]\label{clm:shortcone}
In strongly polynomial time we can certify infeasibility of
\eqref{eq:dilation} or find an optimum $z$ such that $Dz$ is a
conformal sum of at most $h-1$ circuits of $\operatorname{col}D$.
Every summand has the form $Df$ with $[f]\ne0$.
\end{stepclaim}
\begin{proof}
Since $Dz=tb_R-A_Rx$, its entries are the slacks of the rows
tight at $tv$. Represent $Dz$ by TU equations as in the proof of
\cref{cor:readings}, with the label on the identity rows.
By \cref{lem:local} we may restrict $Dz$ to $[0,h-1]^R$.
Among optima of \eqref{eq:dilation} in this box we minimize the
sum of these slacks. For this, scale the primary cost to integers
and multiply by $1+|R|(h-1)$ before adding the sum. We solve by
\cref{thm:tu}, reporting infeasibility if \eqref{eq:dilation} is infeasible.

In a conformal decomposition of the returned $Dz$ into integral
circuits, any nonempty zero-sum sublist of classes could be removed
without increasing primary cost, while strictly decreasing the sum of
the slacks. Thus there are at most $h-1$ circuits, all of nonzero
class. Each has the form $Df$ for a circuit direction $f$ of $D$.
\end{proof}

\subsection{Restoring the omitted inequalities}

The secondary objective matters here. Consider minimizing $-x_1$
subject to $3x_1\le1$, $x_2\le0$, and $-x_1-x_2\le0$. Take
$v=(1/3,0)$ and $t=2$, with the first two rows as $B$.
Every $(2,j)$ with $j\in\Z_{\ge0}$ minimizes \eqref{eq:dilation}
and decodes to $(0,-j)$. Minimizing the sum of the slacks selects
$j=0$, precisely the choice satisfying the omitted inequality.

\begin{stepclaim}[Feasibility after decoding]\label{clm:decodecone}
For any optimum as in \cref{clm:shortcone}, the point
$x=tv-B^{-1}z$ is an integer point of $tP$.
\end{stepclaim}
\begin{proof}
The label constraint gives integrality, and $Dz\ge0$ enforces the
rows in $R$. For a circuit direction $f$ of $D$ and any row $i\notin R$,
\begin{equation}\label{eq:dilation-gain}
                              |A_iB^{-1}f|\le 3/h .
\end{equation}
Indeed take $n-1$ independent rows of $D$ vanishing on $f$. Their cofactor vector is $\pm f$,
since $D$ is TU, so appending the row $A_iB^{-1}$ gives a
determinant of magnitude $|A_iB^{-1}f|$. The corresponding original rows give a maximal minor of
$A$ of magnitude $h|A_iB^{-1}f|$, a rank-order minor since $A$ has full column rank, so
$h|A_iB^{-1}f|\le3$.

For $i\notin R$ the slack at $tv$ is $t(b_i-A_i v)\ge t/h$.
If $h=2$, then $t$ is odd, hence at least three. The single
circuit changes $A_i x$ by at most $3/2$, which suffices.

Suppose $h=3$. If $A_i v$ is integral, the slack is at least
$t\ge2$, enough for both possible circuits by
\eqref{eq:dilation-gain}. Otherwise the map
$[u]\mapsto A_iB^{-1}u\bmod\Z$ on the group of order three
is nontrivial, by evaluation on $b_I$, and hence injective.
Since each circuit has nonzero class, $A_iB^{-1}f$ is
nonintegral with denominator dividing three and magnitude at most
one, hence at most $2/3$. Even after two changes we have
$A_i x-tb_i\le 4/3-t/3<1$, so integrality gives feasibility.
\end{proof}

\begin{proof}[Proof of \cref{thm:dilation}]
Use \cref{lem:rank} with trivial group to reduce to full column
rank. Apply \cref{lem:readbox} to the undilated problem, stopping if
$P$ is empty, since then so is $tP$. This gives the vertex $v$ and the
working objective, which is zero if the relaxation over $P$ is
unbounded. If $tv$ is integral, it already suffices.
Otherwise use \cref{clm:shortcone}. Since the cone problem is a
relaxation, its infeasibility implies infeasibility of the integer
problem, and \cref{clm:decodecone} turns the returned optimum into
an optimum of the integer problem.

The polyhedra $P$ and $tP$ have the same recession cone, so with an integer point we return any saved improving direction of $P$. Here $t$ enters only through $tv$, $tb$, and the remainder tests of \cref{lem:lattice}, which stay strongly polynomial.
\end{proof}

\section{Adjoining a column and rank-one changes}\label{sec:affine}

We extend \cref{cor:deletions,thm:near} in two ways. First, an integer variable
with arbitrary coefficients can be adjoined (\cref{thm:column});
\cref{cor:poly-columns} uses this to allow one deleted column with arbitrary entries. Second, consider changing a matrix $T$
by adding a multiple of the same row $v^\top$ to each of its rows. If $u$ lists the multipliers,
we can express the modified left-hand sides as
\[
             (T+uv^\top)x=Tx+ut,\qquad t=v^\top x.
\]
Even arbitrarily large multipliers are confined to one column
of this enlarged system, so \cref{thm:column} lets us work with
$T$ augmented by the row $v^\top$. We first use a supplied
factorization, then derive one from restrictions on minors, even when these involve
an unknown integer parameter.

\subsection{One arbitrary integer column}\label{sec:affine:column}

An integer variable can have arbitrary coefficients because the
cofactor determinants controlling its motion omit its column.
For directional determinant bounds, see~\cite[Definition~1 and Theorem~5]{CKPW}. Celaya, Kuhlmann, and Weismantel~\cite[Lemma~20]{CKW} use directional proximity to
enumerate an auxiliary variable for polynomial matrices. Here we
give a strongly polynomial reduction for an arbitrary last column,
with a label constraint and possibly dependent original columns.

\statementspace[4]
\begin{theorem}[Adjoining a column]\label{thm:column}
Let $F\in\Z^{p\times n}$ have rank $s$ and let $D$, given as an index, be a known
positive integer bound on the magnitudes of the rank-order minors of $F$, its $s$ by $s$ minors. Let $b,c,\gamma,r$ be as in
\eqref{eq:ip}. Given an arbitrary $F_t\in\Z^p$, $\gamma_t\in G$, $c_t\in\Q$,
and integral bounds $\ell_t,u_t$ with infinite ends allowed, consider
\begin{equation}\label{eq:addcol}
  \min\{c^\top x+c_t t: Fx+F_t t\le b,\ \ell_t\le t\le u_t,\
       \gamma^\top x+t \gamma_t=r,\ (x,t)\in\Z^{n+1}\}.
\end{equation}
There is an algorithm that solves \eqref{eq:addcol}, with all three
outcomes of \cref{thm:tu}, using at most $2(s+|G|)D+1$ calls to a
solver for \eqref{eq:ip} with matrix $F$ and the original labels on
$x$. Besides these calls it performs a number of operations
polynomial in the dimensions, $D$, and $|G|$, on numbers of
polynomial length in the input and the replies.
In particular, if $D$ is polynomially bounded and $G$ fixed, it
preserves deterministic strong polynomiality.
\end{theorem}

Let $m=|G|$. We use the objective in \eqref{eq:addcol} as the working
objective until we find a label-preserving
integral improving direction, in which case we save that direction
and use the zero objective to search for a feasible point.

\begin{stepclaim}[Locating the last coordinate]\label{clm:colwindow}
One can detect infeasibility of the real relaxation or find an
optimum of that relaxation for the working objective with last
coordinate $t^*$. If \eqref{eq:addcol} is feasible, it has an
optimum for the working objective with $|t-t^*|\le (s+m)D$.
\end{stepclaim}
\begin{proof}
Choose independent columns $C=F_{\cdot,J}$ spanning
$\operatorname{col} F$
and a nonsingular row basis $B$ of $C$. If $c^\top$ does not
vanish on $\ker F$, record a direction of negative cost in this
kernel with $t$-component zero. Take a rational kernel basis vector of nonzero cost, negated if its
cost is positive. Clear its denominators and multiply by $m$.
In this case set both $c$ and $c_t$ to zero for the remaining search. Henceforth the working
objective on $x$ factors through $Fx$.

In the real relaxation we can therefore represent $Fx$ by
$Cz$, putting $x_J=z$ and setting the remaining coordinates to
zero. With $y=Bz$ and $d=|\det B|$, the main inequalities
become
\[
           d C B^{-1}y+d F_t t\le d b .
\]
The first block has integral entries of magnitude at most $D$
by row replacement, so \cref{lem:onecolumnLP} handles this
system with the arbitrary last column, the interval on $t$, and
the working objective $c_J^\top B^{-1}y+c_t t$. Reject the problem
if the relaxation is infeasible. In case of unboundedness
decode a rational improving direction in the original variables,
clear its denominators, multiply by $m$, and switch to zero
objective. In all cases with a nonempty relaxation, obtain an LP optimum
$(z^*,t^*)$ for the working objective, representing the original
variables by $x_J=z^*$ and $x_{\bar J}=0$.
To prove the proximity bound, apply the column-space bound
\eqref{eq:directional} of \cref{lem:rowproximity}(ii) with the matrix
\[
                    R=\begin{pmatrix} F&F_t\\0&1\end{pmatrix}.
\]
Its rank is $s+1$, so the factor in \eqref{eq:directional} is $s+m$. Its column space is unchanged if we
replace $F$ by $C$. For each circuit line choose an integral lift
supported on $J$ and the last coordinate, using the cofactors of
$s$ independent vanishing rows of this full-column-rank
representation. The last cofactor omits $F_t$, so it is zero or
an $s$-row minor of $C$ up to sign. Consequently, whenever the
integer problem is feasible, there is an optimum for the working objective within the asserted distance.
\end{proof}

\begin{proof}[Proof of \cref{thm:column}]
Apply \cref{clm:colwindow} and stop if the relaxation is
infeasible. Enumerate all integers in
$[t^*-(s+m)D,t^*+(s+m)D]\cap[\ell_t,u_t]$,
rounding the endpoints by integer division. At a candidate $t$,
call the original solver with right-hand side $b-F_tt$, target
$r-t\gamma_t$, and the current cost vector on $x$. Add back the term
$c_t t$ and keep a cheapest feasible pair. The real lower bound
excludes unboundedness for each fixed $t$. If none is feasible,
the proximity conclusion proves infeasibility. A saved direction
is returned only together with a feasible pair. All linear solves,
products of denominators, evaluations of labels, and right-hand
side shifts have polynomial bit length. The stated call bound
follows from the width of the window.
\end{proof}

\subsection{Deleted columns under a weaker minor bound}\label{sec:affine:delcol}

Suppose deleting rows and columns of bounded rank, as in \cref{thm:near}, leaves a TU matrix, and all but one deleted column have polynomially bounded entries. Then it suffices to bound the minors of the TU part after adjoining any single deleted row, instead of all minors of $A$.

\begin{proposition}[Unknown deleted columns]\label{cor:poly-columns}
Fix a finite abelian group $G$, positive integers $h,k,\omega$, and an
integer polynomial bound $\Phi$ in the dimensions, with $\Phi\ge \omega$. Let
$A\in\Z^{p\times n}$, $c\in\Q^n$, $\gamma\in G^n$, and $r\in G$, and
impose integral intervals on $x$ and on $Ax$, infinite ends allowed.
Suppose there exist sets
of columns $J$ and rows $R$, with complements $\bar J$ and $\bar R$, such that
\begin{enumerate}
\item $\operatorname{rank} A_{\cdot,J}\le h$, and all but at most
      one of these columns have entries of absolute value at most $\Phi$,
\item $\operatorname{rank} A_{R,\bar J}\le k$ and
      $T=A_{\bar R,\bar J}$ is TU,
\item adjoining any single row of $A_{R,\bar J}$ to $T$ gives
      a matrix all of whose square minors have magnitude at most $\omega$.
\end{enumerate}
Then minimizing $c^\top x$ over integral $x$ in these intervals with
$\gamma^\top x=r$ admits a deterministic strongly polynomial algorithm
with all the outputs of \cref{thm:tu}. The sets $J,R$ need not be
given.
\end{proposition}
\begin{proof}[Proof of \cref{cor:poly-columns}]
We first bound the entries and minors of $A_{\cdot,\bar J}$, then
reduce to columns of bounded entries, and then treat that case.

\paragraph{Entry and minor bounds.}
Every entry of $A_{\cdot,\bar J}$ is a $1$ by $1$ minor of $T$ with at
most one row of $A_{R,\bar J}$ adjoined, so it has magnitude at most
$\omega\le \Phi$. Every square minor of $A_{\cdot,\bar J}$ has magnitude at
most $K=k!\omega^k$. In a nonzero minor at most $k$ rows come from $R$.
The rows of the minor taken from $T$ are independent, since the
minor is nonzero, so some square submatrix of them is nonsingular,
hence of determinant $\pm1$ since $T$ is TU.
Pivot on such a full set of columns for the other rows. Each remaining entry after elimination is a bordered pivot
determinant divided by that unit determinant, hence has magnitude
at most $\omega$. Expand the remaining determinant, allowing the pivot
or the remainder to be empty. If the column of $J$ with large entries
is omitted, any nonzero minor of $A$ uses at most $h$ columns of $J$,
and expanding on these columns bounds all minors by $D'=K(1+p\Phi)^h$ for
$p$ rows.

\paragraph{Reduction to bounded entries.}
Suppose some entry exceeds $\Phi$ in magnitude. By the entry bound it lies
in the one column of $J$ with large entries, which it thus identifies; without it all minors are bounded by $D'$. Write the finite bounds on $Ax$ as inequalities on rows $\pm A_i$ and
the finite bounds on the other variables as signed unit rows. Negating or repeating
rows of $A$ adds no new nonzero minor magnitudes, and expansion along
the unit rows keeps this bound for all orders. Apply
\cref{thm:column} with the variable of the large column as $t$, its bounds as $\ell_t,u_t$, and these
rows included. In each call, with $t$ fixed, pass the variable bounds
as bounds on single coordinates, not as rows: as rows they could raise
the rank of the remaining columns of $J$ above $h$. Each call is then an
instance of the bounded case below, with shifted intervals and target
and the same bound $\Phi$.

\paragraph{Columns of bounded entries.}
Now all entries have magnitude at most $\Phi$, so all minors are bounded
by $D'$. Apply \cref{cor:finite} to $(x,Ax)$ with $D'$ as $D$; the
intervals on $x$ and on $Ax$ then have polynomial width. This stops if the relaxation is
infeasible and supplies the working objective and any improving
direction.

\begin{stepclaim}[Deleted columns]\label{clm:neartable}
Suppose $\operatorname{rank} A_{\cdot,J}\le h$, the entries of
$A_{\cdot,J}$ have magnitude at most $\Phi$, and the coordinate
intervals have polynomial width. Over the intervals
for $x_J$ alone we can list all attainable values
$(A_{\cdot,J}x_J,\gamma_J^\top x_J)$ and a cheapest assignment
for each in strongly polynomial time.
\end{stepclaim}
\begin{proof}
Translate the intervals by their lower ends. Process the
variables in turn, trying each allowed value and keeping a
cheapest witness for each label and partial sum on a row basis
of $A_{\cdot,J}$. There are at most $h$ sums of polynomial range
by the entry and width bounds. Undo the translation and recover
the full contribution by linearity.
\end{proof}

Call a pair $(J,R)$ \emph{correct} if it satisfies hypotheses 1--3.
The algorithm runs the following steps.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Run over the polynomially many pairs $(J,R)$ enumerated in the
      proof of \cref{clm:findnear} in \cref{app:recognition}, and keep a pair only if $A_{\bar R,\bar J}$ is TU.
\item For a kept pair, list the values of \cref{clm:neartable}. For each,
      shift the intervals on $Ax$ by $-A_{\cdot,J}x_J$ and the target by
      $-\gamma_J^\top x_J$, and restrict to the columns $\bar J$.
\item Let $M=\binom{I_{\bar J}}{A_{\cdot,\bar J}}$, let $T_0$ be $M$
            with the rows of $A_{R,\bar J}$ set to zero, and let $E'$ be a row basis of $M-T_0$ chosen among its rows. Its
      rows are rows of $A_{R,\bar J}$, which has rank at most $k$ by the
      construction in the proof of \cref{clm:findnear}, so $E'$ has at most $k$ rows.
\item Enumerate the values of $E'x_{\bar J}$ as in the proof of
      \cref{thm:near}. Each determines $(M-T_0)x_{\bar J}$; skip a value for which this vector is not integral. The intervals on $x_{\bar J}$ and those of
      step~(b) on $A_{\cdot,\bar J}x_{\bar J}$ together bound
            $Mx_{\bar J}$; subtracting $(M-T_0)x_{\bar J}$ from these bounds
      gives intervals of polynomial width on $y=T_0x_{\bar J}$. Let $S$ index the identity rows of
      $T_0$, so that $y_S=x_{\bar J}$. Take $y_{\bar S}=(T_0)_{\bar S}y_S$ as the initial TU
      system, with cost and labels on $y_S$, and run one trial of
      \cref{lem:trial} with the added equations $E'y_S=\tau$ for the enumerated
            value $\tau$, with $D=K$, and with the index $2(n+p)|G|D'$ bounding the interval widths.
\end{enumerate}

\begin{stepclaim}[Correct pairs]\label{clm:correctpair}
Step~\textup{(a)} keeps a correct pair. On a correct pair, $|e'v|\le\omega$ for every row $e'$ of $E'$ and every
circuit direction $v$ of $T_0$. Hence, on a correct pair, for each value listed in
step~\textup{(b)}, if the shifted problem is feasible, the cheapest
point returned by its trials is optimal for it; otherwise every trial
fails. On any other kept pair each trial returns a
feasible point or nothing.
\end{stepclaim}

\begin{proof}
Adding to the promised sets the columns and rows they span keeps the
rank bounds and gives a pair enumerated in step~(a). The added columns
lie in the promised $\bar J$, so their entries have magnitude at most
$\omega\le \Phi$ by the entry bound. Removing columns from $\bar J$ and
moving rows of the TU part into $R$ keep hypotheses 2 and 3. So this
pair is correct, and step~(a) keeps it.

The matrix $T_0$ is TU, being $T$ with unit and zero rows
added, and has full column rank, since it contains $I_{\bar J}$. Choose $|\bar J|-1$ independent rows $N$ of
$T_0$ vanishing on $v$. As in the paragraph before
\cref{cor:readings}, $v$ is up to sign the vector of signed cofactors
of $N$, so expanding along $e'$ gives $e'v=\pm\det\binom{N}{e'}$.
Expanding this determinant along the unit rows of $N$ leaves a square
minor of $T$ with the row $e'$ of $A_{R,\bar J}$ adjoined, so
$|e'v|\le\omega$ by hypothesis~3. Since a trial retains only independent rows, the proof of
\cref{cor:activity} gives the bounds $\mu_{H_i}\le i!\,\omega^i\le D$ that \cref{lem:trial} requires. On a row of $R$,
where $T_0$ is zero, the shifted interval of step~(d) checks the
enumerated value. \Cref{lem:trial} gives the rest.
\end{proof}

Finally, check each answer against the original intervals and label,
add the working objective of the stored assignment of $x_J$, and return the cheapest verified answer
together with the $x$-part of any saved improving direction, or report infeasibility
if all fail.
\end{proof}

\subsection{A supplied rank-one change}\label{sec:affine:rankone}

When $u$ is integral and $\binom{T}{v^\top}$ is TU, the expression $T+uv^\top$
gives a one-row affine TU decomposition in the sense of
Bader, Hildebrand, Weismantel, and Zenklusen
\cite[Definition~1]{BHWZ}.

Two applications below require bounds on the minors created by
adjoining $v^\top$. The following form of the determinant
argument of Celaya, Kuhlmann, and Weismantel \cite[Lemmas~12 and~19]{CKW}
treats both.

\statementspace
\begin{lemma}[Minors after adjoining a row]\label{lem:twoRows}
Let $T,u,v$ be integral, with $u\ne0$, and fix
$\varsigma\in\{-1,0,1\}$. Every square minor of $T+\lambda uv^\top$
is affine in $\lambda$ by multilinearity. Suppose that, writing
each such minor as $\sigma+\lambda\xi$, we have $|\sigma|\le \omega$ and
$|\varsigma\sigma-\xi|\le \omega'$ for some $\omega,\omega'\ge1$. Then every minor of
$\binom{T}{v^\top}$ has magnitude at most $2\omega\omega'$.
\end{lemma}
\begin{proof}
Assume $T$ has at least one column. Append the identity to $T$
as rows and extend $u$ by zeros.
The hypotheses persist by unit expansion, and it suffices to
check full-size minors. For $n$ columns in $T$, put
\[
        T^+=[T\ u],\qquad f=(0,1),\qquad g=(v^\top,\varsigma).
\]
A determinant on $n$ rows of $T^+$ with $f$ appended equals
$\sigma$. Appending $g$ instead gives $\varsigma\sigma-\xi$ by expansion
along the last row, since $\xi$ sums the terms with one
column replaced by its rank-one increment.

For $n-1$ rows $I$ of $T^+$ write $[a,b]=\det(T^+_I,a,b)$ with
$a,b$ appended as rows. Up to sign $[f,g]$ is the minor with
$v^\top$ appended to $T_I$. If nonzero, complete $T^+_I$ to a
basis with rows $p,p'$ of $T^+$. This is possible since $T^+$ has full
column rank: in a dependence $Tw+cu=0$ the appended identity rows give
$w=0$, and then $c=0$ since $u\ne0$. Expanding $f,g$ modulo the span of $T^+_I$ gives
\[
                    [f,g][p,p']=[f,p][g,p']-[f,p'][g,p].
\]
The right side has magnitude at most $2\omega\omega'$ and $[p,p']$ is a
nonzero integer.
\end{proof}

\statementspace[5]
\begin{proposition}[Optimization after a rank-one change]\label{prop:rankone}
Let $T$ satisfy the hypotheses of \cref{thm:near}, and let $u,v$
be integral vectors such that every square minor of
$\binom{T}{v^\top}$ is bounded in magnitude by a fixed number.
Given $T,u,v$, the problem of \cref{thm:near} for the matrix
$T+uv^\top$, with the same cost, intervals, and label, has a
deterministic strongly polynomial algorithm.

In particular, let $T'$ be an integral matrix with all square
minors bounded in magnitude by a fixed number and
$\operatorname{rank}(T-T')\le1$. The same holds for
$T+a(T-T')$, given $T,T'$ and any integer $a$.
\end{proposition}

\begin{proof}
Introduce $t=v^\top x$ with zero label and cost, replacing
$(T+uv^\top)x$ by $Tx+ut$. Off the $t$ column the matrix has
the claimed all-orders bound and satisfies \cref{thm:near} with bounds
$h+1,k+1$, the new row added to the deleted rows. The new row raises
both ranks by at most one. Use
\cref{thm:column}, treating the equation as two inequalities and
the finite variable bounds as signed unit rows. In each call, pass the
variable bounds as bounds on single coordinates rather than rows, as in the proof of \cref{cor:poly-columns}. The variable $t$ is
determined by $x$ on both solutions and recession directions.

For the second assertion the case $T=T'$ is immediate. Otherwise
we must recover $v^\top$ and bound the minors using this extra row. Write
$T-T'=u_0v^\top$ integrally, by taking for $v^\top$ a primitive
direction of a nonzero row of the difference. Primitivity makes the coefficients in
$u_0$ integral, and computing them requires only bounded integers.
Apply \cref{lem:twoRows} with $\varsigma=1$, since $\sigma-\xi$ is
the corresponding minor of $T'=T-u_0v^\top$. The first assertion
now applies with $u=au_0$.
\end{proof}

\subsection{All minors in \texorpdfstring{$\mathcal S(a)$}{S(a)}}\label{sec:affine:alphabet}

We first determine the minors of $T+a(T-T')$ when $T,T'$ are TU
and $T-T'$ has rank at most one. Every square minor is affine
in $a$, since terms using two columns of $T-T'$ vanish. Its
values at $0$ and $-1$ are the corresponding minors $\sigma,\sigma'$ of
$T,T'$. Thus its value at $a$ is $(a+1)\sigma-a\sigma'$, which belongs to
\[
          \mathcal S(a)=\pm\{0,1,a,a+1,2a+1\}.
\]

Celaya, Kuhlmann, and Weismantel
\cite[Theorem~2 and Corollaries~1--2]{CKW} give polynomial-time
algorithms for full-column-rank evaluations of polynomial matrices
with these subdeterminants and for numerical matrices with the
corresponding promise outside four exceptional parameter values.
We recover $T$ and $T'$ directly from the numerical
matrix and optimize with label constraints in strongly polynomial
time.

\begin{theorem}[A restriction on all minors]\label{thm:alphabet}
Fix a finite abelian group $G$. Suppose that all square minors of an integral matrix
$A$ with $n$ columns belong to $\mathcal S(a)$ for some integer
$a\notin\{-3,-2,1,2\}$. Then minimizing $c^\top x$ for $c\in\Q^n$ over integral $x$ with integral interval bounds on
$x$ and on $Ax$, infinite ends allowed, and a prescribed label in $G$ has a deterministic strongly polynomial algorithm with all
the outputs of \cref{thm:tu}. Neither $a$ nor a representation
over a polynomial ring is needed, and $A$ may have arbitrary rank.

If a polynomial matrix $M(\lambda)$ is given with all square minors
in $\pm\{0,1,\lambda,\lambda+1,2\lambda+1\}$, the same conclusion holds for
$A=M(a)$ at every integer $a$.
\end{theorem}

\Cref{app:alphabet} proves \cref{thm:alphabet}. For the numerical case it first tests total unimodularity. Otherwise it assumes $a\ge3$ by the symmetry $\mathcal S(-1-a)=\mathcal S(a)$ and tries a constant number of candidates for $a$. It applies \cref{prop:rankone} to a candidate $a$ for which $A=(a+1)T-aT'$ with TU matrices $T,T'$ and $\operatorname{rank}(T-T')\le1$.

\subsection{Rank-order minors in \texorpdfstring{$\mathcal S(a)$}{S(a)}}\label{sec:affine:rankalphabet}

For inequalities we can often dispense with the promise on
smaller minors. We return to \eqref{eq:ip}, where any coordinate
bounds must already be included as rows of $A$. Suppose $A$ has full column rank and rank-order minors in $\mathcal S(a)$ for some integer $a\notin\{-3,-2,1,2\}$, and fix a row basis $B$.
If $|\det B|=1$, adjoining unit rows turns each nonzero square minor of $AB^{-1}$ into a maximal minor of $A$ up to sign, so \cref{thm:alphabet} applies after the change
of variables $z=Bx$.

If $|\det B|>1$, we must enforce membership in $B\Z^n$.
The group of \cref{lem:lattice} grows with $|\det B|$, which here can be arbitrarily large. The next theorem shows when a single auxiliary variable
suffices for both the rank-one change and the lattice condition.

\statementspace[5]
\begin{theorem}[A restriction on rank-order minors]\label{thm:rankalphabet}
Fix a finite abelian group $G$, and let $A,b,c,\gamma,r$ be as in \eqref{eq:ip}. Suppose the rank-order minors of $A$ have gcd one and
belong to $\mathcal S(a)$ for some integer
$a\notin\{-3,-2,1,2\}$. Then \eqref{eq:ip} admits a deterministic
strongly polynomial algorithm with all the outputs of
\cref{thm:tu}. This includes arbitrary integral interval bounds on
$Ax$, infinite ends allowed; rows with vacuous bounds still count in the
promise. The parameter $a$ need not be given.
\end{theorem}

For $a\ge3$ the four positive magnitudes in $\mathcal S(a)$ are
pairwise coprime, so the gcd hypothesis rules out a
single common nonzero magnitude greater than one. It allows,
for example, rows $(a,0),(a+1,0),(0,1)$ transformed on the right
by any unimodular matrix. These have no unimodular row basis
and can have arbitrarily large entries even at fixed $a$.

\paragraph{The gcd hypothesis.}
Without this assumption the inequality problem includes subset
sum. Given positive integer weights $w$ and $0\le b\le\sum_i w_i$,
choose $d>\max\{2,\sum_i w_i\}$ and impose $0\le x\le1$ and
$w^\top x+dt=b$ by inequalities in integer variables $x,t$.
All nonzero maximal minors have magnitude $d$, allowed at $a=d$,
and the equation forces $t=0$.

\Cref{app:alphabet} proves \cref{thm:rankalphabet}. On a suitable row basis $B$ of determinant magnitude $d>1$, all fractional entries of $AB^{-1}$ come from one rank-one matrix. A single auxiliary variable then encodes both the rank-one change and membership in $B\Z^n$, and \cref{thm:column} applies to its column. For dependent columns, \cref{app:alphabet} constructs a full-column-rank factorization directly and uses only the lifting of \cref{lem:rank}.

For equations with coordinate bounds we can instead impose the
determinant promise on the equation matrix alone.

\begin{corollary}[Equations with variable bounds]\label{cor:alphabetbox}
Fix a finite abelian group $G$, and let the rank-order minors of an integral matrix $A$ belong to $\mathcal S(a)$ for
some integer $a\notin\{-3,-2,1,2\}$. For $Ax=b$ with integral $b$ and integral interval
bounds on the variables, infinite ends allowed, together with the objective, integrality, and label
constraint of \eqref{eq:ip}, the conclusion of
\cref{thm:rankalphabet} holds without the gcd assumption.
\end{corollary}
\Cref{app:alphabet} proves \cref{cor:alphabetbox}. When $Ax=b$ normalizes to a TU system it rejects a nonintegral right-hand side or applies \cref{thm:tu} directly; otherwise it parametrizes the integral solutions by a matrix whose maximal minors have gcd one.

\subsection{Recognition from numerical data}

Glanzer, Stallknecht, and Weismantel \cite[Theorems~1--3]{GSW}
studied recognition, decomposition, and optimization for sets
of at most three absolute maximal-minor values, counting zero; their recognition excludes two nonzero values in ratio two.
Here the set can include five absolute values. While the
maximal-minor structure of Celaya, Kuhlmann, and Weismantel \cite[Theorem~4]{CKW} concerns matrices
over a polynomial ring, we can check the numerical promise directly.

\statementspace
\begin{proposition}[Testing the rank-order promises]\label{prop:recognize}
There are deterministic strongly polynomial tests for both
rank-order minor promises in \cref{thm:rankalphabet,cor:alphabetbox},
with the integer parameter unspecified.
\end{proposition}

\Cref{app:alphabet} gives the tests and proves that they are exact.

\appendix
\addtocontents{toc}{\protect\addvspace{.45em}}
\section{Constructing the tree over the binary field}\label{app:tree}

We prove \cref{thm:tree} in two stages. Here we construct the
tree over $\F_2$, where the common columns at any separation are
uniquely determined. We maintain a TU matrix
representing each piece modulo two, without requiring its signs
to agree with the preceding piece. In \cref{app:stars} we will
recover the original signed kernel in a single step.

We continue separating a piece even when it already has a graph representation.
This will force each three-edge cut we need in a cographic
piece to be a star, up to parallel elements
(\cref{app:stars}).

\subsection{Finding the partitions}

Let $E$ index the columns of the current matrix. Write
$\langle X\rangle$ for the span of the columns in $X\subseteq E$
and $r(X)$ for its dimension. For a partition $(X,Y)$ into
nonempty parts, put
\[
       U=\langle X\rangle\cap\langle Y\rangle,\qquad
       \operatorname{conn}(X)=\dim U=r(X)+r(Y)-r(E).
\]
In consecutive stages $k=0,1,2$, separate the piece along $(X,Y)$
whenever $\operatorname{conn}(X)=k$,
requiring $r(X),r(Y)\ge k+1$ when $k>0$. Call such a partition a \emph{separation} of connectivity $k$. A piece
is \emph{connected} if it admits no separation of connectivity $0$.
Below we verify that later separations preserve the
properties achieved at earlier stages.

A \emph{triangle} is a minimally dependent set of three columns. Mark
the disjoint triangles serving as marker sets on earlier tree
edges. They arise only in the last stage and must each stay on
one side of the partition.

\begin{lemma}[Finding a separation]\label{lem:cutsearch}
At each stage we can find a partition for the next separation in
polynomial time, keeping the marked triangles intact, or decide
that no such partition exists.
\end{lemma}
\begin{proof}
For $k>0$ enumerate $k+1$ independent columns to be included
on each side. For $k=0$ prescribe one column per side.
The function $\operatorname{conn}$ is submodular by submodularity of rank,
so we can minimize it over the remaining choices by
Schrijver's submodular minimization algorithm \cite{SchrijverSFM}. We can evaluate $\operatorname{conn}$ by elimination.
Since the earlier stages are complete, the minimum is at
least $k$. An eligible partition supplies a choice attaining $k$.

For $k=2$, move the lone element of any marked triangle divided by the separation
to join the other two. The receiving rank stays the same since
two elements span the third. A decrease of the other rank
would give connectivity one with both ranks at least two,
contradicting the completed stage $k=1$. Thus we can repeat until every
marked triangle lies on one side.
\end{proof}

\subsection{Constructing TU representations of both pieces}\label{sec:factor}

At a separation append all $2^k-1$ nonzero vectors of $U$ to each
side, giving the empty, singleton, and triangle marker sets.
A binary dependence on the parent gives the same sum in $U$ on
both sides. We can cancel it by assigning the same values to
the two copies of the marker set. Conversely any such pair of
dependences gives a dependence on the parent. Reattach earlier
edges to the piece containing the marker set, choosing either
piece for an empty one. Every assignment to a new marker set
extends on each side since the old columns span $U$, and
surjectivity on earlier marker sets persists by lifting parent
dependences.

\begin{lemma}[Representing a separation]\label{lem:signedcut}
Suppose the parent has a TU representation and the separation is taken
after all stages with smaller $k$ are complete. Then each new binary
piece has a TU representation, constructible in polynomial time.
\end{lemma}
\begin{proof}
We prove this for the $X$ piece. At each normalization
discard redundant rows first. We may delete columns and
contract independent columns, taking the quotient by their
span. Indeed, normalize a basis beginning with the columns
to contract and delete them and their rows. This works simultaneously on
a TU matrix and its reduction modulo two, since normalization
preserves total unimodularity by completion with identity columns.

For $k=0$ deletion suffices. Otherwise choose $B\subset Y$ whose
images form a basis modulo $\langle X\rangle$. Write
\[
                 y=\sum_{b\in B} a_{by} b + d_y
           \qquad (y\in Y,\ d_y\in U)
\]
over $\F_2$. For $k=1$ contract $B$ and retain one nonzero
remainder from $Y$, which exists since the remainders span $U$.

For $k=2$ we will reduce $Y$ to three columns whose pairwise sums
are the three nonzero vectors of $U$. Consider the bipartite
support graph of $(a_{by})$ for $y\in Y\setminus B$. Some
component containing a row has columns of two distinct nonzero
remainders. Indeed $B$ is nonempty since $r(Y)\ge3$. If such a
component had only zero remainders, its columns together with
its basis elements would separate off at connectivity zero. If its
only nonzero remainder were $u$, these elements would span the
basis elements together with $u$, meeting the opposite span
exactly in $\langle u\rangle$. Both ranks would be at least
two, contradicting the completed stage $k=1$.

Take a shortest path among all paths joining two columns of
distinct nonzero remainders, say $u\ne v$. Its internal columns have
zero remainder, since otherwise a shorter such path exists.
Contract the basis elements off the path. As the path is
chordless, its internal columns now sum consecutive pairs of
path basis elements. Contracting these independent columns
identifies all path basis elements, leaving a single
direction $b$ independent of $\langle X\rangle$. The endpoint columns become $b+u,b+v$.
Keep them and one column for $b$, deleting the rest of $Y$.

Normalize the resulting TU representation on a basis of $X$
followed by $b$. In the last row, the $X$ entries vanish and
we can sign the three retained columns to have entry one.
Replace these three columns by their cyclic differences and
remove the last row. Modulo two this gives precisely the required
marker set. Every maximal minor using one or two differences
lifts up to sign to a maximal minor before replacement. Adjoin
a common endpoint of the differences and undo the subtractions.
A minor with no difference is a minor of the normalized matrix, and one with three differences is zero, since they sum to zero. The identity columns from $X$ show that all
smaller minors have magnitude at most one as well.
\end{proof}

\subsection{The binary decomposition}

\begin{lemma}[Binary decomposition]\label{lem:binarytree}
Given $T$ as in \cref{thm:tree}, the three stages construct a tree
with $O(N)$ nodes and element occurrences in polynomial time.
Each piece has a TU representation and admits no further separation
of the indicated kinds. Its binary kernel projects onto all
assignments to any one marker set. The binary solutions agreeing
on both copies of every marker set project exactly to the binary
kernel of $T$.
\end{lemma}
\begin{proof}
Use \cref{lem:cutsearch,lem:signedcut} at each separation. The
extension and projection arguments in \cref{sec:factor} give
the assertions about the kernels by induction. We must verify
that a later separation cannot undo a completed stage.

For $D\subseteq X$, the connectivity of $D$ in the $X$ piece
agrees with its old connectivity, since
\[
 \langle D\rangle\cap(\langle X\setminus D\rangle+\langle Y\rangle)
   =\langle D\rangle\cap(\langle X\setminus D\rangle+U).
\]
The rank opposite $D$ in the parent is at least as large as
in the piece. Hence a separation cannot disconnect a connected
piece: a cut of connectivity zero splits no circuit, so it keeps the new
marker set intact and lifts to the parent. Likewise, suppose a
piece has a cut of connectivity one with both ranks at least two.
If the cut divides the new marked triangle, move its lone element
to join the other two, as at the end of the proof of
\cref{lem:cutsearch}. The receiving rank stays the same, and the
other rank cannot drop, since the piece is connected. The cut then
has the triangle on one side, so it lifts to a cut of connectivity
one with both ranks at least two in the parent, contradicting the
completed stage $k=1$.

There are at most $N$ components. Within each positive stage
$k$, the weight $r(E)-k$ is additive across separations and positive
on both new pieces. The total rank of the pieces is at most $N$ after stage $0$ and grows
by $k$ per separation, so it is $O(N)$ at the start of each stage.
Thus each stage takes $O(N)$ separations and
adds $O(N)$ column occurrences. Each search requires at most
$O(N^6)$ submodular minimizations, and all other
operations are polynomial in the dimensions of the input.
\end{proof}

\section{Signed decomposition (proof of Theorem~\ref*{thm:tree})}\label{app:stars}

We turn the tree of \cref{lem:binarytree} into the signed
decomposition required in \cref{sec:assembly}. We first realize
the individual pieces, keeping the binary kernel unchanged.
This allows us to choose the signs of the original columns
in a single step at the end.

\subsection{Realizing each piece}\label{sec:paths}

Consider a final piece of the binary tree. A one-element piece already has the required small rank. Every larger piece is
connected and has neither loops nor coloops. Simplify it by
retaining one column per parallel class, that is, per class
of equal binary columns. A partition of this
\emph{simplification} expands to the full piece with both
ranks and the connectivity unchanged. In particular the
simplification is connected.

If there are fewer than four representatives, the simple
matroid is graphic. Otherwise it is $3$-connected: the representatives are distinct
nonzero columns, so a side with at least two of them has rank at
least two, and by the stages $k=0,1$ of separation no partition
with both ranks at least two has connectivity at most one.
Also, no partition with both ranks at least three has
connectivity two. Otherwise the move in the proof of \cref{lem:cutsearch}, which keeps both ranks and the connectivity, would give such a partition keeping every marked triangle intact, and the last stage would have separated along it.

\paragraph{Applying Seymour's theorem.}
Our matrices are TU, hence represent regular matroids by a theorem of Tutte
(see \cite[p.~306]{Seymour}). By Seymour's results \cite[(14.2), (7.4), (9.2), and (2.10), as combined in the proof of (14.3)]{Seymour},
a $3$-connected regular matroid is graphic, cographic, $R_{10}$,
or has a partition of connectivity two with at least four
elements per side. Four distinct nonzero binary columns have
rank at least three, so the last case is excluded.
The matroid $R_{10}$ has rank five and no triangle, since
its columns can be taken as all weight-three vectors of
$\F_2^5$ \cite[p.~328]{Seymour}. Restoring parallel
copies cannot create a triangle there, so the TU representation
from \cref{app:tree} suffices for this case.

\subsubsection{Finding the local graphs}

\begin{lemma}[Graph realization]\label{lem:paths}
Given an edge set and a list of subsets, one can construct
in polynomial time a tree on this edge set in which every
listed subset is a path, or certify nonexistence.
\end{lemma}
\begin{proof}
Apply the graph-realization algorithm of Bixby and Wagner
\cite[Section~6, algorithm GRAPH]{BW} to the matrix whose columns are
the incidence vectors of the specified paths. See also Tutte
\cite[Section~11]{Tutte}. Empty paths may be discarded and
unused edges attached as leaves. Apply GRAPH separately in each
component of the bipartite support graph. A realizing tree for all subsets gives one for each component, by contracting the edges outside that component. By traversing the
component, order the subsets so each after the first meets the
preceding union, as GRAPH requires. GRAPH also requires a singleton
first, so we start the list with a one-edge subset of the first subset; this adds no condition, since a single edge is a path in every tree. Join the resulting trees at
one common vertex.
\end{proof}

Normalize a column basis of the simplification to get
$[I\ D]$. In a graphic representation the basis is a spanning
tree of a connected realizing graph, and the support of each
column of $D$ gives the path between the ends of a chord.
Conversely use \cref{lem:paths} and insert one chord per
column to obtain such a graph. For the cographic test apply
the same procedure to a binary dual $[D^\top\ I]$.
Thus the original binary dependences are tensions in the graph,
since they form the orthogonal complement of the circulations.
Test for a graphic representation first, restoring parallel
copies by parallel edges on success. If both tests
fail, use the bounded-rank case above.

\subsubsection{Realizing all marker triples as stars}

Suppose the graphic test failed and the cographic test produced
a graph $K$ for the simplification. Each marked triangle uses
three different parallel classes, so it gives a minimal three-edge
cut of $K$, called a \emph{bond}.

\begin{stepclaim}[Marked bonds]\label{claim:markedbond}
Every marked bond in $K$ consists of the three edges incident
with a single vertex.
\end{stepclaim}
\begin{proof}
Since the graphic test failed, the simplification has at least four
elements and is $3$-connected. Its matroid is dual to the graphic
matroid of $K$, which is therefore also $3$-connected.
Hence $K$ is simple with minimum degree at least three, as a loop, a
parallel pair, or a vertex of degree at most two would give a circuit
or cocircuit with at most two elements.

Suppose both shores contain at least two vertices.
Let $A$ be either shore, with $t$ distinct cut endpoints and
internal edge set $E_A$. Since $K$ is simple, $|A|=2$ would give $|E_A|\le1$, so
$2|E_A|\ge3|A|-3$ forces $|A|\ge3$ and hence $|E_A|\ge|A|\ge3$.
Both shores are connected by minimality of the cut. Hence
$E_A$ has graphic rank $|A|-1$ and its complement has graphic
rank $|V(K)\setminus A|+t-1$. Thus $\operatorname{conn}(E_A)=t-1$, and since
both sides have at least three edges, $t=3$ by $3$-connectivity.
The cographic rank of $E_A$ is therefore $|E_A|-|A|+3\ge3$. The
internal edges of the other shore lie in $E(K)\setminus E_A$ and
satisfy the same bound, so the complement also has cographic rank at
least three.
This contradicts the absence of a separation of connectivity $2$ and both ranks at least three.
\end{proof}

The stars from \cref{claim:markedbond} need not yet be distinct.
We need disjoint triples when we restore the parallel copies.

\begin{stepclaim}[Restoring parallel copies]\label{claim:restorecopies}
We can realize all marker triples in the prescribed graph forms
while preserving the binary projection and surjectivity of
\cref{lem:binarytree}. We add at most one graphic node per
center of a marked star in $K$.
\end{stepclaim}
\begin{proof}
A marker triple is \emph{centered} at a vertex $z$ of $K$ if its
three parallel classes form the star at $z$.
For each vertex $z$ at which a marker triple is centered, introduce a graphic node on three vertices, and fix a bijection
between its three vertex pairs and the three edges of the star at $z$.
Give each vertex pair one edge per triple centered at $z$ and one
fresh edge. Each triple centered at $z$ takes from each pair the edge standing for its copy of the corresponding edge of the star, forming a triangle, and the three
fresh edges form a fresh triple that joins this node to the
cographic piece.
In $K$ subdivide each edge into its still unplaced copies and
one fresh segment at each end that is a center. The three fresh segments at a center $z$ are the second copy of the fresh
triple of $z$. Different triples use disjoint copies. A path that lost a copy has a fresh segment at the center of the triple that took it, so every path is nonempty.
Each fresh star has distinct neighbors since $K$ is simple.
The star at its center was a bond of $K$, so its opposite shore
was connected, and subdividing edges keeps it connected. Hence a
tension supported on the fresh star is equal on its three arcs
oriented inward, that is, a multiple of the all-ones vector. The star admits all
assignments by choosing the neighboring potentials. Over $\F_2$, in a
triangle node each triple extends by repeating its values on a second
triple, setting all others to zero.

Parallel columns are equal over $\F_2$, so originally the sum of the copies of each edge must be its binary
potential difference. Write $\sigma_p$ for the sum of the old values of the copies
placed on pair $p$ of the node at $z$, and give the fresh edge on
pair $p$ the value $\sigma_p$. Every path in the subdivided $K$ then
carries the old class sum, so every old assignment extends.
Conversely, the vertex equations of the node at $z$ force
$\sigma_p+f_p$, the sum of all values on pair $p$ including the
fresh edge value $f_p$, to take one value $c_z\in\F_2$ for
$p=1,2,3$. Replacing $\phi(z)$ by $\phi(z)+c_z$ at every center $z$,
also when both ends of an edge are centers, restores every
old class sum. Hence the projection is unchanged and all
earlier marker sets retain surjectivity. We add six element
occurrences per center $z$.
\end{proof}

\subsection{Recovering the signs on the original columns}

The remaining step relies on uniqueness of a TU signing up to
row and column signs. We record the form needed here.

\begin{stepclaim}[Signing two representations]\label{claim:sign}
If two TU matrices on the same columns have the same kernel
modulo two, one can sign the columns of the first in polynomial
time so that their real and integer kernels agree.
\end{stepclaim}
\begin{proof}
Call the matrices $\tilde T,T$. Normalize $\tilde T,T$ on the same column
basis after deleting redundant rows. This is possible because
independence is unchanged modulo two for a TU matrix. Their
nonbasis blocks are TU and have identical supports since the
binary kernel determines every nonbasis column in these coordinates.
On each chordless cycle of the common bipartite support graph,
the corresponding determinant has just two terms. These must
cancel in both matrices, so the product of entrywise sign ratios
around the cycle is one. Splitting at chords extends this to all
cycles. Propagating signs on a spanning forest therefore gives
row and column sign changes taking one normalized matrix to the
other, signing basis columns to restore the identity. The row
operations leave the kernel unchanged.
\end{proof}

\begin{proof}[Proof of \cref{thm:tree}]
Apply \cref{lem:binarytree} and the construction of \cref{sec:paths}.
The number of marker triples is linear in $N$, so
\cref{claim:restorecopies} preserves the linear size bound.
Choose a common order on the two copies of each triple. Orient
each marked triangle cyclically in that order, each marked
star inward, and all other edges arbitrarily. Disjointness
makes these choices compatible. Use the local TU systems before
replacing marker sets by traces. The orientations give the dependence
$(1,1,1)$ on each triple.

Match traces and apply \cref{lem:joint} to the projection onto the
original coordinates, obtaining a TU
matrix $\tilde T$ with this projected kernel.

After shifting one copy of each triple by an integral multiple of $(1,1,1)$ to equal the other,
reducing modulo two sends matched integral solutions to matched
binary solutions. Conversely, given a matched binary solution, go
from the root down. At each node, extending unit assignments on the parent's marker set to
binary kernel vectors by surjectivity shows that the remaining columns span
modulo two, so after deleting redundant rows they contain a unimodular basis.
Give the parent's marker set the parent's integer values and the
other nonbasis bits arbitrary integer lifts of their bits. The
basis values are then integral with the right parities. So
$\ker_{\Z} \tilde T$ reduces onto $\ker_{\F_2} T$ by \cref{lem:binarytree}.
Since $\tilde T$ is TU, $\ker_{\Z} \tilde T$ also reduces onto $\ker_{\F_2} \tilde T$,
hence $\ker_{\F_2} \tilde T=\ker_{\F_2} T$.

Apply \cref{claim:sign} to $\tilde T,T$.
Implement the column sign changes at their nodes by reversing
original edges or negating original columns. This leaves every
marker set unchanged. It makes the projected kernel exactly
$\ker T$ over the integers and reals. All graph constructions,
basis changes, and sign computations use polynomially many bit
operations.
\end{proof}

\subsection{Testing total unimodularity}

\begin{corollary}[Testing total unimodularity]\label{cor:tutest}
Total unimodularity of an explicit integral matrix can be
tested in deterministic strongly polynomial time.
\end{corollary}
\begin{proof}
For a matrix $A$ with $p$ rows, accept an empty rectangle
and reject entries outside $\{0,\pm1\}$. Run the construction
on $[I_p\ A]$. Reject if it fails, exceeds the polynomial
bounds for TU inputs, or forms a TU representation or normalized matrix with an
entry outside $\{0,\pm1\}$. Check the local graph
descriptions and marker set conditions. For a bounded-rank node check that the rank is at
most five and test all square minors up to that order. Check by elimination that the
matched real kernel projects onto exactly the input kernel.
Every TU input passes these tests.

Conversely the checked real projection is
$\{(-Ax,x):x\in\R^N\}$, where $N$ is the number of columns of $A$.
Apply \cref{lem:joint} to this projection with the last $N$ coordinates as $J$.
Then $P=-A$, proving that $A$ is TU.
\end{proof}

\section{Obtaining a cycle of well-linked sets}\label{wall:appendix}

Here we prove \cref{wall:sets}, which gives the cycle of well-linked sets used in \cref{sec:walls}.
The main step finds a path of clusters that can be closed by paths
avoiding its interior.

\subsection{Closing a path of well-linked sets}\label{wall:bridge}

Consider disjoint subgraphs $C_1,\ldots,C_p$, called clusters.
Each $C_i$ has disjoint input and output sets $I_i,O_i$ of
size $W$. We require a linkage within $C_i$ from any subset of
$I_i$ onto any equally large subset of $O_i$. For $i<p$ a
linkage of order $W$ joins $O_i$ to $I_{i+1}$. These linkages are pairwise
disjoint and meet the clusters only at their ends. The union is a
\emph{path of well-linked sets} of width $W$. Adding a linkage
of order $W$ from $O_p$ to $I_1$ that meets this path only at its ends gives a
cycle of well-linked sets \cite[Definition~18 and the paragraph after it]{WallHKMM}.
Here length counts clusters. In~\cite{WallHKMM}, length counts joining linkages, so a path on $p$ clusters has length $p-1$ and a cycle on $p$ clusters has length $p$.

The following version of a theorem of Hatzel, Kreutzer, Garlet
Milani, and Muzi \cite[Theorem~24]{WallHKMM}, also \cite[Theorem~1.2]{WallHKMMII}, is proved with polynomial
bounds by Campos et al.\ \cite[Theorem~1.3 and
Section~12]{WallCILNS}. We need only elementary bounds, so we give a self-contained proof along their strategy. The proof cuts the residual
digraph of a linkage along a sequence of cuts to find the portion to
close and selects our paths by comparing their first visits to a few
specified sets.

\statementspace[5]
\begin{lemma}[Closing a path]\label{wall:close}
For $w,\ell\ge2$ there are computable elementary bounds $r,W,p$,
with $r\le W$, for the following assertion. Given a path of
well-linked sets of width $W$ on $p$ clusters and a linkage of
order $r$ from $O_p$ to $I_1$, their union contains a cycle of
well-linked sets of width $w$ on $\ell$ clusters. The given linkage
may meet the path of sets arbitrarily.
\end{lemma}

To close a path of width at least $w$ on $\ell$ clusters,
remove from the given union all vertices of this path of sets
except its last outputs and first inputs. It suffices that
after any further deletion of fewer than $w$ vertices some
last output can still reach some first input. Indeed, Menger
gives $w$ disjoint paths. On each path, stop at the first such input
and start at the last preceding such output. Keep their ends and
any $w$ paths per intervening linkage, restricting the input and
output sets accordingly. The cluster condition is inherited.

\subsubsection{Building clusters from ordered paths}

Suppose $u$ disjoint paths, called \emph{lines}, are met by $v$ disjoint
paths $T_1,\ldots,T_v$, each meeting every line. They are
\emph{ordered} if on each line all visits by $T_i$ precede all
visits by $T_{i+1}$. A line's \emph{hull} runs from its first to
its last meeting with these paths.

\statementspace[5]
\begin{stepclaim}[First visits]\label{wall:visits}
For any integers $s\ge1$ and $\ell\ge2$, suppose the paths are
ordered with
\begin{equation}\label{wall:first}
             u=s(\ell+1),\qquad v=\ell\bigl((s-1)u+1\bigr).
\end{equation}
The hulls and the $T_i$ contain a path of well-linked sets of
width $s$ on $\ell$ clusters. Its first inputs are starts of
$s$ distinct hulls, and its last outputs are ends of $s$ other
distinct hulls.
\end{stepclaim}
\begin{proof}
Divide the $T_i$ into $\ell$ consecutive batches of equal size.
From each batch $i$ in turn obtain a set $L_{i-1}$ of $s$
previously unassigned lines, choosing one line at a time. Each
path of the batch has a first visit to a currently unassigned
line. Since there are at most $u$ choices, at least $s$ paths
visit the same line first. Assign that line and recompute the
first visits for the entire batch. Let $L_\ell$ be the $s$ lines left over.

For cluster $i$ take all paths of batch $i$ and
the portions of the lines in $L_{i-1}\cup L_i$ between their
first and last meetings with that batch. The starts on $L_{i-1}$
are the inputs and the ends on $L_i$ are the outputs. For $1\le a\le s$, after fewer
than $a$ deletions, among $a$ prescribed inputs and $a$ prescribed
outputs one line from each side survives. When the
surviving input line was chosen, the surviving output line was
still unassigned. Thus at least $s$ paths of the batch first
visit the former before visiting the latter. One of these paths survives. Follow the surviving input line to it,
that path between those visits, and the surviving output line to its end. Menger proves the
cluster condition.

The order on each line makes the clusters disjoint. Intervening
segments of $L_i$ join clusters $i,i+1$ and have no internal
contacts with any batch, even when a path visits a line repeatedly.
Using the entire first and last batches gives the stated hull ends.
\end{proof}

\subsubsection{Ordering the intersections of two linkages}

The return paths may visit another path many times. To separate
the visits we will order the vertices along each return path in
such a way that the opposite order holds on the other paths,
apart from a few exceptions at each cutoff.

\statementspace[5]
\begin{stepclaim}[Residual order]\label{wall:resorder}
Let $\mathcal R$ be a linkage of order $r$ and $F$ a reference
subgraph. Suppose every arc of $\mathcal R$ outside $F$ is needed
to link the same terminal sets in $F\cup\mathcal R$. There is
an integer function $d_F$ nondecreasing along $\mathcal R$,
strictly increasing on its arcs outside $F$, such that for every
integer cutoff $b$ there is an exceptional set $X_b$ of at most $r$ vertices with
\begin{equation}\label{wall:residual}
 \text{on each path of } F-X_b,\text{ the vertices with } d_F\le b
 \text{ form a suffix, possibly empty.}
\end{equation}
\end{stepclaim}
\begin{proof}
Split vertices into unit arcs $x^-x^+$ and give
the arcs $x^+y^-$ capacity two in $F$, one elsewhere. Send a unit
along each path of $\mathcal R$, fixing supplies at the starting
$x^-$ and demands at the ending $y^+$. Number the strong components of the residual graph
in reverse topological order and denote the numbers by $\iota$.
The unit vertex arcs keep all arc flows at most one. Hence no reverse arc of a used arc outside $F$ lies on a residual cycle,
since augmenting would remove that arc and, after discarding circulations, give a linkage avoiding it. Thus along a used arc
$xy$ we have
\[
 \iota(x^-)\le\iota(x^+)\le\iota(y^-)\le\iota(y^+),
\]
with strict middle inequality outside $F$. Put $d_F(x)=\iota(x^+)$
and $X_b=\{x:\iota(x^-)\le b<\iota(x^+)\}$. Only used vertices
can belong to $X_b$, at most one per path. Every arc $xy$ of $F$
retains forward capacity, so $\iota(y^-)\le d_F(x)$. Thus if
$d_F(x)\le b$ and $y\notin X_b$, then $d_F(y)\le b$.
\end{proof}

For any integer interval $[a,b]$, avoiding $X_{a-1}$ and $X_b$
makes the vertices in this range consecutive on a path in $F$.
Indeed, these vertices form the difference of two nested suffixes.
We use both cutoffs in the next lemma.

\statementspace[5]
\begin{lemma}[Ordered intersections]\label{wall:contacts}
For $u,v,s\ge1$ there are elementary computable integers $z,K$
with the following property. Under the hypotheses of
\cref{wall:resorder}, let $F$ be a union of disjoint paths. Suppose subpaths of $z$ distinct paths
of $\mathcal R$ all meet the same $Kr$ subpaths of distinct paths
of $F$. Among these two families of subpaths one supplies $u$
lines, and the other supplies both $v$ ordered paths meeting every line
and $s$ more paths missing all the hulls. We may shorten
the $v$ paths.
\end{lemma}
\begin{proof}
Call the subpaths of $\mathcal R$ rows and the subpaths of $F$
columns. Set
\[
 h=v+s,\qquad z=uh,\qquad D=2^z h,\qquad K=(z+3)D+uD^z.
\]
For each row and column mark the minimum $d_F$ at their
contacts. Marks on a row are distinct, since travel between
columns uses an arc outside $F$.

Scan the marks in increasing order, taking ties together.
Complete the current interval $(a,b]$ as soon as $2r+1$
columns qualify, meaning each has marks there on at least $u$
rows. Start afresh after $b$. Include any unfinished interval,
taking exceptional sets empty at infinite boundaries.

If at least $D$ intervals are completed, in each choose a qualifying
column avoiding $X_a$ and $X_b$, possible by disjointness.
In $h$ intervals the set of rows marking that column there
is the same, by pigeonhole. Use $u$ of them as lines.
The columns in these $h$ intervals are distinct because they share a marking row, and each row--column pair has only one mark.
Restrict the first $v$ columns to their intervals. These are
subpaths by \eqref{wall:residual}, meeting every line in order
by monotonicity on rows. Even the minimum contacts of the
last $s$ columns lie beyond the hulls.

Otherwise discard every column qualifying in any interval
or meeting $X_b$ at any right endpoint. Each of at most $D$
intervals costs at most $3r+z$ columns, since at most $2r$
qualify before the last value and at most $z$ marks tie there.
At least $Kr-D(3r+z)\ge uD^z$ columns remain. Take $u$ whose
mark intervals agree on every row. Use them as lines. Fewer
than $u$ rows mark in each interval, so the $uh$ rows occupy
at least $h$ different intervals.

Take one row from each of $h$ such intervals. Restrict the
lowest $v$ to their intervals, obtaining subpaths by monotonicity.
Each meets every line. On each line the intervals occur in
decreasing order by \eqref{wall:residual}. Its hull lies in
the suffix below or at the highest retained cutoff, which is finite since $s\ge1$, so even
the unshortened remaining $s$ rows miss the hulls.
\end{proof}

\subsubsection{Proof of Lemma~\ref*{wall:close}}

Our aim is to find two families crossing a middle region in
opposite directions. One family will give the lines and the other
will provide $s$ paths back. We leave room on both sides to get
from the lines to these paths and back again.

With $s=w$, use $u,v$ from \eqref{wall:first} and $z,K$ from
\cref{wall:contacts}. We will select $n$ middle blocks of clusters
and $s$ outer blocks on each side. Set
\begin{align*}
 b&=u+s, & n&=2v\binom bu\binom bs, & \eta&=n+2s,\\
g&=z+b, & r&=g+3w\eta, & W&=2r+2^g\max\{b,Kr\}.
\end{align*}
Take $2\eta$ sample clusters, with
$(2r+1)((r+1)(u+4)+4)$ clusters in every gap between successive
samples. This specifies $p$, counting both extremes as samples.

Write $P$ for the given path of sets. Absorb the interior of each
joining path into its preceding cluster, moving the output
to the last vertex before the next input. Within each cluster
keep only vertices on input-to-output paths. This preserves the
linkages we need. Now every vertex of a cluster can reach any
vertex two or more clusters later using only the intervening
part of $P$. Indeed, go to an output, use the next cluster to
change to any desired output, and continue to the destination
via an input. Fix $W$ disjoint paths running through all clusters,
one per input and output, and denote their union by $J$.

Keeping the terminal sets fixed, reroute the returns in their
union with $P$ to minimize the number of arcs outside $P$.
Repeat with $J$ in place of $P$, using the new returns.
Since $J\subseteq P$, this second step introduces no arc
outside $P$ and hence preserves the first minimum. Thus
\cref{wall:resorder} applies with either reference.

Take any $\ell$ consecutive interior clusters. They close if
we can find $3w$ returns each of which either misses this
window or leaves it only through its last outputs. Link $3w$
last outputs to the starts of these returns through the later
clusters, and their ends to $3w$ first inputs through the
earlier clusters. The cluster condition gives both linkages.
Each deletion hits at most one path of each linkage and one
return. Thus after fewer than $w$ deletions one entire route
survives. If its return visits the window, start the walk
at its last visit. This proves the closing test.

\statementspace[6]
\begin{stepclaim}[Opposite orders]\label{wall:opposite}
Unless the desired cycle already exists, we can choose $\eta$
disjoint blocks of $u+4$ consecutive clusters each. In their order
along $P$, the blocks have strictly decreasing, disjoint ranges of
$d_P$. There are $g$ returns, each meeting at least one of the
central $u$ clusters of every block.
\end{stepclaim}
\begin{proof}
On the inputs of sample $i$ take the lower median $\mu_i$ of
$d_P$. In the following gap choose $(r+1)(u+4)+4$ consecutive
clusters avoiding the exceptional sets for $\mu_i$ and
$\mu_{i+1}-1$. Such a run exists since at most $2r$ clusters
are hit. Throughout the run, apart from two clusters at either
end,
\begin{equation}\label{wall:bracket}
                        \mu_{i+1}\le d_P\le\mu_i .
\end{equation}
Indeed, a path of $J$ avoiding $X_{\mu_i}$ starts the gap
with value at most $\mu_i$, since $W/2>r$. Follow it into
the run and then use the reachability just proved to reach
any designated vertex. The suffix property gives the upper bound.
For the lower bound reach a path of $J$ at the end of the run that
has value at least $\mu_{i+1}$ at the next sample and avoids
$X_{\mu_{i+1}-1}$, then follow it. This also proves that the medians do not
increase.

If two successive medians agree, each return has at most one
stretch with that value, and every arc within the stretch is
in $P$. Choose $\ell$ consecutive clusters in the range of
\eqref{wall:bracket} containing none of the at most $r$ last
vertices of such stretches. There are $r+1$ disjoint choices.
Each arc of a return leaving the window stays in that
stretch, hence follows $P$ and leaves by a last output.
As $r\ge3w$, the closing test shows that the window closes.

We may thus take alternate gaps to obtain $\eta$ blocks of $u+4$
clusters in strictly decreasing, disjoint value ranges. In each
block fewer than $3w$ returns miss its central $u$ clusters, since $u\ge\ell$ and the
closing test applies to a window of $\ell$ central clusters, so
at least $r-\eta(3w-1)\ge g$ returns meet all these central portions.
\end{proof}

It remains to consider the case in which \cref{wall:opposite}
gives us the blocks and the $g$ returns.
Let $Y$ be
the vertices with $d_P$ in the smallest interval $[d_0,d_1]$
containing the ranges of the $n$ middle blocks. Each retained
return meets $Y$ in one subpath, visiting the blocks in reverse
order. Discard paths of $J$ meeting $X_{d_0-1}$ or $X_{d_1}$.
By \eqref{wall:residual} each remaining path meets $Y$ in one
subpath and visits all the middle blocks in forward order.

\statementspace[5]
\begin{stepclaim}[Choosing the lines]\label{wall:lines}
Inside $Y$ one of the two families supplies $u$ lines and the other
supplies $s$ paths. There are $v$ disjoint ordered paths meeting every
line, and the $s$ paths miss both the ordered paths and the hulls of the lines.
\end{stepclaim}
\begin{proof}
Group the forward subpaths by the set of return subpaths they
meet. A largest group has at least $(W-2r)/2^g\ge\max\{b,Kr\}$
members. If it meets at least $z$ returns, apply
\cref{wall:contacts} with reference $J$ and order $d_J$. This
gives the desired paths, since the $s$ spare paths and the $v$
ordered paths belong to the same disjoint family.

Otherwise take $b$ forward paths in the group and $b$ returns
disjoint from them in $Y$. In each middle block build a path
meeting at least $u$ of the chosen forward paths. For instance,
visit an input of a different one in each successive cluster,
using the cluster condition to reach the output leading to the
next input. Stop as soon as the path meets $u$ distinct members
of either family. At least $s$ members of the opposite family
are untouched. By the choice of $n$, in $v$ blocks we get the
same family, the same $u$ members, and the same $s$ reserved
members. The paths thus obtained are ordered on the $u$ lines,
using reverse block order when the lines are returns. The $s$
reserved paths also miss the lines.
\end{proof}

\paragraph{Closing the cycle.}
Apply \cref{wall:visits} to the selection in \cref{wall:lines},
obtaining $\ell$ clusters of width $w$. Delete fewer than $w$
vertices. Among the whole paths before restriction to $Y$,
choose intact ones carrying a last output, a first input, and
a reserved path, respectively. Also choose one intact early
and one intact late block. Each choice has $w$ pairwise
disjoint candidates.
The two transfers are shown in \cref{fig:returns}.

\begin{figure}[b]
\centering
\begin{tikzpicture}[x=.96cm,y=.85cm,>=Stealth,
  forward/.style={ink,very thick,->},
  returning/.style={accent,very thick,->},
  transfer/.style={rust,thick,->}]
  \fill[ink!5] (3.35,-.34) rectangle (10.25,1.78);
  \foreach \x in {0,1.4,3.7,5.1,7.65,9.05,11.2,12.6}{
    \draw[black!36,rounded corners=1pt] (\x,-.21) rectangle ++(.84,1.86);}
  \node[font=\small] at (6.8,.72) {$\cdots$};
  \node[font=\small] at (6.8,2.15) {$n$ middle blocks in $Y$};
  \node[font=\small] at (1.12,2.15) {$s$ early blocks};
  \node[font=\small] at (12.32,2.15) {$s$ late blocks};
  \draw[forward] (1.82,1.28)--(12.98,1.28);
  \draw[forward] (7.16,1.28)--(8.20,1.28);
  \draw[returning] (12.98,.16)--(1.82,.16);
  \draw[returning] (6.42,.16)--(5.39,.16);
  \draw[transfer] (1.82,.16)--(1.82,1.28);
  \draw[transfer] (12.98,1.28)--(12.98,.16);
  \node[above,text=ink,font=\small,inner sep=1.4pt] at (6.8,1.28) {forward};
  \node[below,text=accent,font=\small,inner sep=1.4pt] at (6.8,.16) {return};
\end{tikzpicture}
\caption{The transfers take place in the chosen intact blocks outside $Y$.
Inside $Y$ either family may supply the lines. In both cases the
other family supplies the paths back.}
\label{fig:returns}
\end{figure}

Follow the output line, transfer to the reserved path, follow
it across $Y$, then transfer to the input line and reach the
input. To transfer from a forward path to a return, go from
the first cluster of the chosen late block to a central contact
of that return. In the chosen early block go from a central
contact on a return to the last cluster on a forward path.
The two spare clusters ensure reachability within the block.
If the lines are returns, use the early transfer first.

Both blocks lie outside $Y$. On every chosen path the two
blocks bracket its entire subpath in $Y$, in the appropriate
order. Thus inside $Y$ we use only the reserved path and
the extensions of the two lines beyond their hulls, apart
from the ends. These miss all hulls and ordered paths, so the resulting walk avoids the
new path of sets internally, as the criterion after \cref{wall:close} requires.\qed

\subsection{Proof of Theorem~\ref*{wall:sets} from the closing lemma}

For width $w$ and $\ell$ clusters take $r,W,p$ from
\cref{wall:close}. By Hatzel, Kreutzer, Garlet
Milani, and Muzi \cite[Theorem~23]{WallHKMM}, also
\cite[Theorem~9.9 of Part~I]{WallHKMMFull}, directed
treewidth at least an elementary computable threshold $f(W,p-1)$
suffices
for a path of width $W$ on $p$ clusters with $O_p$ well-linked
to $I_1$ in the graph. In particular the required return linkage
of order $r$ exists.

We verify that $w_c(w,\ell)=f(W,p-1)+1$ suffices. Discard loops and
duplicate arcs, preserving the vertex sets of all bramble members.
In a directed tree decomposition of width $b$, the vertices
are partitioned among the tree nodes. Each tree edge has a guard
whose deletion prevents a closed walk from visiting both sides.
At each node the assigned vertices and the incident guards together
have size at most $b+1$. Orient each edge toward the side containing
all bramble members missed by its guard, arbitrarily if there are
none. Such members lie on one side by strong connectivity and
pairwise intersection. At a sink the assigned vertices and incident
guards hit every member. Thus the bramble order is at most $b+1$.
The assumed bramble order $w_c(w,\ell)=f(W,p-1)+1$ therefore gives
$b\ge f(W,p-1)$. Applying \cref{wall:close} gives the cycle.\qed

\section{Locating and linking in a cycle of well-linked sets}\label{wall:proofs}

This appendix proves \cref{wall:local,wall:route}, which \cref{sec:walls} uses in the proof of \cref{thm:subgroup}.

\begin{proof}[Proof of \cref{wall:local}]
Partition the vertices into strong parts, initially singletons,
and put an arc between distinct parts whenever there is one in
the original graph. For any $|X|<N$, remove the parts meeting $X$.
A strong component of the remaining quotient has strongly connected
union in $D-X$. If such a component has at least two parts and
its union misses $\operatorname{Comp}(X)$, merge its parts, recording $X$ as witness.
Repeat while possible.

The images of the bramble members are strong and pairwise
intersecting. Take a hitting set of the images with $t$ parts, and replace each
singleton part by its vertex and each other part by its witness $X$.
A member missing $X$ lies in $\operatorname{Comp}(X)$, which is disjoint from the part,
since the part was merged because its union misses $\operatorname{Comp}(X)$. So a
member that meets the part meets its witness, and every member is hit
by a vertex or by a witness. Each witness has fewer than $N$ vertices, so
this gives a hitting set of the bramble with at most $Nt$ vertices,
and the final quotient has bramble order at least $w_c(w,\ell)$.
Apply \cref{wall:sets} in this quotient.

Lift each cluster to the subgraph induced by the union of its parts.
Lift the joining paths by choosing interpart arcs, joining
them inside each internal part. Use the actual ends of the
interpart arcs at the clusters as the new terminals.
They lie in distinct parts. Every required linkage inside
a cluster lifts separately, since the paths in that linkage
use disjoint sets of parts. Inside each visited part a single
path suffices, possibly of length zero. Retain only vertices
and arcs on input-to-output paths inside each cluster.

For every $|X|=x<N$ each cluster has an input in $\operatorname{Comp}(X)$.
Indeed, in the quotient discard the parts meeting $X$.
If no surviving input of a given cluster belongs to a component
with at least two parts, the surviving inputs are singleton
components. In topological order take $x+1$ early and $x+1$
late ones, possible since $w-x\ge2(x+1)$. Using the cycle of
sets in the quotient, take $x+1$ walks once around the cycle
from the late inputs to the early inputs, prescribing at each
cluster the ends needed for the next joining linkage. The
walks are pairwise disjoint except that a final vertex may lie on
another walk, and every final vertex is a surviving input. So each of the at most $x$ discarded parts
meets at most one walk, and some walk survives. It runs in the
quotient without these parts from a later to an earlier
singleton component, contradicting the topological order. Hence
some surviving input lies in a component with at least two
parts. When merging stops, the strongly connected union of such
a component meets $\operatorname{Comp}(X)$ and so lies in it. This puts the whole
part of that input in $\operatorname{Comp}(X)$, including the lifted terminal.
\end{proof}

\begin{proof}[Proof of \cref{wall:route}]
Put $\nu=m2^w$ and $\Upsilon=24m^2(\nu+2)$, so that $\ell=\Upsilon^m$. We first find a common subgroup. Cut the cycle at one set of joining paths, leaving a path of clusters. Fix $w$ disjoint paths through it using
all its terminals, called \emph{tracks}. Switch their gains to zero
arc by arc. For an interval of clusters, temporarily join the
end of each track in the interval to its own start by a
zero-gain arc. Write $K_I$ for the subgroup generated by the
closed-walk gains in this augmented interval $I$.

Let $I'\subseteq I$ be intervals. In a closed walk of the augmented
$I'$, replace each occurrence of a temporary arc of $I'$ by the track from
the end of $I'$ to the end of $I$, the temporary arc of $I$, and the
track from the start of $I$ to the start of $I'$. All of these have
gain zero, so $K_{I'}\le K_I$. Divide the path of clusters into $\Upsilon$ equal
intervals. If any has a strictly smaller subgroup than its parent,
continue with that interval. Each descent strictly lowers
$|K_I|\le m$, so there are at most $m-1$ descents. Since
$\ell=\Upsilon^m$, the interval then still has at least $\Upsilon$
clusters, and we find a parent with $\Upsilon$ consecutive children
all having its subgroup $K$.

The augmented parent is strongly connected. Each vertex lies
on an input-to-output path, and any input can reach any output.
Switch its arcs into $K$, keeping all tracks at gain zero.
Indeed the switching potential modulo $K$ is constant on each
track, so take the same representative along its full
length. Extend the switch to the graph. The temporary arcs of the parent and its children still have zero gain.

Divide these children into $24m^2$ slots of $\nu+2$ children
each. Use the first and last children as end intervals. The other
$\nu$ form the middle interval.

\paragraph{When the gain sets stop growing.}
Fix $1\le t<w$ and the prescribed $t$ input terminals of
one middle interval. Index the terminals on either end of
each child by their tracks. After each child, let $F_Y\subseteq K$
be the gains attainable by linkages with cycles from the fixed inputs to the
$t$ outputs indexed by $Y$, in the interval traversed so far.
Initially only the prescribed subset is reached, with gain zero.

Passing to the next child gives new sets $F'_Y\supseteq F_Y$
by continuing straight along the tracks. Since
$\sum_Y|F_Y|$ starts at one and is at most $m2^w=\nu$,
some child leaves all sets unchanged. It is not the first, which already makes all $\binom{w}{t}\ge 2$ sets nonempty. For every linkage with cycles in
that child of gain $a$ from $Y$ to $Z$,
\[
                         F_Y+a\subseteq F'_Z=F_Z .
\]
Indeed the joining paths used to concatenate the linkages with cycles
all have gain zero. Since each pair of subsets can be linked,
all sets have the same positive size. Hence for every such linkage with cycles
\[
                         F_Y+a=F_Z .
\]
If another linkage with cycles takes $Z$ to $U$ with gain $b$, substitution gives
$F_Y+(a+b)=F_U$. The two linkages with cycles may intersect inside the
child. We compose their translations of gain sets, so we never
have to use both linkages at once.

\paragraph{Moving to a vacant track.}
The $F_Y$ are nonempty subsets of $K$ and translates of one another, so they have a common stabilizer
$H=\stab(F_Y)\le K$. We show that $H=K$.

View $Y$ as $t$ occupied tracks. A \emph{detour} is a directed path inside the child,
between track vertices, with no internal vertex on a track.
Ignore the temporary arcs. A detour from occupied $i$ to
vacant $j$ lets us shift from $i$ to $j$. Follow $i$ up to
the detour, take it, then finish on $j$. Leave the other
occupied tracks alone. The shift thus translates the gain
set by the gain of the detour.

Call $i\to j$ with gain $a$ \emph{valid} if, whenever $i$ is occupied
and $j$ vacant, the shift translates $F_Y$ to $F_{Y-i+j}$ by $a$.
For $i=j$ require $a\in H$ instead.

Valid shifts compose: if $i\to j$ with gain $a$ and $j\to k$ with
gain $b$ are valid, then so is $i\to k$ with gain $a+b$. For distinct
$i,j,k$, take $Y$ with $i\in Y$ and $k\notin Y$. If $j\notin Y$,
apply $i\to j$ and then $j\to k$; if $j\in Y$, apply $j\to k$ and
then $i\to j$. Either way $F_{Y-i+k}=F_Y+a+b$. For $i=k\ne j$, take
$Y$ with $i\in Y$ and $j\notin Y$, possible since $1\le t<w$. Then
$F_Y=F_Y+a+b$, so $a+b\in H$. If $i=j$ or $j=k$, one of the gains
lies in $H$, so the composite acts as the other shift. By induction
on the length, a sequence of valid shifts composes to one valid
shift, and a closed sequence composes to a shift from a track to
itself, whose gain lies in $H$.

A forward detour on one track replaces a segment of an
occupied track. A backward one gives a cycle on a vacant
track. We can also add a cycle meeting only one track vertex
or missing all tracks. These gains all lie in $H$.
Cut any simple cycle of the augmented child that visits a track
at those visits. Track arcs and temporary arcs have gain zero.
The pieces give a closed walk of valid shifts, hence total gain in $H$.
Thus $K\le H$, forcing every nonempty $F_Y\subseteq K$
to equal $K$. Continue straight through the remaining children.
\end{proof}

\section{Linear programming and reduction to finite intervals}\label{app:lp}

This appendix proves \cref{lem:lp} and its extension to one
arbitrary column (\cref{lem:onecolumnLP}), then gives the LP
preprocessing and the proximity bounds behind \cref{cor:finite} and
\cref{lem:readbox}. We prove \cref{lem:lp} by adapting the objective rounding method of
Tardos \cite{Tardos}. We give the argument because the
extension to one arbitrary column will use a property of the
comparisons made by the algorithm. Our only algorithmic input is
Khachiyan's polynomial bit-time theorem for explicit LP
\cite[Section~6]{Khachiyan}. The argument does not use the general LP algorithm announced by OpenAI \cite{OpenAILP}.

Say a vector has \emph{polynomial size} if its encoding length is polynomial in
the dimensions and the entry bit bound for the matrix. Integers of polynomial size computed by arithmetic can be written in binary by repeated
division by two. Clearing denominators on data of polynomial size suffices for
Khachiyan's integral input convention.

\subsection{The subroutine for matrices of polynomial size (proof of Lemma~\ref*{lem:lp})}

We first determine the equations of the optimal face for a
bounded problem. A separate feasibility procedure will recover
points and certificates, even if the feasible region contains lines.

\subsubsection{Finding the optimal face}

Consider a nonempty bounded polyhedron $P=\{x:Ax\le b\}$ with
integral $p$ by $n$ matrix $A$. We maximize $c^\top x$ for arbitrary
rational $b,c$.

\begin{stepclaim}[Equations for the optimal face]\label{claim:lpface}
Within the complexity bounds of \cref{lem:lp}, we can find independent
rows $E$ such that $c$ is in their span and every maximizer
is tight on them. Thus the optimal face is exactly the part
of $P$ satisfying $A_E x=b_E$.
\end{stepclaim}
\begin{proof}
Begin with $E$ empty and write $F$ for the current face, which
contains all maximizers.

Project $c$ orthogonally onto $\ker A_E$. If the projection vanishes,
the objective is constant on $F$ and we are done. Otherwise scale the
projection to a vector $u$ with $\norm{u}_\infty=1$. Maximizing
$u^\top x$ on $F$ gives the same maximizers. Set
\[
 K=\max\bigl(\{1\}\cup\{|A_{ij}|:i,j\}\bigr),\qquad H=n!K^n,\qquad
 D=n+1+pn^2KH,\qquad w=\lfloor Du\rfloor.
\]
Each entry of $w$ is computable by binary search in $[-D,D]$
without reading any long encoding. For this objective of polynomial size on
$F$, take an optimal dual multiplier
\[
 y^*\in\operatorname*{arg\,min}\{b^\top y:A^\top y=w,\ y_i\ge0\ (i\notin E)\}.
\]
Since $\norm{u}_\infty=1$, rounding gives
\[
       \sum_{i\notin E}y^*_i A_i u=w^\top u
          \ge D\norm{u}_2^2-n\ge D-n.
\]
As $|A_i u|\le nK$, some $i\notin E$ has $A_i u>0$ and
$y^*_i>nH$. Take the first such row in a fixed order.

We claim that every maximizer $z$ for the original cost $c$ is
tight on row $i$. Indeed,
let $x$ maximize $w^\top x$ on $F$. Row $i$ is tight at $x$ by
complementary slackness. If it were slack at $z$, apply
\cref{lem:circuit} to $\binom{I}{A}(z-x)$ in the column space of
$\binom{I}{A}$. Some conforming circuit $\binom{g}{Ag}$ has
$A_i g\le-1$, and $\norm{g}_\infty\le H$ by \cref{lem:minor} and the determinant bound.
Small enough steps from $x$ along $g$ and from $z$ along $-g$
stay in $F$. Hence $u^\top g\ge0$, and $A_E g=0$. Complementary slackness
gives $A_jg\le0$ for each $j\notin E$ with $y^*_j>0$.
Consequently
\[
       0\le Du^\top g\le w^\top g+nH\le-y^*_i+nH<0.
\]
Add row $i$ to $E$. Its normal is independent of the preceding ones
since $A_i u>0$, so at most $n$ rounds suffice.

\paragraph{Computing the multipliers.}
When $b$ has polynomial size, each dual problem has data of polynomial size and we can solve
it by a linear programming algorithm polynomial in the bit length. At termination a further such call
finds a point of the optimal face. Thus we can optimize an arbitrary
objective over a bounded polyhedron with data of polynomial size.

For general $b$, apply this last algorithm to the multiplier problem
itself, with objective $-b$. Its right-hand side $w$ has polynomial size.
Split each unrestricted variable into a difference of two
nonnegative variables, and bound every variable of the resulting
pointed system by $n!(K+D)^n$. This keeps an optimal basic solution,
which satisfies the bound by Cramer's rule on at most $n$ equations, and makes the region
bounded. Hence this use of the algorithm has only two levels.
\end{proof}

\subsubsection{Recovering a point and certifying the LP status}

\begin{stepclaim}[Feasibility and recovery]\label{claim:lpfeas}
For arbitrary $P=\{x:Ax\le b\}$, within the same complexity
bounds we can return a Farkas certificate or a feasible point.
If $A$ has full column rank, the point can be chosen to be a vertex.
\end{stepclaim}
\begin{proof}
Maximize $-b^\top y$ subject to $A^\top y=0$ and $0\le y\le1$.
This region has data of polynomial size and contains zero, so the
case of \cref{claim:lpface} for data of polynomial size gives an optimizer. By Farkas's lemma
and scaling, the optimum is positive precisely when $P$ is empty,
in which case the optimizer is the required certificate.

Otherwise use Khachiyan's row scan \cite[Section~6]{Khachiyan}.
Test each row once, imposing equality whenever the feasibility
test shows that this is possible. At the end the
chosen rows span the row space of $A$. Otherwise a direction fixing
them could increase some other row, and a first finite step from a
feasible point would make another row tight. That equality was
therefore possible when tested. Solve the chosen equalities, setting
nonpivot variables to zero. The result is feasible since all row
values are determined, and is a vertex whenever $A$ has full column
rank.
\end{proof}

\begin{proof}[Proof of \cref{lem:lp}]
Write the problem as $\max\{c^\top x:Ax\le b\}$, using both signs
for equalities. Apply \cref{claim:lpfeas}, stopping if infeasible.
Maximize $c^\top v$ over $Av\le0$, $-1\le v\le1$ by the
case of \cref{claim:lpface} for data of polynomial size. A positive optimum gives an improving
direction. Otherwise the optimum of the original problem is finite.

With $H$ as in the proof of \cref{claim:lpface}, add a box of radius
$1+H\max(1,\norm{b}_\infty)$. Some optimum lies strictly inside it.
Indeed, intersect with a closed orthant containing an optimum.
This pointed intersection has an optimal vertex, to which Cramer's
rule gives the stated strict bound. Apply \cref{claim:lpface} to
the boxed problem.
No box row can be selected since all selected rows must be tight
at that optimum. Drop the box and impose the
selected equalities. Every remaining point is optimal since $c$
lies in the span of the selected rows. Use \cref{claim:lpfeas}
to find the requested point. Recover dual multipliers by
the same procedure on $A^\top y=c$, $y\ge0$, setting $y_i=0$ on
the rows slack at that point.

All operation counts are polynomial in the dimensions and the
matrix entry bit bound. Each projection uses the original objective
and independent rows of a matrix of polynomial size. Thus linear solves,
projections, and comparisons have polynomial bit lengths by minors.
Only explicit data of polynomial size go to bit algorithms. With explicit
input fractions, the final primal and dual row solves give
explicit numerator--denominator pairs by the same minor formulas.
\end{proof}

\subsection{One arbitrary column}\label{app:long-column}

\begin{lemma}[LP with one arbitrary column]\label{lem:onecolumnLP}
With one arbitrary integral column we can still determine the LP
status, find a feasible point if one exists, and return a primal
optimizer or an improving direction as appropriate. The optimizer need
not be a vertex. The operation bound of \cref{lem:lp} uses only
a bound, given as an index, on the bit lengths of the entries of the other columns, and the stored bit
bound uses the full input. For explicitly represented rational
data we can return numerator--denominator pairs.
\end{lemma}

We first study the algorithm as a function of the adjoined
variable. Suppose there are finite rational bounds on every
variable, and include those on $x$ as rows of $A$. For a fixed value $t\in[\ell_t,u_t]$ of the adjoined
variable the problem becomes
\[
               \max\{c^\top x+c_tt:Ax\le b-a_tt\},
\]
where $a_t$ is zero on the bound rows.
\begin{stepclaim}[Dependence on the adjoined variable]\label{claim:affineLP}
With these bounds, we can decide feasibility and find an optimal $x(t)$ using
comparisons of affine functions of $t$, with an affine answer on
each feasible branch. Only the entries of $A$ enter the matrix
bit bound in \cref{lem:lp}.
\end{stepclaim}
\begin{proof}
The box is already present. Use the procedures of
\cref{claim:lpfeas,claim:lpface} for arbitrary right-hand sides. Thus the changing right-hand side
enters the feasibility test and the bounded multiplier computation
as the objective of a problem with fixed data of polynomial size. For an affine objective the
projection is affine once the selected rows are fixed. Choosing
its largest absolute coordinate and its sign uses affine comparisons.
Rounding to $w$ uses binary search in $[-D,D]$, clearing the positive
normalizing factor in each comparison. Testing whether the projection vanishes and
testing $A_iu>0$ in \cref{claim:lpface} likewise reduce to affine comparisons. On each branch, the bit computations therefore have fixed inputs, so $y^*$ and the tests $y^*_i>nH$ are fixed.
The sign of the Farkas optimum is then an affine comparison as
well. Solving the chosen equalities gives an affine primal point.
\end{proof}

\begin{proof}[Proof of \cref{lem:onecolumnLP}]
For a bounded box we use Megiddo's parametric search
\cite[Section~2]{Megiddo}. If $\ell_t>u_t$, report infeasibility. Test both endpoints, keeping the best
feasible solution found and finishing if $\ell_t=u_t$. Simulate
\cref{claim:affineLP} on the intervening open interval. Whenever a comparison
changes sign, solve at its unique zero $t_0$ by \cref{lem:lp}.
\begin{itemize}
\item If infeasible, a Farkas certificate gives an affine inequality
$y^\top(b-a_tt)\ge0$ required for feasibility and violated at $t_0$.
Keep the only open side that can satisfy it, if any.
\item Otherwise record the candidate. An optimal dual multiplier $y$
gives an affine upper bound $c_tt+y^\top(b-a_tt)$, tight at $t_0$.
Only the side where this bound increases can improve on the
candidate. If the slope vanishes, stop.
\end{itemize}
At a terminal feasible branch extend its affine solution to the two
endpoints by continuity. The objective there is affine as well,
so the better endpoint suffices. Return the best solution seen or
infeasibility. We follow one branch, with at most one extra LP
per comparison. All zeros are computed in the original coordinate
$t$ from the affine projections above, so no sequence of interval
changes compounds their bit lengths.

For a general instance, the box argument in \cref{lem:lp} applies
with $K$ now including the arbitrary column and $n$ counting all
variables. Applying the same argument with objective zero shows
that the box contains a feasible point whenever one exists.
The size of the box affects only the right-hand sides.
If the boxed problem is feasible, test for an improving direction in the recession cone
intersected with the unit box, another instance of the same type.
With explicit inputs, compute the linear forms and their zeros
using common denominators, and recover solutions from independent
rows by minors. This gives explicit fractions of polynomial bit
length.
\end{proof}

\subsection{LP preprocessing and recovery of improving directions}\label{app:status}

We use the working objective of \cref{cor:center} here and in the
reductions to finite intervals below. An infeasible relaxation settles
the integer problem. When the relaxation is unbounded we also record a
rational improving direction.

Map the direction back by the linear part of each change of
coordinates. In the original variables, multiply it by the product
of the coordinate denominators and then by $m=|G|$. This gives an integral
improving direction of label zero. The denominators are available
from \cref{lem:lp} and linear solves, so the scaling uses polynomially
many operations and its bit length is polynomial in the full input.
If the remaining problem is infeasible, report infeasibility.
Otherwise return the point found, together with the direction
if one was recorded. Adding any nonnegative integer multiple of
that direction preserves the constraints and the label.

For \cref{cor:center}, the only further requirement is an integral
optimum $x^0$ of the relaxation for the working objective.
For this LP alone split each variable unbounded in both directions
into the difference of two nonnegative variables. This duplicates
columns with opposite signs, preserving total unimodularity, and
the resulting polyhedron is pointed. Request an optimal vertex
by \cref{lem:lp}. Independent tight equations have determinant
$\pm1$ since bound constraints add only unit rows, so the vertex
is integral. Recombining the split variables gives $x^0$.

\subsection{Proximity beyond TU systems}\label{app:generalbox}

We give the details of the extension used from \cref{sec:eqs}
onward. Recall that $\mu(U)$ is the maximum absolute maximal
minor of an integral column basis of $U$ divided by the gcd
of those minors.

\begin{lemma}[Circuit entries]\label{lem:minor}
For every rational subspace $U$ we have
\begin{equation}\label{eq:orth}
                  \mu(U)=\mu(U^\perp).
\end{equation}
Every circuit $f$ of $U$ has $\norm{f}_\infty\le\mu(U)$.
\end{lemma}
\begin{proof}
For \eqref{eq:orth}, take bases $\binom{I}{D}$ and
$\binom{-D^\top}{I}$ after a row permutation. Expanding along
the unit rows identifies complementary minors up to sign,
so their primitive integer lists agree up to signs and order.

Write $U=\ker A$ with $A$ integral of full row rank. For a circuit
$f$ with support $S$, the columns indexed by $S$ are minimally
dependent, so their dependence is unique up to scaling.
Choose $j\in S$, extend $S\setminus\{j\}$ to a column basis,
and adjoin $j$. On this enlarged set the signed determinants
obtained by deleting one column at a time give a nonzero
dependence proportional to $f$, vanishing on the basis columns
outside $S$.

Divide these determinants by the gcd of all maximal minors
of $A$. The result is still integral, hence an integer multiple of
$f$ since $f$ is primitive. Each entry is bounded in magnitude by
$\mu(U^\perp)=\mu(U)$ by \eqref{eq:orth}, which proves the bound.
\end{proof}

A single argument gives proximity both for variables in an affine
space and for the values $y=Ax$. In the latter case we must preserve a
label on the original variables, so we choose the integral summands
in those variables before measuring their effect on any row.

\begin{lemma}[Proximity in two coordinate systems]\label{lem:rowproximity}
Let $G$ be a finite abelian group of order $m$, let $c\in\Q^N$, $\gamma\in G^N$, and $r\in G$, and let $F\subseteq\R^N$
be the feasible set in one of the two settings below, with
integral interval bounds whose ends may be infinite. Let $x^*$
minimize $c^\top x$ over $F$. If some integral $x\in F$ has
$\gamma^\top x=r$, there is such an integral $x$ minimizing
$c^\top x$ among them with the following bound.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F$ is an affine translate of a rational subspace $U$ intersected
with intervals on $x$, and
\[
       \norm{x-x^*}_\infty\le(\dim U+m-1)\mu(U).
\]
\item $F$ is given by intervals on $Rx$, where $R$ is integral of
rank $s$. Choose on each circuit line $L$ of $\operatorname{col}R$
an image $Rv_L\in L\setminus\{0\}$ with $v_L$ integral. Then
\begin{equation}\label{eq:directional}
 |(R(x-x^*))_i|\le(s+m-1)\max_L |(Rv_L)_i|
\end{equation}
for all $i$, using zero for an empty maximum.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $P=I$ in (i) and $P=R$ in (ii). Among labeled integer optima $z$, minimize $\norm{P(z-x^*)}_1$,
which is attained since $Pz$ is integral.

Expand $P(z-x^*)$
conformally by \cref{lem:circuit} in $U$ or $\operatorname{col}R$,
respectively. In (i) use the primitive circuits. In (ii) rescale
each term to use the chosen $Rv_L$, changing its sign as needed.

Treat the integer part of each coefficient as a list of unit
copies of the corresponding vector in the original variables. If there were
$m$ or more copies, some nonempty sublist would sum to a vector
$d$ of label zero. Both $x^*+d$ and $z-d$ respect the intervals
by conformality, and in (i) both remain in the affine space.
The same comparison as in \cref{lem:local} makes $z-d$ an optimum.
Its distance is smaller since $Pd$ is a nonempty sum of conforming
nonzero vectors. This is a contradiction.

Thus at most $m-1$ copies and at most $\dim U$ or $s$ fractional
parts remain. Bounding each coordinate separately and using
\cref{lem:minor} in (i) proves the two assertions.
\end{proof}

\begin{corollary}[Finite intervals and improving directions]\label{cor:finite}
Fix a finite abelian group $G$ of order $m$, and let $D$ be a positive integer.
Let a rational affine space $\bar x+U$ in $\R^N$ with $\mu(U)\le D$ be
given by equations or by a point and a basis, and impose integral
intervals on its coordinates, allowing infinite ends. Given a rational
objective and a label constraint in $G$, in strongly polynomial time for $D$ fixed, or given as an index and bounded by a polynomial in $N$,
we can perform the
preprocessing of \cref{app:status} and restrict the integer
search for the working objective to intervals of width at
most $2NmD$. The restriction preserves feasibility and retains
an optimum if feasible.
\end{corollary}
\begin{proof}
Check consistency and compute a point and a basis if needed.
Normalize a column basis of $U$ to the identity on a row
basis $I$, obtaining $M$. Each entry of $M$ is a ratio of
maximal minors. After dividing these minors by their gcd in
an integral representation, we see that the entries have a
common denominator at most $D$ and numerators of magnitude
at most $D$. Try $1,\ldots,D$ for a multiplier clearing
the denominators of $M$ in $x-\bar x=M(x_I-\bar x_I)$. The least such
multiplier gives integral coefficients of polynomial size. 

This representation allows us to apply \cref{lem:lp} as in
\cref{app:status}.
Let $v$ be the resulting real optimum for the working objective.
Intersect the intervals with the box of radius $NmD$ about $v$
and round inward. By \cref{lem:rowproximity}(i) this suffices
since $\dim U+m-1\le Nm$ for $N\ge1$, and the case $N=0$
is immediate. The fractions for $v$ have polynomial bit length,
and rounding each endpoint takes one division with remainder.
\end{proof}

\subsection{Bounds in the column space (proof of Lemma~\ref*{lem:readbox})}\label{app:rowbox}

\begin{proof}
Choose a row basis $B$ of $A$ and put $d=|\det B|$. In the
coordinates $z=Bx$, the real relaxation has inequalities
\[
             dAB^{-1}z\le d b
\]
and cost $c^\top B^{-1}z$. By row replacement, $dAB^{-1}$
has integral entries of magnitude at most $\Delta$. Hence
\cref{lem:lp} and the procedure in \cref{app:status} apply.
Since $AB^{-1}$ has full column rank, the polyhedron is pointed. An optimal vertex for
the working objective maps to an optimal vertex $x^*$ via $B^{-1}$.

For each circuit line $L$ in $\operatorname{col} A$, the rows
that vanish on its preimage have rank $n-1$, since the vectors
in this space supported on a circuit form a line. The signed
cofactor vector $v_L$ of $n-1$ independent such rows is nonzero
and integral. Expanding by one more row gives
$\norm{Av_L}_\infty\le\Delta$. Thus \cref{lem:rowproximity}(ii)
with $R=A$ proves \eqref{eq:readbox}, and \cref{lem:lp} supplies $Bx^*$, hence $x^*$
and $Ax^*$, as explicit fractions for rounding the bounds.
\end{proof}

\section{Proofs and implementation for the flow algorithm}\label{gra:proofs}

This appendix proves \cref{gra:round,gra:cover}, \cref{gra:normalize}, and the complexity bound of \cref{thm:graphic}.

\subsection{Rounding cycles of bounded cost}\label{gra:roundproof}

We prove \cref{gra:round}, keeping the scale $a$ and
the quotient group $\Gamma$ from \cref{sec:gra:packing}. In
the lift, deleting $\kappa$ original vertices removes at most
$m\kappa$ vertices, so among $J=m\kappa+1$ disjoint paths
one survives. We will use $J'$ as a threshold on the mass
needed to construct such paths. The constants in the lemma are
\begin{equation}\label{gra:constants}
\begin{aligned}
   J&=m\kappa+1,             & J'&=J^2+1,\\
   \Xi_1&=1+2J(\kappa+1),        & \Xi_2&=(\kappa+1)^2J(J'+1).
\end{aligned}
\end{equation}

\paragraph{Finding a reference cycle.}
Take a maximal vertex-disjoint sublist greedily. We need the
following construction only if it has at most $\kappa$ members.
In that case assign each listed cycle to one vertex it shares
with a member of this sublist. Since the total mass assigned
to at most $\kappa$ members is at least $\Xi_2$, some member $R$
receives more than $(\kappa+1)J(J'+1)$, with at most one unit
at each vertex. We will use $R$ to close walks constructed from
the cycles assigned to its vertices.

List the vertices of $R$ in directed order from a fixed starting
vertex. Write $g_R(v)\in\Gamma$ for the gain of the prefix to
$v$ in this order. Starting at the beginning of the list, end each interval
as soon as its assigned mass reaches $J'$ and begin the next at
the following vertex. Each interval takes at most $J'+1$ mass,
so we can form $(\kappa+1)J$ consecutive intervals. Group them
into $\kappa+1$ disjoint batches of $J$ consecutive intervals
each. After at most $\kappa$ vertex deletions, some whole batch
of $R$ is still available for closing walks.

\paragraph{Lifting the paths.}
In the lift defined after \cref{gra:round}, follow each cycle assigned to $v$ from $(v,g_R(v))$, adding the label $\bar\gamma_e$ at each arc $e$. This gives a path ending at $(v,b)$ with $b\ne g_R(v)$.
The path is simple because the original cycle was simple and the
two copies of $v$ differ. The mass through every lifted vertex is at
most one, including at the two endpoint copies.

\statementspace[5]
\begin{stepclaim}[Disjoint paths for a batch]\label{gra:batch}
For each batch we can find $J$ vertex-disjoint paths in the lift
of total cost at most $2Ja$ in strongly polynomial time. Each path
goes from $(u,g_R(u))$ to $(v,b)$ with $b\ne g_R(v)$, where $v$
is at or before $u$ in the batch.
\end{stepclaim}

The order of $u,v$ lets us close the projection of each path
within its batch. The projection has gain $b-g_R(u)$. Following $R$ from $v$ to $u$ adds $g_R(u)-g_R(v)$,
so the resulting closed walk has nonzero gain. A path lifted
directly from a cycle assigned to the batch already has this form, with $u=v$.

\begin{proof}
Within the current batch, pair mass on intersecting lifted paths assigned to different intervals.
Process each such pair once. When both paths have positive
remaining mass, match as much as possible, exhausting at least
one of them.
If every interval has a path with mass left, take one in each.
Any intersecting pair would already have exhausted one of
them, so they are disjoint and together cost at most $Ja$.

Otherwise an interval is exhausted, so the total matched mass
is at least $J'$, since each pair uses at most one path from it.
Group pairs by their earlier interval. Some group has mass at least $J$
since $J'>J^2$. Keep exactly $J$ units in this group, reducing
the last weight if needed. For each retained pair choose one
common lifted vertex and splice there from the later start to
the earlier end
(\cref{fig:gra:splice}), then delete closed subwalks until the path is simple. This sends $J$ units
from starts in later intervals to ends in one earlier interval
at cost at most $2Ja$. The mass through each vertex remains at most one,
as each original path contributes at most its mass.

Minimize cost between these sets at value $J$, splitting every
lifted vertex by a unit-capacity arc and using a common source
and sink. New arcs are free and other capacities are $J$.
By \cref{lem:lp} and total unimodularity we can take an integral
vertex optimum. Drop cycles to obtain the paths. The pairing takes
one scan of the intersecting pairs and all residual masses
are multiples of the inverse of a common denominator of the
given masses, so the algorithm is strongly polynomial.
\end{proof}

\begin{proof}[Proof of \cref{gra:round}]
If the greedy sublist has at least $\kappa+1$ members, return
the union of $\kappa+1$ of them. Otherwise keep $R$ and the
projections of the paths from \cref{gra:batch} for all batches. The
cost is at most $(1+2J(\kappa+1))a$, even counting repeated arcs.
Deleting at most $\kappa$ vertices leaves an entire batch of $R$ intact.
The deletions remove at most $m\kappa<J$ vertices in the lift.
Thus one of that batch's paths survives on projection. Close it
\begin{figure}[b]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
     every node/.style={font=\small},pt/.style={circle,fill=ink,inner sep=1.6pt}]
  \draw[ink!55,line width=1pt] (0,0)--(10.9,0);
  \draw[->,ink,line width=1pt] (2.2,0)--(5.45,0);
  \draw[->,ink,line width=1pt] (5.45,0)--(8.7,0);
  \node[pt,label=above:$v$] (v) at (2.2,0) {};
  \node[pt,label=above:$u$] (u) at (8.7,0) {};
  \node[above,ink] at (5.45,.03) {$R[v,u]$};
  \node[pt,label=below:{$(v,g_R(v))$}] (vl) at (.95,-2.45) {};
  \node[pt,label=below:{$(v,b)$}] (vr) at (3.45,-2.45) {};
  \node[pt,label=below:{$(u,g_R(u))$}] (ul) at (7.45,-2.45) {};
  \node[pt,label=below:{$(u,b')$}] (ur) at (9.95,-2.45) {};
  \node[pt,label=above:{$(z,g)$}] (z) at (5.45,-1.32) {};
  \draw[ink!45,densely dotted] (vl)--(v)--(vr) (ul)--(u)--(ur);
  \draw[ink!55,->,dashed] (vl) to[out=90,in=170] (z);
  \draw[ink!55,->,dashed] (z) to[out=10,in=90] (ur);
  \draw[accent,line width=1.25pt,->] (ul) to[out=155,in=-25] (z);
  \draw[accent,line width=1.25pt,->] (z) to[out=-155,in=25] (vr);
\end{tikzpicture}
\caption{Splicing at a common lifted vertex. The solid two-part path
projects from the later contact $u$ back to $v$ with gain $b-g_R(u)$.
Closing along $R[v,u]$ adds $g_R(u)-g_R(v)$, leaving
$b-g_R(v)\ne0$. The dashed parts are discarded.}
\label{fig:gra:splice}
\end{figure}
as described, using the empty segment when $v=u$. Since the closed walk has
nonzero gain, splitting it at repeated vertices yields a simple
cycle of nonzero gain.
\end{proof}

\FloatBarrier
\subsection{Covering short cycles}\label{gra:coverproof}

Take $\Xi_3=\lceil \Theta/\delta\rceil$, $\Xi_4=2m(\Xi_3+m)$, and $\Xi_5=\Xi_3+\Xi_4$.
Open each cycle at any vertex. Read the arcs in order, dropping
an arc and starting a new piece after it whenever including it
would make the current piece longer than $\delta$. At most $\Xi_3$
arcs are dropped, since each together with its preceding piece
uses more than $\delta$ of the total length. This also drops
all extra arcs. We have at most $\Xi_3+m$ pieces.

\begin{stepclaim}[Covering one piece]\label{gra:piece}
On each piece, at most $2m$ pairs satisfying \cref{gra:cover}(i)
cover all but at most $2m$ arc occurrences as in (ii), even with
both radii equal to $\delta$.
\end{stepclaim}
\begin{proof}
From the current start take the first prefix whose endpoints
fail (i). Drop its last arc, retain the endpoints of the preceding
part as a pair if that part has any arcs, and restart.
A zero-arc prefix $(p,p)$ always has $d(p,p)=0\le5\delta$. If no prefix fails,
retain the endpoints of the remainder and finish. Each retained
pair covers its subpath at minimum radii.

At a failing prefix $(p,q)$ we have
$d(q,p)>5\delta$ and $S(p,q)\in\mathcal I$. The sets at alternate failing prefixes are disjoint. Indeed an intersection gives a route from
the later start to the earlier end of length at most $4\delta$.
Together with parts of the piece of combined length at most
$\delta$, this gives a return across an intervening failing prefix of
length at most $5\delta$ (\cref{fig:gra:return}), a contradiction. Since each set $S(p,q)$ at a failing prefix contains
its endpoints, $2m$ failing prefixes would give $m$ disjoint nonempty
members of $\mathcal I$. Hence there are at most $2m-1$ failing prefixes, dropping at most $2m-1$ arcs and retaining at most $2m$ pairs, including the final remainder.
\end{proof}

\begin{proof}[Proof of \cref{gra:cover}]
Apply \cref{gra:piece} to the at most $\Xi_3+m$ pieces. Including
the at most $\Xi_3$ occurrences set aside initially gives (i) and
(ii) with the stated $\Xi_4,\Xi_5$. It remains to choose radii that
limit the number of crossings and to enumerate candidate lists.

For a forward ball with center $u$, take a radius $t$ uniformly
in $[\delta,2\delta]$. An arc $xy$ of $D$ leaves the ball only if
\[
             d(u,x)\le t<d(u,y)\le d(u,x)+\ell(xy),
\]
where $\ell(xy)$ denotes its length. The probability of an
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 every node/.style={font=\small},pt/.style={circle,fill=ink,inner sep=1.6pt}]
  \foreach \x/\name/\lab in
     {0/a/u_i,1.7/b/v_i,3.8/p/p,6.7/q/q,8.8/c/u_j,10.5/d/v_j}
    \node[pt,label=below:$\lab$] (\name) at (\x,0) {};
  \draw[ink,->] (a)--(b);
  \draw[ink,->] (c)--(d);
  \draw[rust,->,line width=1.25pt] (p)--node[above]{failing prefix} (q);
  \draw[accent,->,line width=1.25pt] (b)--(p);
  \draw[accent,->,line width=1.25pt] (q)--(c);
  \node[pt,label=above:$x$] (x) at (5.25,1.45) {};
  \draw[accent,->,line width=1.25pt] (c) to[out=145,in=0]
      node[midway,above right] {$\le 2\delta$} (x);
  \draw[accent,->,line width=1.25pt] (x) to[out=180,in=35]
      node[midway,above left] {$\le 2\delta$} (b);
\end{tikzpicture}
\caption{Two failing prefixes $i,j$ separated by a third, from $p$ to $q$.
If $x\in S(u_i,v_i)\cap S(u_j,v_j)$, then following the arrows
from $q$ through $u_j,x,v_i$ to $p$ closes the intervening failing prefix. The two
horizontal parts of this return have combined length at most $\delta$.}
\label{fig:gra:return}
\end{figure}
outgoing crossing is at most $\ell(xy)/\delta$, which also
holds for extra arcs of length one. Thus some radius has at
most $\Xi_3$ outgoing crossings. Balance gives as many incoming
ones. Reverse the argument for a backward ball. The radii can be chosen
independently since the coverage already holds at minimum radii.

The enumeration is deterministic. Try lists of at most $\Xi_4$ vertex
pairs at distance at most $\delta$. For each ball try its lower
radius and the distance breakpoints in the allowed interval. Since
the balls are closed, these realize every possible membership
pattern. All distances, including those for the return test,
use the original arcs of $D$. Shortest paths can be taken simple,
so their lengths have polynomial bit length. The list lengths
are bounded in terms of $m$ and $\Theta$ alone.
\end{proof}

\FloatBarrier
\subsection{The residual problem}\label{gra:normalproof}

\begin{proof}[Proof of \cref{gra:normalize}]
To give the tables disjoint triples of distinct terminals, move
each terminal $i$ of table $j$ from its vertex $v$ to a new
zero-balance vertex $v'$ and add an arc $vv'$ of cost and label
zero. Bound its flow by the extremes of coordinate $i$ over
$\Omega_j$. The new balance $-x_{vv'}+q_{ji}=0$ preserves the
contribution at $v$, even for repeated terminals.

\paragraph{Reduced costs.}
Apply \cref{gra:uncolored} without the label constraint, stopping
if infeasible. Subtract the total label of the resulting optimum
$x^0,(q_j^0,h_j^0)_j$ from the target and its cost from the
objective. With the balance multiplier $\pi$ from \eqref{gra:tilt},
assign the translated entry $(q-q_j^0,h-h_j^0)$ the reduced cost
\[
 C_j(q,h)-C_j(q_j^0,h_j^0)-\pi^\top \partial_j(q-q_j^0).
\]
For each arc $e=(s,t)$ use forward and reverse residual arcs
with capacities $u_e-x^0_e$ and $x^0_e-\ell_e$, lower bounds zero,
and costs $c_e-\pi_s+\pi_t$ and its negative. Keep the original
label in the forward direction and negate it in reverse.

The new balances are zero and every table has an entry $(0,0)$
of cost zero. By \eqref{gra:tilt} all reduced costs are nonnegative
once we remove arcs of capacity zero. Every original solution
can be represented by its deviations from the starting optimum,
and adding the net changes back recovers a solution of the
original problem. The $\pi$ terms cancel by balance, while opposing
flows cancel in both cost and label. Splitting persists by
\cref{gra:split}. We reuse $C_j,c_e,\gamma_e,r$ for the residual
problem. If $r=0$, the starting optimum already suffices.

\paragraph{Distinguishing arc counts.}
Clear the reduced-cost denominators and apply \eqref{eq:digits}
to the total cost, using the residual arc counts as
digits. We multiply all table costs by the same
factor $b_0^n$ as the arc costs, where $n$ counts the
residual arcs. This common scaling preserves splitting. Every residual arc acquires
a positive cost, and equality of two total costs forces all
arc counts to agree. In particular the net change on each private
terminal arc is fixed, so balance at that terminal determines the
translated trace coordinate. At fixed counts and traces,
minimizing without the label constraint simply means
choosing a cheapest label independently at each table.

At cost zero every arc count and hence every trace vanishes.
Test this case by processing the tables in order, keeping the
label sums obtainable from zero-cost entries at trace zero and
a predecessor for each sum. Return a solution if $r$ is reached.
Otherwise every feasible assignment has positive cost.
Undoing the residual transformation maps any optimum back to
an optimum for the original costs.
\end{proof}

\subsection{Complexity of the flow algorithm}\label{gra:timeproof}

Write $N=2+|V|+|E|+\sum_j|\Omega_j|$ at the start of a call.
Creating private terminals and taking residual arcs increases the size
by at most a constant factor. There are $O_m(N\log N)$ estimates $\hat z$, generated
by successive doubling for an index range determined by $N$. Each
list uses at most $\Xi_4$ vertex pairs and two radii per pair, with
$O_m(N)$ choices per radius. Both $\Xi_4$ and the bound in
\eqref{gra:budget} depend only on $m$. Each arc or table has at most
$Z$ possible values by \cref{gra:sparse}, giving
polynomially many branches for fixed $m$. Each branch has
at most $2^{2\Xi_4}$ cells and at most $m$ recursive calls per cell.
Each new instance has
size $O_m(N)$, including isolated vertices for coordinates fixed at zero,
and strictly smaller group order, giving the polynomial operation bound.

LP matrices satisfy \cref{lem:lp} by the reference shifts in
\cref{gra:uncolored}. No cost search depends on the
ratio of input costs. Outside the LPs and \cref{gra:toll} we compare
costs, apply affine changes, form scales, and divide costs by them.
We also sum path lengths and costs of actual assignments. Computing
linear combinations of labels uses integer remainders.

At one level, all sums have polynomially many terms. We obtain
explicit fractions for the balance multipliers by solving tight
equations as in \cref{app:lp}. The bit length of any product
clearing denominators, such as those of the reduced costs, is at most the sum of
their bit lengths. Apart from these products, \eqref{eq:digits}, and the doublings,
all other products have bounded depth. Evaluate
the cost of each decoded assignment afresh from its entries.
Thus the bit bounds compose through the bounded recursion depth.
Indices and predecessor records have polynomial total bit cost.

\section{Proofs for the equation algorithm and trials with unverified bounds}\label{app:eqextensions}

This appendix proves \cref{clm:normalization,lem:length} of \cref{sec:eqs}, and \cref{lem:trial}, which \cref{sec:affine} uses.

\subsection{Normalizing the added equations (proof of Claim~\ref*{clm:normalization})}\label{app:rownormal}

We use the independent equations retained in \cref{sec:eqs}.
\begin{proof}
At step $i$ extend a column basis $B$ of $H_{i-1}$ by
one column $e$ to a basis of $H_i$, allowing $B$ to be empty.
For an ordered tuple $K$ of $\operatorname{rank}H_i$ columns, write $\delta(K)$ for the determinant of this new
system on $K$ divided by the gcd of its maximal minors, so
$|\delta(K)|\le D$.

Subtract a linear combination of previous equations to clear the
new row on $B$ and scale its entry at $e$ to one, carrying along the right-hand
side. Its entry at $j$ is now $\delta(B,j)/\delta(B,e)$, with a
repeated column giving zero.
Try $1,\ldots,D$ to find the least positive multiplier $d$
making the row integral. The multiplier $|\delta(B,e)|$ works,
so $d\le|\delta(B,e)|$ and the resulting row $w_i$ has entries of
magnitude at most $D$. Reject if its
right-hand side is nonintegral. These tests use linear solves
and division with remainder. We use $H_i$ hereafter for the
normalized system, whose row space is unchanged.

To prove \eqref{eq:one-gain}, fix a circuit $f$ of $\ker H_{i-1}$. The maximal
minors retain their ratios. Writing $g$ for
the gcd of the maximal minors of $H_{i-1}$, and using
$|\det H_{i,B\cup\{e\}}|=d|\det H_{i-1,B}|$ by expansion along $w_i$, we have
\[
    |\det H_{i,K}|
       =|\delta(K)|\frac{d}{|\delta(B,e)|}
                                                    |\det H_{i-1,B}|\le D^2g ,
\]
using $|\delta(K)|\le D$, $d\le|\delta(B,e)|$, and
$|\det H_{i-1,B}|\le\mu_{H_{i-1}}g\le Dg$; here $H_{i,K}$ is square,
since the retained rows of $H_i$ are independent.
Extend all but one column in the support of $f$ to a basis of
$H_{i-1}$ and adjoin the omitted column. On this set $K$, expanding $\det H_{i,K}$ along its last row $w_i$, the
cofactor argument of \cref{lem:minor} gives
$\det H_{i,K}=a g\, w_i f$ for a nonzero integer $a$, proving
\eqref{eq:one-gain}.
\end{proof}

\subsection{Conformal length (proof of Lemma~\ref*{lem:length})}\label{app:conformal}

Write $\Lambda_0=1$ and put
\begin{equation}\label{eq:length}
  \Lambda_j=1+(\Lambda_{j-1}-1+2D^2\Lambda_{j-1})(2D^2\Lambda_{j-1}+1).
\end{equation}
Work in an arbitrary orthant, reversing column signs so the
vectors considered are nonnegative. For integral $h\ge0$ in
$\ker H_j$ write $r_j(h)$ for the largest number of nonzero
nonnegative integral summands of $h$ in $\ker H_j$.

\begin{stepclaim}[Earlier stages]\label{clm:earlier}
For $j\ge1$ we have $r_{j-1}(h)\le(2D^2\Lambda_{j-1}+1)r_j(h)$, assuming
\cref{lem:length} through stage $j-1$.
\end{stepclaim}
\begin{proof}
A longest decomposition at stage $j-1$ uses Graver vectors,
so their $w_j$-values have magnitude at most $D^2\Lambda_{j-1}$ by \cref{lem:length}. Partition
these values into minimal nonempty zero sums. Each has size
at most $2D^2\Lambda_{j-1}+1$. Indeed, always taking a sign opposite to
the current nonzero sum keeps the partial sums in $[-D^2\Lambda_{j-1},D^2\Lambda_{j-1}]$,
and those before the final return are distinct. Each part gives
a nonzero summand at stage $j$.
\end{proof}

\begin{stepclaim}[Enforcing the rows]\label{clm:hitinitial}
We can delete coordinates of total weight at most
$(\Lambda_j-1)r_j(h)$, giving coordinate $a$ weight $h_a$, so every
integral $0\le y\le h$ in $\ker T$ zero on the deleted coordinates
lies in $\ker H_j$.
\end{stepclaim}
\begin{proof}
Induct together with \cref{lem:length}. At stage zero delete
nothing. Given the deletions for stage $j-1$, maximize $w_jy$
and $-w_jy$ in turn over the remaining box in $\ker T$.
Each maximum is at most $D^2\Lambda_{j-1}r_{j-1}(h)$. Indeed, take an integral
optimizer $y$ by total unimodularity; it lies in $\ker H_{j-1}$ by \cref{clm:hitinitial} at stage $j-1$. Its decomposition and that of
$h-y$ into stage-$(j-1)$ Graver vectors together have at most
$r_{j-1}(h)$ terms.

While the current maximum $V$ is positive, some upper bound
$y_a\le h_a$ with $h_a>0$ is tight at every optimizer. Otherwise we could
average optimizers slack at the respective positive bounds and
scale up. Lowering this bound by one drops $V$ by at least one
by integrality. Hence deleting $a$ drops $V$ by at least $h_a$.
Indeed, average any point with $y_a=0$ and $h_a-1$ copies of an old
optimizer. The average fits the lowered bound, so the point has
value at most $h_a(V-1)-(h_a-1)V=V-h_a$.

Thus the two signs together cost at most $2D^2\Lambda_{j-1}r_{j-1}(h)$.
Both maxima are then zero. Adding the previous deletions and
using \cref{clm:earlier} and \eqref{eq:length} gives the claim.
\end{proof}

\begin{proof}[Completion of the induction]
For a Graver vector $h$ we have $r_j(h)=1$. Any surviving
nonnegative $T$-circuit on its support has entries zero or one,
so by \cref{clm:hitinitial} and indecomposability it equals $h$.
In that case delete one more coordinate of weight one.
Now every conforming circuit of $\ker H_j$ meets the deleted
set, since its support contains a conforming $T$-circuit.
Write $S$ for the deleted set. Each circuit $f$ in the expansion $h=\sum_f c_ff$ has $\sum_{a\in S}f_a\ge1$, so $\sum_f c_f\le\sum_{a\in S}\sum_f c_ff_a=\sum_{a\in S}h_a\le\Lambda_j$.
This works also for $j=0$. Apply \eqref{eq:one-gain} to the
expansion to obtain the asserted bound.
\end{proof}

\subsection{Trials with unverified bounds}

\begin{lemma}[Trying unverified equations]\label{lem:trial}
Fix $k,D,G$ as in \cref{thm:prefix} and an instance of \eqref{eq:tu}.
Suppose its coordinate intervals have widths at most $R$, given as an index. A
\emph{trial} runs the algorithm of \cref{thm:prefix}, with the coordinate intervals as its box, on a list of
additional equations, stopping without a point whenever a coefficient
or step leaves the bounds of that algorithm, and verifying every point
before it is used. For any list of at most $k$ additional
equations with integral rows and rational targets, a trial runs in time polynomial in the dimensions and $R$, on numbers of polynomial bit length, and returns a
feasible point or nothing. If the list satisfies the bounds
$\mu_{H_i}\le D$, the trial returns a cheapest feasible point
whenever one exists.
\end{lemma}

\begin{proof}
Stop without a point if a coordinate interval is empty or the equations are
rationally inconsistent. Otherwise retain independent rows, starting
with a basis of the original equations. Stop the algorithm of \cref{sec:eqs} without a point
if normalization fails, a coefficient exceeds its bound, a new
target is nonintegral, or a recursive call returns nothing. Require every strict improvement to shrink the
bracket, divide only by a positive gap, and check divisibility when
recovering an integral vector. Cap each invocation at $NDR+2$ calls as in
\cref{sec:eqs}. Every returned point is verified against its box,
equations, and labels before reuse, and the final point against the
original problem. Hence a trial never returns an infeasible point,
and a trial whose list satisfies the bounds $\mu_{H_i}\le D$ returns
an optimum by \cref{thm:prefix}. Even for a bad list every base call to
\cref{thm:tu} is legitimate and the same bit bounds apply.

\end{proof}

\section{Dependent columns and recognition of regular submatrices}\label{sec:layout}

We give the reduction to independent columns used in \cref{sec:lattice,sec:regular,sec:affine,sec:dilation}, and prove
\cref{lem:scales,clm:regcore,clm:findnear}.

\subsection{Quotienting the integer kernel}

Let $A\in\Z^{p\times n}$ have rank $s$. To remove the lineality
space $\ker A$ of the linear relaxation while
retaining integer solutions, we seek an independent set of
generators for $A\Z^n$ and integral maps between the two coordinate
systems.

\begin{lemma}[Removing lineality]\label{lem:rank}
Let $A\in\Z^{p\times n}$ have rank $s$, and suppose
the rank-order minors of $A$, its $s$ by $s$ minors, have magnitude at most $\Delta$ for an integer $\Delta\ge1$. One can compute
integral matrices $P\in\Z^{n\times s}$ and $Q\in\Z^{s\times n}$ with
\[
           QP=I_s,\qquad A=FQ,\qquad F=AP,\qquad
           \Delta(F)\le\Delta .
\]
The matrix $F$ has full column rank and the same column space
and row matroid as $A$.
The integer program \eqref{eq:ip}, also with integral interval bounds on $Ax$, reduces to the full-column-rank
problem for $F$, with label group a quotient of $G$. Computing $P,Q$ is deterministic and strongly polynomial for fixed
$\Delta$. Given any integral $P,Q$ with $QP=I_s$ and $APQ=A$, whatever the minors
of $A$, the reduction and lifting of all outputs are deterministic and strongly polynomial for fixed $G$.
\end{lemma}
\begin{proof}
We will replace generators until the lattice of $s$ independent
columns contains all columns of $A$. To measure progress, choose $s$ independent rows $D$ of $A$ and $J$ with $D_{\cdot,J}$ nonsingular. Initialize $P$ with columns $e_j$ for $j\in J$, so $B=DP=D_{\cdot,J}$. Whenever some $v=B^{-1}D_{\cdot j}$
has a nonintegral entry $v_i$, replace column $i$ of $P$ by
$e_j-P\lfloor v\rfloor$ and update $B=DP$.
Each replacement multiplies $\det B$ by
$v_i-\lfloor v_i\rfloor\in(0,1)$, so the positive integer
$|\det B|$ decreases strictly and there are fewer than $\Delta$
replacements. All floors use determinant ratios, and only a bounded number
of successive basis updates on polynomial-length data occur. At termination
$Q=B^{-1}D$ is integral and $QP=I_s$. Since the rows of $D$ span
those of $A$, also $APQ=A$. Thus $F=AP$ has full column rank and the asserted column space
and row matroid. For the initial column basis indices $J$
we have $A_{\cdot,J}=FQ_{\cdot,J}$ with the second factor
nonsingular and integral. Taking $s$-row minors proves the bound
on $F$. Rank zero gives the empty factors.

The cost and label may differ at points with the same value of
$Ax$. Write $\Pi(x)=\gamma^\top x$
and put $L=I_n-PQ$. The integral preimages of $y=Qx$ are exactly
$Py+L\Z^n$, because $QL=0$ and $x=PQx+Lx$. Let $K=\Pi(L\Z^n)$.
Use the label of $Py$ modulo $K$ with target $r+K$, where $r$
denotes the original group target. Generate $K$ by the labels
of the columns of $L$, keeping a preimage for each element.
A feasible $y$ then lifts to $Py+Lz$ by choosing the preimage
of $r-\Pi(Py)$. An improving direction of label zero lifts by the same rule with
target zero.

If $c^\top L=0$, optimize with cost $c^\top P$ on $y$ and lift
points and improving directions as above. Otherwise use zero cost, and on finding
a feasible point return also $|G|$ times a suitably signed column
of $L$ of negative cost. This direction has label zero and lies in
$\ker A$. The rank-zero case checks the bounds at zero and uses the same
subgroup and cost tests.
\end{proof}

\subsection{Recognizing the regular submatrices}\label{app:recognition}

We give the tests used in \cref{sec:regular,sec:near}. First we
recover a TU representation when one exists. Then we search for
a submatrix to which this test applies.

\begin{proof}[Proof of \cref{lem:scales}]
If $T$ is TU and \eqref{eq:scales} holds, the scalings and the invertible change $M=CB^{-1}$ give $C$ the regular row matroid of $T$. Conversely, suppose $C$ has a regular
row matroid. Take a TU representation, keep independent columns
spanning its column space, and normalize it on the same row basis
as $C$. The resulting matrix $S$ is TU by completion with identity
rows. A square submatrix of $S$ is singular precisely when the
corresponding submatrix of $M$ is. Indeed, adjoining the complementary
identity rows tests whether the resulting row indices form a basis.
Repeated indices force both determinants to vanish. In particular
$S$ and $M$ have the same support.

On each edge $ij$ of the support graph put $r_{ij}=M_{ij}/S_{ij}$.
An induced cycle gives a square submatrix with two nonzero
determinant terms. In $S$ these are units and must cancel by
total unimodularity. Thus the two terms cancel in $M$ as well,
so the products of the ratios $r_{ij}$ on alternate edges agree.
Splitting along chords and canceling common factors gives the
same identity on every cycle.

It follows that $r_{ij}=a_i/b_j$ for nonzero scalars $a_i,b_j$.
Indeed, start one scalar at one per component and propagate
along a spanning tree. Each remaining edge closes a cycle,
whose product identity gives the required ratio on that edge.
Taking absolute values gives $u_i=|a_i|$ and $t_j=|b_j|$.
Taking signs shows that $\operatorname{sign}M$ is a row and
column signing of $S$ and hence TU.

For the test we need only $M$. Propagate positive scales by
$u_i=|M_{ij}|t_j$, check all edge ratios, and test
$\operatorname{sign}M$ by \cref{cor:tutest}. Each scale is
a product or quotient of linearly many entries of polynomial
bit length, so the test is strongly polynomial.
\end{proof}

\begin{proof}[Proof of \cref{clm:regcore}]
Enumerate sets of at most $k$ independent rows. This takes at
most $(p+1)^k$ trials by padding an increasing list with a null
symbol. Remove all rows in the span of the chosen set and
restore a minimal set of removed rows giving full column rank.
Test the resulting matrix by \cref{lem:scales}.

When the chosen set spans the promised deleted rows,
the retained rows before restoration form a restriction of a
regular matroid. By minimality each restored row is a coloop of the result, and adding coloops keeps a matroid regular.
The test therefore succeeds on this trial. On any successful
trial all omitted rows lie in the chosen span.
\end{proof}

\begin{proof}[Proof of \cref{clm:findnear}]
Enumerate sets of at most $h$ independent columns and let $J$
consist of all columns in their span. For each choice enumerate
sets of at most $k$ independent rows on $\bar J$, taking $R$ to
consist of all rows in their span there. Test \eqref{eq:near}
by \cref{lem:scales}. The two rank bounds hold by construction,
and there are polynomially many trials for fixed $h,k$.

Let $J_0,R_0$ satisfy the promise of \cref{thm:near}. Choosing a
basis of the columns in $J_0$ gives $J\supseteq J_0$. The rows
in $R_0$ restricted to $\bar J$ still have rank at most $k$, so
we can choose a basis of these rows and obtain $R\supseteq R_0$.

Removing the columns in $J\setminus J_0$ from \eqref{eq:near} for $J_0,R_0$ amounts to
contracting their unit rows in the row matroid. To see this,
normalize a TU representation on the unit row indices. In both
representations delete the columns in $J\setminus J_0$ and the corresponding
unit rows. A set of remaining rows is independent precisely when
it was independent together with those unit rows before deletion.
Thus the reduced matrix still has a TU representation, and so
does its restriction obtained by deleting the rows
in $R\setminus R_0$. This trial passes the test.
\end{proof}

\section{Proofs for few minor values}\label{app:alphabet}

This appendix proves \cref{thm:alphabet,thm:rankalphabet}, \cref{cor:alphabetbox}, and \cref{prop:recognize} of \cref{sec:affine}.

\subsection{All minors in \texorpdfstring{$\mathcal S(a)$}{S(a)}}

For the numerical case we first recover $T$ and $T'$ when
$a\ge3$ is known. Every
allowed number has a unique expression
\[
                 (a+1)\sigma-a \sigma',\qquad \sigma,\sigma'\in\{0,1,-1\}.
\]
Indeed, equality of two representations forces $a$ to divide a
difference of two \emph{ternary} coefficients, those in $\{0,\pm1\}$; such a difference has magnitude at
most two. Write $A=(a+1)T-aT'$ entrywise in this way.

\begin{stepclaim}[Recovering the two TU matrices]\label{clm:endpoints}
Both $T$ and $T'$ are TU and $\operatorname{rank}(T-T')\le1$.
\end{stepclaim}
\begin{proof}
For any square submatrix write its determinant
in $A$ as $(a+1)\sigma-a \sigma'$. The corresponding determinant in $T'$
is congruent to $\sigma'$ modulo $a+1$. A ternary matrix failing total
unimodularity has a minor of magnitude two. Indeed, on a smallest
violation pivot on an entry of magnitude one. The Schur complement
has the same absolute determinant and every proper minor still
has magnitude at most one by bordering with the pivot. Repeating reaches a $2$ by $2$ ternary violation with the same absolute determinant, which is therefore two. But neither sign
of two is congruent to $0,1,-1$ modulo $a+1\ge4$. This proves
that $T'$ is TU, and the determinant in $T'$ equals $\sigma'$.

On a $2$ by $2$ block the determinant in $T$ has magnitude at
most two and is congruent to $\sigma$ modulo $a$. The only possible
discrepancy is at $a=3$, with determinant $\pm2$ and $\sigma=\mp1$.
In this case both signed determinant terms of the block in $T$
are nonzero of the same sign. Wherever an entry of $T$ is nonzero
the corresponding entry of $A$ has its sign. The determinant in
$A$ would therefore have the sign opposite to $\sigma$, impossible
since $(a+1)\sigma-a \sigma'$ has the sign of $\sigma$ when $\sigma\ne0$.

Consequently on each such block the determinant polynomial in
$T+\lambda(T-T')$ agrees with $(\lambda+1)\sigma-\lambda\sigma'$ at $\lambda=0,-1,a$.
Its degree is at most two, hence its quadratic coefficient is
zero. This proves $\operatorname{rank}(T-T')\le1$. All larger
minors are now affine by multilinearity. Their values at $-1,a$
agree with the corresponding affine expressions just as above,
so their values at zero are also ternary. Hence $T$ is TU.
\end{proof}

\begin{proof}[Proof of \cref{thm:alphabet}]
In the symbolic case take $T=M(0)$ and $T'=M(-1)$, which are
TU. Since the entries are affine, the vanishing of the quadratic
coefficient of each $2$ by $2$ minor gives
$\operatorname{rank}(T-T')\le1$, as needed for \cref{prop:rankone}.

In the numerical case first test $A$ for total unimodularity
and use \cref{thm:near} if the test succeeds. Otherwise $a=0,-1$
are excluded, so we may assume $a\ge3$ by the symmetry
$\mathcal S(-1-a)=\mathcal S(a)$. There must be an entry of
magnitude $w>1$, since a ternary violation would give a minor
of magnitude two. Try
$a=w,w-1,(w-1)/2$, keeping integers at least three. Discard an
unsuccessful entry decomposition, or a pair failing the rank or
TU tests. The correct parameter succeeds by
\cref{clm:endpoints}, and any successful pair suffices by
\cref{prop:rankone}. This takes only a constant
number of tests by \cref{cor:tutest} and exact elimination, with
polynomial register lengths.
\end{proof}

\subsection{Rank-order minors in \texorpdfstring{$\mathcal S(a)$}{S(a)}}\label{sec:alphabet:basis}

\subsubsection*{Choosing a basis and isolating the fractional part}

We first treat full column rank $n>0$. Normalizing on a basis
with determinant of magnitude $d>1$ introduces fractions. We
will show that all fractional terms come from one rank-one
matrix, then use its linear form to express the index-$d$
lattice condition with a single variable, avoiding enumeration
of the $d$ cosets.

By the symmetry
$a\mapsto-1-a$ it suffices to consider $a\ge3$ and $a=0$.
Choose any row basis $B$ of $A$ and put
\[
                d=|\det B|,\qquad M=AB^{-1}.
\]
Every square minor of $M$ multiplied by $d$ belongs to
$\mathcal S(a)$, by completing with complementary identity rows
and taking determinants. Repeated rows only give zero. If $d=1$,
use \cref{thm:alphabet} on $M$, transforming labels and cost by
the integral inverse $B^{-1}$. This covers $a=0$.

For $d>1$, some entry of $M$ is nonintegral, since otherwise
every maximal minor of $A$ would be divisible by $d$. Thus a
single row exchange gives a basis of different magnitude. Use
a unit basis immediately if found. Otherwise the two magnitudes
identify $a$. In increasing order they are $a,a+1$ if consecutive,
and in the other cases the larger is twice the smaller plus
or minus one, distinguishing $a,2a+1$ from $a+1,2a+1$.
Use the basis whose magnitude is $a$ or $2a+1$, preferring
$a$ if both occur. Recompute $d,M$ and use a unit exchange if
available. We are left with
\[
             \zeta=a+1,\qquad d=\nu \zeta-1,\qquad \nu\in\{1,2\},
\]
and no entry of $dM$ has magnitude one.

\begin{stepclaim}[Rank-one fractional part]\label{clm:fracpart}
We can write $M=T+(\zeta/d)uv^\top$ with $T$ TU and $u,v$
nonzero ternary vectors. Every square minor of
$\binom{T}{v^\top}$ has magnitude at most two.
\end{stepclaim}
\begin{proof}
The choice $d=\nu \zeta-1$ allows a common denominator and very
small coefficients. The four positive magnitudes have the following representations
as $d\alpha+\zeta\alpha'$:
\begin{equation}\label{eq:pairs}
\begin{array}{crrrr}
 \toprule
            &1 &a &a+1 &2a+1\\ \midrule
  \alpha     &-1&1 &0 &1\\
 \alpha'      &\nu &1-\nu &1 &2-\nu\\
 \bottomrule
\end{array}.
\end{equation}
With negatives for negative values and $(0,0)$ for zero,
\eqref{eq:pairs} gives $dM=dT+\zeta U$ entrywise. The only possible
coefficient of magnitude two belongs to the pair for magnitude $1$, absent
from these entries, so $T,U$ are ternary. Every $2$ by $2$ minor
of $dM$ is divisible by $d$ since multiplying a minor of $M$ by
$d$ gives an integer. Reducing modulo $d$ and using
$\gcd(d,\zeta)=1$ shows the same for $U$, whose $2$ by $2$ minors
have magnitude at most two. They therefore vanish since $d\ge3$.
As $M$ is nonintegral, $U\ne0$ has rank one. Pivot on a nonzero
entry to obtain $U=uv^\top$ with both vectors ternary and each
having a unit entry.

\paragraph{Controlling the integral part.}
On any square submatrix, the determinant in $T+\lambda U$ is affine,
say $\sigma+\lambda\xi$, with integral coefficients. Hence
\[
      d\sigma+\zeta\xi=d\alpha+\zeta\alpha'
\]
for one of the signed pairs in \eqref{eq:pairs} or zero. Thus
$\sigma$ is congruent to $\alpha$ modulo $\zeta\ge4$. The smallest-violation
argument in \cref{clm:endpoints} proves that $T$ is TU. Consequently
$\sigma=\alpha$ and $\xi=\alpha'$. In particular,
\begin{equation}\label{eq:two-unit}
       |\sigma|\le1,\qquad |\xi+(\nu-1)\sigma|\le1.
\end{equation}

Taking $\varsigma=1-\nu$ in \cref{lem:twoRows} therefore bounds every
minor of $\binom{T}{v^\top}$ in magnitude by two.
\end{proof}

\subsubsection*{Encoding lattice membership with one variable}

By \cref{clm:fracpart}, divisibility of $v^\top z$ by $d$
makes $Mz$ integral. This one test also guarantees that the
original variables $x=B^{-1}z$ are integral.

\begin{stepclaim}[An integral change of variables]\label{clm:decode}
The map $x\mapsto(z,t)=(Bx,v^\top Bx/d)$ is a bijection from
$\Z^n$ to the integer solutions of $v^\top z=dt$. Its inverse
extends to an integral linear map on all of $\Z^{n+1}$.
\end{stepclaim}
\begin{proof}
In the coordinates $z=Bx$ the image lattice is exactly
\[
       B\Z^n=\{z\in\Z^n:v^\top z\equiv0\pmod d\}.
\]
Indeed $(dT+\zeta uv^\top)B=dA$ gives inclusion by coprimality and
the unit entry of $u$. Both lattices have index $d$, using the
unit entry of $v$ on the right. This proves bijectivity.
For the extension, correct $z$ by the discrepancy in the equation
before applying the inverse. Use the map
\[
                  (z,t)\longmapsto
             B^{-1}\bigl(z-w(v^\top z-dt)\bigr),
\]
where $w=v_j e_j$ for any $j$ with $|v_j|=1$.
Indeed, $v^\top$ evaluates to $dt$ on the argument of $B^{-1}$,
so this argument always lies in the image lattice. On the
equation the map returns $B^{-1}z$, as required.
\end{proof}

For full column rank the nonunit case now reduces to
\[
                  Tz+\zeta ut\le b,\qquad v^\top z=dt .
\]
To assign a cost and a label to each variable, compose the
original cost and label with the extension in \cref{clm:decode}.
Apply
\cref{thm:column} to the $t$ column, using \cref{thm:near} on
the remaining matrix. Both solutions and directions correspond
bijectively, with the original group. For general intervals keep
all rows for the basis changes, then impose the requested bounds
on $Tz+\zeta ut$. Omitting vacuous inequalities or taking opposite
copies, including for the last equation, preserves the bound
on minors of every order and the deletion of rows of rank one
to TU.

\subsubsection*{Reduction to independent columns}

\begin{proof}[Completion of the proof of \cref{thm:rankalphabet}]
If $s=\operatorname{rank}A=0$, \cref{lem:rank} gives empty factors,
the reduced problem has no variables and is decided by substitution,
and the lifting applies as stated. Otherwise choose a nonsingular block $B=A_{I,J}$ of order $s$. Put
\[
  C=A_{\cdot,J},\quad H=A_{I,\cdot},\quad
  X=CB^{-1},\quad Y=B^{-1}H,\qquad A=CY=XH.
\]
Either $X$ or $Y$ is TU, even without assuming gcd one.
Indeed, if the nonzero maximal minors of $C$ have one
magnitude, $X$ is TU by identity completion. Otherwise
choose two magnitudes $d_1\ne d_2$. For each nonzero
maximal-minor magnitude $d_3$ of $Y$, both $d_1d_3,d_2d_3$
are rank-order minor magnitudes of $A$. So are $d_1,d_2$, as maximal
minors of $C$. Distinct positive members of
$\mathcal S(a)$ are coprime. So
$d_1d_3,d_2d_3\in\Z$ with $\gcd(d_1,d_2)=1$ forces
$d_3\in\Z$, and then $d_3=\gcd(d_1d_3,d_2d_3)=1$. Now $Y$ is TU by identity completion.

In lifting we use only the last assertion of \cref{lem:rank}, for
integral $P,Q$ with $QP=I_s$ and $APQ=A$, which requires no
determinant bound.

If $Y$ is TU, the nonzero magnitudes for $A$ are exactly
those for $C$. Apply the full-column-rank algorithm to $C$,
using the lifting in \cref{lem:rank} with $Q=Y$ and $P$
the insertion on $J$.

Otherwise $X$ is TU and $H$ has all the magnitudes of $A$.
We construct an integral $P$ with $HP=I_s$. If $|\det B|>1$,
$Y$ has a nonintegral entry by the gcd hypothesis, giving
a column exchange in $H$ of different determinant magnitude.
Two distinct allowed magnitudes admit a signed combination
equal to one with coefficients of magnitude at most two, one a
unit. For two nonunits this follows from
\[
 (a+1)-a=(2a+1)-2a=2(a+1)-(2a+1)=1 .
\]
Use this combination with both alternatives in the same
column position, keeping the others, to obtain $P_0$ with $HP_0$ unimodular. For a unit
basis take $P_0$ to be insertion on $J$.
Then $P=P_0(HP_0)^{-1}$ works. Apply \cref{cor:ineq} to $X$,
using \cref{lem:rank} with $Q=H$. Both reductions need only
exact linear algebra, bounded searches, and TU tests.
\end{proof}

\begin{proof}[Proof of \cref{cor:alphabetbox}]
If $s=0$, then $A=0$; require $b=0$ and apply \cref{thm:tu} with no equations. Otherwise use $I,J,B,C,H,X,Y$ of the proof of \cref{thm:rankalphabet}.
Reject inconsistency over
the rationals and retain $Hx=b_I$. If $Y$ is TU,
use $Yx=B^{-1}b_I$, rejecting a nonintegral right-hand
side and otherwise applying \cref{thm:tu}.

Otherwise $X$ is TU and $H$ has two different nonzero
minor magnitudes of order $s$, hence gcd one. Take $P$
with $HP=I_s$ as above. It has a unit minor since $P_0$
selects coordinates or combines two with one unit coefficient and
$(HP_0)^{-1}$ is unimodular. Complete $P$ by coordinate
columns $S$ to a unimodular matrix and put $N=(I_n-PH)S$.
Then $[P,N]$ is still unimodular, with first $s$ inverse
rows $H$. Thus the maximal minors of $N$ agree up to sign
with the complementary minors of $H$. Indeed append the
complementary coordinate columns to $N$ and multiply on the left by $[P,N]^{-1}$.

Consequently $x=Pb_I+Nz$ parametrizes the integral
solutions bijectively for $z\in\Z^{n-s}$, and $N$ satisfies
\cref{thm:rankalphabet}. Translate the intervals and label
by the constant term and substitute in the cost.
The homogeneous substitution lifts improving directions.
\end{proof}

\subsection{Recognition}

\begin{proof}[Proof of \cref{prop:recognize}]
We first test the promise of \cref{thm:rankalphabet} for a matrix $A$ of full column rank $n>0$. By the symmetry $\mathcal S(-1-a)=\mathcal S(a)$ we may look for $a\ge3$ or $a=0$, and $\mathcal S(0)=\pm\{0,1\}$. Choose a row basis $B$ and put $d=|\det B|$ and $M=AB^{-1}$. By identity completion the rank-order minors of $A$ lie in $\mathcal S(a)$ exactly when $d$ times every square minor of $M$ does.

\paragraph{Unit case, $d=1$.} The promise says that every square minor of $M$ lies in $\mathcal S(a)$, and the gcd is one. Accept if $M$ is TU. Otherwise let $w>1$ be the magnitude of an entry of $M$, rejecting if there is none, and try each $a\in\{w,w-1,(w-1)/2\}$ that is an integer at least three. Write $M=(a+1)T-aT'$ entrywise with ternary $T,T'$, and accept if for some candidate this is possible, $T$ and $T'$ are TU, and $\operatorname{rank}(T-T')\le1$. If the promise holds, then $a\ge3$, since otherwise $M$ is TU; $w\in\{a,a+1,2a+1\}$ makes $a$ a candidate, and \cref{clm:endpoints} shows that it passes. Conversely, a passing candidate gives the promise, since every minor of $(a+1)T-aT'$ equals $(a+1)\sigma-a\sigma'$ with $\sigma,\sigma'$ the corresponding minors of $T,T'$, as shown at the start of \cref{sec:affine:alphabet}.

\paragraph{Nonunit case, $d>1$.} Reject if $M$ is integral, since then $d$ divides every maximal minor of $A$. Otherwise exchange the basis along a nonintegral entry; the new basis has a different magnitude. If either magnitude is one, continue with the unit case on that basis. Otherwise infer $a$ from the two magnitudes as in \cref{sec:alphabet:basis}, rejecting unless they fit one of its cases with $a\ge3$. Pass to the basis of magnitude $a$ or $2a+1$, preferring $a$, and recompute $d$ and $M$. If some entry of $dM$ has magnitude one, exchange the basis along it, which gives magnitude one, and continue with the unit case. Now $d=\nu\zeta-1$ with $\zeta=a+1$ and $\nu\in\{1,2\}$. Write $dM=dT+\zeta U$ entrywise by \eqref{eq:pairs}, rejecting an entry of any other value, and require that $T$ is TU and that $U=uv^\top$ for ternary vectors $u,v$. If $U=0$, then $M$ is integral and we reject as above; otherwise $v$ has a unit entry.

Finally test the second bound of \eqref{eq:two-unit} on full row sets, as follows. Put $T^+=[T\ u]$ and $g=(v^\top,1-\nu)$, the matrix
and row of the proof of \cref{lem:twoRows} for $\varsigma=1-\nu$.
For $n$ rows $I$ of $T^+$ the determinant of $T^+_I$ with $g$ appended is
$(1-\nu)\sigma-\xi=-(\xi+(\nu-1)\sigma)$. Here $T$ already contains the identity with
$u$ zero on those rows. Pivot on a unit entry of $g$, clearing its
column in $T^+$, and delete that column from $T^+$. Each maximal minor of the
result is, up to sign, the corresponding determinant with $g$
appended. This integral matrix has full column rank, since the cleared rows of $T^+$
together with $g$ still span $\Q^{n+1}$, so it suffices to check a basis determinant for magnitude
one and test the matrix normalized on it for total unimodularity. Accept if all tests pass.

If the promise holds, the inferred $a$ is correct and every test passes, by \cref{clm:fracpart} and \eqref{eq:two-unit}. Conversely, suppose all tests pass. For $n$ rows $I$, the determinant of $T_I+\lambda U_I$ is affine in $\lambda$, say $\sigma+\lambda\xi$, so the corresponding minor of $A$ has magnitude $|d\sigma+\zeta\xi|$, and
\[
         d\sigma+\zeta\xi=a\sigma+(a+1)\bigl(\xi+(\nu-1)\sigma\bigr).
\]
Both $\sigma$ and $\xi+(\nu-1)\sigma$ lie in $\{0,\pm1\}$, by total unimodularity of $T$ and the last test, so this value lies in $\mathcal S(a)$. The two basis magnitudes found are distinct positive members of $\mathcal S(a)$, hence coprime, so the gcd is one.

For rank zero accept in both tests, since the only rank-order minor, the empty one, is one. For any other rank $s$, form $B,C,H,X,Y$ as in the proof of
\cref{thm:rankalphabet}. If $Y$ is TU, test $C$ by the
full-column-rank procedure. Otherwise require $X$ TU
and test $H^\top$. This is exact by the same product
identity, since the indicated factor has all the nonzero
determinant magnitudes of order $s$ of $A$ and no others.

Without the gcd condition accept also when $X,Y$ are
both TU and $|\det B|\ne2$. Indeed two distinct nonzero
magnitudes already imply gcd one under the promise.
A single common magnitude occurs precisely when both
normalized factors are TU, in which case it is $|\det B|$
and is allowed exactly when different from two. All procedures use a bounded
number of basis changes and TU tests with polynomial
register lengths.
\end{proof}

\section{Model of computation and formal verification}\label{sec:verification}

This appendix states the model of computation and lists in \cref{tab:lean} the formal statements of our results.

\paragraph{Model of computation.}
The formal statements use the model of computation of the companion
paper \cite[Appendix~D]{Companion}, with division with remainder added. A value is a bit, a natural number used as an
index, an exact rational register, a pair of values, or a finite
vector of values. On rational registers the operations are addition,
subtraction, multiplication, division by a nonzero register, and
comparison. Division with remainder takes an integer register and a
positive integer register and returns the quotient rounded down and
the remainder. On indices the operations are addition, subtraction
truncated at zero, multiplication, and comparison; on bits they are
the Boolean operations. Finally one can form pairs, select either component of a pair, read the length
of a vector, and read an entry by index. Programs combine operations by composition,
branching, loops whose number of iterations is a computed index, and
tabulation, which builds a vector of computed length by running one
program on each index. \Cref{thm:column} is stated relative to a solver for \eqref{eq:ip}; each of its applications, in the proofs of \cref{cor:poly-columns,prop:rankone,thm:rankalphabet}, supplies that solver by an algorithm of this paper.

A bit or a rational register occupies one word, an index $i$
occupies $i+1$ words, a pair occupies the words of its entries plus
one, and a vector occupies the words of its entries plus its length
plus one. An operation costs the square of one plus the number of
words it reads and writes. A loop or a tabulation costs the sum of the
costs of its body runs plus the square of one plus its number of
iterations. Combining two runs costs the sum of their costs plus one. So arithmetic on a register,
including division with remainder, costs the same for every bit
length. The size of a rational in lowest terms with positive
denominator is one plus the binary lengths of the absolute value of
its numerator and of its denominator. An algorithm is strongly
polynomial if its cost is bounded by a polynomial in the input
dimensions, counting the entries of explicit tables, and every
register it holds has size polynomial in these dimensions and the
largest size of an input register.

\paragraph{Formal statements.}
\Cref{tab:lean} lists, for each theorem, proposition, and corollary, the Lean~4 declaration that states it and the file
containing the statement. The declarations are
in the namespace
\[
  \texttt{GroupOptimization.GroupConstrainedIP},
\]
and the files are in the folder
\texttt{lean/Challenges/GroupConstrainedIP/} of \url{https://github.com/JonathanBodine/group-optimization}. The file \texttt{STATEMENTS.md} in this folder gives the Lean declaration of every numbered statement of this paper, and the lemmas and claims are stated in its subfolder \texttt{Lemmas/}. All of these statements are verified in Lean.

\begin{table}[h]
\caption{Formalized results and their Lean statements.}\label{tab:lean}
\smallskip

\centering\footnotesize
\begin{tabular}{@{}l@{\hspace{1.5em}}l@{\hspace{1em}}l@{}}
\toprule
Result & Declaration & Statement file\\
\midrule
\multicolumn{3}{@{}l}{\emph{Theorems}}\\
\ref{thm:tu} & \texttt{tuOptimization} & \texttt{TotalUnimodularity.lean}\\
\ref{thm:subgroup} & \texttt{confiningPackingGains} & \texttt{ConfiningPackingGains.lean}\\
\ref{thm:strict} & \texttt{strictModularity} & \texttt{StrictModularity.lean}\\
\ref{thm:regular} & \texttt{regularRows} & \texttt{RegularRows.lean}\\
\ref{thm:regform} & \texttt{boundedRankError} & \texttt{BoundedRankError.lean}\\
\ref{thm:dilation} & \texttt{dilation} & \texttt{Dilation.lean}\\
\ref{thm:tree} & \texttt{signedDecomposition} & \texttt{SignedDecomposition.lean}\\
\ref{thm:cographic} & \texttt{optimizationOverPotentials} & \texttt{OptimizationOverPotentials.lean}\\
\ref{wall:cut} & \texttt{linkagesWithCycles} & \texttt{LinkagesWithCycles.lean}\\
\ref{wall:sets} & \texttt{cycleOfWellLinkedSets} & \texttt{CycleOfWellLinkedSets.lean}\\
\ref{gra:toll} & \texttt{vertexLengths} & \texttt{VertexLengths.lean}\\
\ref{thm:graphic} & \texttt{optimizationOverFlows} & \texttt{OptimizationOverFlows.lean}\\
\ref{thm:prefix} & \texttt{orderedEquations} & \texttt{OrderedEquations.lean}\\
\ref{thm:near} & \texttt{regularityWithUnitRows} & \texttt{RegularityWithUnitRows.lean}\\
\ref{thm:column} & \texttt{adjoiningColumn} & \texttt{AdjoiningColumn.lean}\\
\ref{thm:alphabet} & \texttt{allMinorsRestriction} & \texttt{AllMinorsRestriction.lean}\\
\ref{thm:rankalphabet} & \texttt{rankOrderMinorsRestriction} & \texttt{RankOrderMinorsRestriction.lean}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Propositions}}\\
\ref{cor:poly-columns} & \texttt{deletedColumns} & \texttt{DeletedColumns.lean}\\
\ref{prop:rankone} & \texttt{rankOneChange} & \texttt{RankOneChange.lean}\\
\ref{prop:recognize} & \texttt{testingRankOrderPromises} & \texttt{TestingRankOrderPromises.lean}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Corollaries}}\\
\ref{cor:activity} & \texttt{constraintsBoundedOnCircuits} & \texttt{ConstraintsBoundedOnCircuits.lean}\\
\ref{cor:deletions} & \texttt{deletions} & \texttt{Deletions.lean}\\
\ref{cor:center} & \texttt{boundedDisplacements} & \texttt{BoundedDisplacements.lean}\\
\ref{cor:ineq} & \texttt{inequalitiesAndCoordinateBounds} & \texttt{InequalitiesAndCoordinateBounds.lean}\\
\ref{cor:gra:flows} & \texttt{flowsCyclePackingsAndMatchings} & \texttt{FlowsCyclePackingsAndMatchings.lean}\\
\ref{cor:readings} & \texttt{constraintsBoundedOnCircuitDirections} & \texttt{ConstraintsBoundedOnCircuitDirections.lean}\\
\ref{cor:alphabetbox} & \texttt{equationsWithVariableBounds} & \texttt{EquationsWithVariableBounds.lean}\\
\ref{cor:tutest} & \texttt{testingTotalUnimodularity} & \texttt{TestingTotalUnimodularity.lean}\\
\ref{cor:finite} & \texttt{finiteIntervals} & \texttt{FiniteIntervals.lean}\\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\section*{Use of AI}
The results and proofs in this paper were derived with the help of AI agents, which also assisted in drafting the manuscript.
The authors directed the work and take full responsibility for its content and all statements therein. All numbered results are formally verified
in Lean 4; see \url{https://github.com/JonathanBodine/group-optimization}.

\begingroup
\small\raggedright
\printbibliography
\endgroup
\end{document}